\documentclass[12pt]{article}%
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]%
{hyperref}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{comment}
\providecommand{\U}[1]{\protect\rule{.1in}{.1in}}
\newtheoremstyle{plainsl}
{8pt plus 2pt minus 4pt}
{8pt plus 2pt minus 4pt}
{\slshape}
{0pt}
{\bfseries}
{.}
{5pt plus 1pt minus 1pt}
{}
\theoremstyle{plainsl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newenvironment{noncompile}{}{}
\excludecomment{noncompile}
\begin{document}

\title{Once again, the Steenrod algebra}
\author{GPT-6 and Darij Grinberg}
\date{\today}
\maketitle

\begin{abstract}
We give an algebraic construction of the reduced Steenrod operations over a
finite field, and prove several properties of the algebra they generate: the
Adem--Wu relations, the basis of admissible monomials, the Hopf algebra
structure, the structure of its graded dual, the nilpotence of the elements of
its augmentation ideal and embeddings between Steenrod algebras. The overall
trajectory follows Sections 1--5 of Smith's 2007 \textquotedblleft algebraic
introduction\textquotedblright\ \cite{Smith}, but with new (more elementary
and reliable) proofs. \medskip

\textbf{Manifest.} This note grew out of long discussions with several
versions of GPT (ranging from GPT-5.4 to GPT-6.2 Sol). My original prompt
asked GPT to reframe Smith's residue calculation in terms of Lagrange
inversion; this led to a first version of this note, but the tale grew in the
telling. The text was originally written by GPT, but underwent significant
edits and full proofreading by myself.

This work is in the public domain. --Darij

\end{abstract}
\tableofcontents

\section*{***}

This work is intended to give a complete and detailed exposition of the basic
properties of the Steenrod algebra of an arbitrary finite field $\mathbb{F}%
_{q}$, following Smith's algebraic approach \cite[\S \S 1--5]{Smith} but
filling in the gaps and avoiding some of the more complex machinery.
Specifically, we will prove the Bullett--Macdonald and Adem--Wu identities;
the basis consisting of the admissible monomials; the presentation by the
Adem--Wu relations; the Hopf algebra structure; the structure of its graded
dual; the fact that each finite subset is contained in a finite-dimensional
graded Hopf subalgebra (whence nilpotence of elements of the augmentation
ideal); and embeddings induced by inclusions of finite fields. We offer no new
significant results but corrected, clarified and more elementary proofs. Until
the Hopf-algebraic sections, we use nothing but basic properties of rings of
polynomials and vector spaces. Later we rely on basic properties of graded
Hopf algebras, as can be found (e.g.) in \cite[Chapter 1]{GriRei}.\footnote{A
reader familiar with combinatorial Hopf algebras such as the one of symmetric
functions will likely see some parallels that should aid in understanding.}
The notion of formal residues and the Lagrange--B\"{u}rmann inversion formula,
which play a central part in Smith's proof of the Adem--Wu identities (the
latter in secret), are explained in an appendix, as they motivate a lemma that
otherwise appears as a deus ex machina; but they are not strictly necessary
for our proof, as we instead derive the lemma from Vandermonde convolution of
binomial coefficients.\footnote{Another elementary exposition of much of this
material in characteristic $2$ can be found in Walker and Wood's book
\cite{WalkerWood1}. We will point out some of the parallels and differences
along the way. Their \S 12.3 also treats the Steenrod algebras for $q$ a power
of $2$ (although as algebras over $\mathbb{F}_{2}$ rather than over
$\mathbb{F}_{q}$; see the remark following Theorem \ref{thm:AW-Hopf} below).}

We leave a bit of Smith's material uncovered; see \cite{Smith} for the Milnor
basis, as well as connections to algebraic topology and invariant theory. See
also \cite{WalkerWood1, WalkerWood2} for a monograph on the $p=2$ case specifically.

\subsection*{Status of completion}

All of this work has been proofread by me (DG). However, I cannot vouch for
the completeness of the literature review and for the novelty of the few
observations not explicitly credited.

\subsection*{Notations and conventions}

Throughout this work, we fix an arbitrary prime $p$ and a positive integer
$\nu$, and we let $q=p^{\nu}$. We let $\mathbb{F}_{q}$ be the finite field
with $q$ elements. We let $\mathbb{N}=\{0,1,2,\ldots\}$. All undeclared
variables belong to $\mathbb{N}$ whenever reasonable.

\section{Polynomial algebras and the total Steenrod operation}

Let $V$ be a finite-dimensional $\mathbb{F}_{q}$-vector space. We write
\[
\mathbb{F}_{q}[V]:=\operatorname{Sym}_{\mathbb{F}_{q}}(V^{\ast})
\]
for the symmetric algebra of the dual vector space $V^{\ast}$, graded so that
every linear form (i.e., element of $V^{\ast}$) has degree $1$. The elements
of $\mathbb{F}_{q}\left[  V\right]  $ can be viewed as formal polynomials on
$V$ and, in particular, evaluated on vectors in $V$, but they are not uniquely
determined by these evaluations (for instance, if $x\in V^{\ast}$ is nonzero,
then $x^{q}-x\in\mathbb{F}_{q}\left[  V\right]  $ is a nonzero polynomial but
vanishes at every element of $V$). Fixing any basis $\left(  x_{1}%
,x_{2},\ldots,x_{n}\right)  $ of $V^{\ast}$, we can write each element of
$\mathbb{F}_{q}[V]$ uniquely as a polynomial $f\left(  x_{1},x_{2}%
,\ldots,x_{n}\right)  $, thus allowing us to identify $\mathbb{F}_{q}[V]$ with
the polynomial ring $\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $.
For this reason, we will refer to the elements of $\mathbb{F}_{q}\left[
V\right]  $ as \textquotedblleft polynomials\textquotedblright, even though we
do not usually fix a basis.

Any linear map $f:V\rightarrow W$ induces the pullback homomorphism
\[
f^{\ast}:\mathbb{F}_{q}[W]\longrightarrow\mathbb{F}_{q}[V],\qquad
\ell\longmapsto\ell\circ f
\]
(formally, the extension of the adjoint map $f^{\ast}:W^{\ast}\rightarrow
V^{\ast}$ to an algebra morphism $\operatorname{Sym}_{\mathbb{F}_{q}}(W^{\ast
})\rightarrow\operatorname{Sym}_{\mathbb{F}_{q}}(V^{\ast})$). Thus
$V\mapsto\mathbb{F}_{q}[V]$ is a contravariant functor from finite-dimensional
$\mathbb{F}_{q}$-vector spaces to commutative graded $\mathbb{F}_{q}$-algebras
(with ordinary commutativity, not the topologist's sign rule).

The Steenrod operations arise from one very simple algebra homomorphism.

\begin{definition}
[The total operation]\label{def.P}Let $\xi$ be a formal variable. Define an
$\mathbb{F}_{q}$-algebra homomorphism
\[
P(\xi):\mathbb{F}_{q}[V]\longrightarrow\mathbb{F}_{q}[V][\xi]
\]
by prescribing it on linear forms:
\begin{equation}
P(\xi)(\ell)=\ell+\ell^{q}\xi\qquad\text{for all }\ell\in V^{\ast}.
\label{eq.def.P.P}%
\end{equation}
This prescription is well-defined: the map $\ell\mapsto\ell+\ell^{q}\xi$ from
$V^{\ast}$ to $\mathbb{F}_{q}[V][\xi]$ is $\mathbb{F}_{q}$-linear, since the
$q$-th power map is additive and $c^{q}=c$ for all $c\in\mathbb{F}_{q}$. Thus
it extends uniquely to an algebra homomorphism by the universal property of
the symmetric algebra $\operatorname{Sym}_{\mathbb{F}_{q}}(V^{\ast
})=\mathbb{F}_{q}[V]$.

Explicitly, if $\left(  x_{1},x_{2},\ldots,x_{n}\right)  $ is a basis of
$V^{\ast}$, then the map $P\left(  \xi\right)  $ sends every polynomial
$f(x_{1},x_{2},\ldots,x_{n})\in\mathbb{F}_{q}[V]$ to%
\[
\left(  P(\xi)(f)\right)  (x_{1},x_{2},\ldots,x_{n})=f(x_{1}+x_{1}^{q}%
\xi,x_{2}+x_{2}^{q}\xi,\ldots,x_{n}+x_{n}^{q}\xi).
\]

By expanding $P\left(  \xi\right)  \left(  f\right)  $ into powers of $\xi$,
we define $\mathbb{F}_{q}$-linear maps
\[
P^{i}:\mathbb{F}_{q}[V]\rightarrow\mathbb{F}_{q}[V]\qquad\text{for all }%
i\in\mathbb{N}%
\]
by
\begin{equation}
P(\xi)(f)=\sum_{i\geq0}P^{i}(f)\xi^{i}\qquad\text{for all }f\in\mathbb{F}%
_{q}\left[  V\right]  . \label{eq.def.P.Pi}%
\end{equation}
(That is, $P^{i}\left(  f\right)  $ is defined to be the $\xi^{i}$-coefficient
of $P\left(  \xi\right)  \left(  f\right)  \in\mathbb{F}_{q}[V][\xi]$ for each
$f\in\mathbb{F}_{q}\left[  V\right]  $.) The maps $P^{i}$ are called the
\emph{Steenrod reduced powers}, whereas $P(\xi)$ is the \emph{total
operation}; all of these maps (as well as their compositions, and sometimes
even their sums) are called \emph{Steenrod operations}. Topologists
traditionally write $\operatorname*{Sq}\nolimits^{i}$ for $P^{i}$ when $q=2$.
\end{definition}

The expansion (\ref{eq.def.P.Pi}) is finite for each $f$. More precisely, if
$f$ is homogeneous of degree $d$, then $P(\xi)(f)$ has degree at most $d$ as a
polynomial in $\xi$.

\begin{proposition}
[Basic properties]\label{prop.basic}For every finite-dimensional
$\mathbb{F}_{q}$-vector space $V$, the maps $P^{i}:\mathbb{F}_{q}%
[V]\rightarrow\mathbb{F}_{q}[V]$ have the following properties.

\begin{enumerate}
[label=\textup{(\alph*)}]

\item We have $P^{0}=\operatorname{id}$.

\item The map $P^{i}$ sends homogeneous polynomials of degree $d$ to
homogeneous polynomials of degree $d+i(q-1)$.

\item If $f\in\mathbb{F}_{q}[V]$ is homogeneous of degree $d$, then
\begin{align*}
P^{i}(f)  &  =0\quad\text{for all }i>d,\qquad\text{and}\\
P^{d}(f)  &  =f^{q}.
\end{align*}
This is known as the \emph{instability condition}.

In particular, if $f\in\mathbb{F}_{q}\left[  V\right]  $ is constant, then
$P^{0}\left(  f\right)  =f$, while $P^{i}\left(  f\right)  =0$ for all $i>0$.

\item The \emph{Cartan formula} holds: For any $k\in\mathbb{N}$ and any
$f,g\in\mathbb{F}_{q}[V]$, we have
\begin{equation}
P^{k}(fg)=\sum_{i+j=k}P^{i}(f)P^{j}(g). \label{eq:Cartan}%
\end{equation}

\item The operations are natural in $V$: for every linear map $\alpha
:V\rightarrow W$, the square
\begin{equation}%
\begin{array}
[c]{ccc}%
\mathbb{F}_{q}[W] & \xrightarrow{\,P^i\,} & \mathbb{F}_{q}[W]\\
\alpha^{\ast}\downarrow &  & \downarrow\alpha^{\ast}\\
\mathbb{F}_{q}[V] & \xrightarrow{\,P^i\,} & \mathbb{F}_{q}[V]
\end{array}
\label{eq.prop.basic.diagram}%
\end{equation}
commutes.

\item If $M$ is a subset of $V^{\ast}$, then the $\mathbb{F}_{q}$-subalgebra
of $\mathbb{F}_{q}\left[  V\right]  $ generated by $M$ is preserved under each
of the operations $P^{i}$.

\item We have the following explicit formula for $P^{i}$ on products of linear
forms (in particular, on monomials): Let $d\in\mathbb{N}$. Let $\ell_{1}%
,\ell_{2},\ldots,\ell_{d}\in V^{\ast}$ be any $d$ linear forms on $V$. Then,
any $i\in\mathbb{N}$ satisfies%
\[
P^{i}\left(  \ell_{1}\ell_{2}\cdots\ell_{d}\right)  =\sum
_{\substack{J\subseteq\left\{  1,2,\ldots,d\right\}  ;\\\left\vert
J\right\vert =i}}\left(  \prod_{j\in J}\ell_{j}^{q}\right)  \cdot\left(
\prod_{j\notin J}\ell_{j}\right)  ,
\]
where \textquotedblleft$j\notin J$\textquotedblright\ means \textquotedblleft%
$j$ is an element of $\left\{  1,2,\ldots,d\right\}  $ such that $j\notin
J$\textquotedblright.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\operatorname*{ev}\nolimits_{0}:\mathbb{F}_{q}\left[  V\right]
\left[  \xi\right]  \rightarrow\mathbb{F}_{q}\left[  V\right]  $ be the
$\mathbb{F}_{q}\left[  V\right]  $-algebra morphism that sends $\xi$ to $0$.
Then, (\ref{eq.def.P.Pi}) shows that $P^{0}=\operatorname*{ev}\nolimits_{0}%
\circ P\left(  \xi\right)  $. But $\operatorname*{ev}\nolimits_{0}\circ
P\left(  \xi\right)  $ is an algebra endomorphism of $\mathbb{F}_{q}\left[
V\right]  $ that fixes every linear form (since $P\left(  \xi\right)  $ sends
each $\ell\in V^{\ast}$ to $\ell+\ell^{q}\xi$, which then goes back to $\ell$
under $\operatorname*{ev}\nolimits_{0}$). Since the linear forms generate
$\mathbb{F}_{q}[V]$, this endomorphism thus is the identity. That is,
$\operatorname*{ev}\nolimits_{0}\circ P\left(  \xi\right)  =\operatorname*{id}%
$. Hence, $P^{0}=\operatorname*{ev}\nolimits_{0}\circ P\left(  \xi\right)
=\operatorname{id}$, proving (a). \medskip

(b) Equip the algebra $\mathbb{F}_{q}[V][\xi]$ with a grading by extending the
grading of $\mathbb{F}_{q}[V]$ and setting $\deg\xi=1-q$. Then, $P(\xi)(\ell)$
is homogeneous of degree $1$ for each $\ell\in V^{\ast}$. So the algebra
morphism $P(\xi)$ preserves the degrees of the generators on which it is
defined; thus it is graded. By (\ref{eq.def.P.Pi}), each $P^{i}$ can be
written as $\operatorname*{ev}\nolimits_{i}\circ P\left(  \xi\right)  $, where
$\operatorname*{ev}\nolimits_{i}:\mathbb{F}_{q}\left[  V\right]  \left[
\xi\right]  \rightarrow\mathbb{F}_{q}\left[  V\right]  $ is the projection
onto the $\xi^{i}$-coefficient. Since $P\left(  \xi\right)  $ is graded, while
$\operatorname*{ev}\nolimits_{i}$ increases degree by $i\left(  q-1\right)  $,
this proves (b). \medskip

We defer the proof of (c) until after the proof of (g). \medskip

\begin{noncompile}
(c) Let $f\in\mathbb{F}_{q}\left[  V\right]  $ be homogeneous of degree $d$.
Pick a basis $\left(  x_{1},x_{2},\ldots,x_{n}\right)  $ of $V^{\ast}$, and
write $f$ as%
\[
f(x_{1},x_{2},\ldots,x_{n})=\sum_{a_{1}+a_{2}+\cdots+a_{n}=d}\lambda_{a}%
x_{1}^{a_{1}}x_{2}^{a_{2}}\cdots x_{n}^{a_{n}},
\]
where $a=(a_{1},a_{2},\ldots,a_{n})\in\mathbb{N}^{n}$ are sequences of
exponents and $\lambda_{a}\in\mathbb{F}_{q}$ are the coefficients of $f$
(since $f$ is homogeneous of degree $d$). Recall that
\begin{align*}
&  \left(  P(\xi)(f)\right)  (x_{1},x_{2},\ldots,x_{n})\\
&  =f(x_{1}+x_{1}^{q}\xi,x_{2}+x_{2}^{q}\xi,\ldots,x_{n}+x_{n}^{q}\xi)\\
&  =\sum_{a_{1}+a_{2}+\cdots+a_{n}=d}\lambda_{a}\left(  x_{1}+x_{1}^{q}%
\xi\right)  ^{a_{1}}\left(  x_{2}+x_{2}^{q}\xi\right)  ^{a_{2}}\cdots\left(
x_{n}+x_{n}^{q}\xi\right)  ^{a_{n}}.
\end{align*}
Upon expanding the right-hand side, each occurrence of $\xi$ comes from
choosing one of the $x_{r}^{q}\xi$ terms, and at most $d$ such choices can be
made (since $a_{1}+a_{2}+\cdots+a_{n}=d$). Thus $P^{i}(f)=0$ for $i>d$.
Moreover, the addends that involve $\xi^{d}$ will necessarily come from
picking $x_{r}^{q}\xi$ from each $x_{r}+x_{r}^{q}\xi$, so they will add up to%
\begin{align*}
&  \sum_{a_{1}+a_{2}+\cdots+a_{n}=d}\lambda_{a}\left(  x_{1}^{q}\xi\right)
^{a_{1}}\left(  x_{2}^{q}\xi\right)  ^{a_{2}}\cdots\left(  x_{n}^{q}%
\xi\right)  ^{a_{n}}\\
&  =\sum_{a_{1}+a_{2}+\cdots+a_{n}=d}\lambda_{a}x_{1}^{qa_{1}}x_{2}^{qa_{2}%
}\cdots x_{n}^{qa_{n}}\xi^{d}\\
&  =\left(  \sum_{a_{1}+a_{2}+\cdots+a_{n}=d}\lambda_{a}x_{1}^{a_{1}}%
x_{2}^{a_{2}}\cdots x_{n}^{a_{n}}\right)  ^{q}\xi^{d}%
\end{align*}
(since the map that sends each $c$ to $c^{q}$ is an $\mathbb{F}_{q}$-algebra
endomorphism). Hence,%
\[
P^{d}\left(  f\right)  =\left(  \sum_{a_{1}+a_{2}+\cdots+a_{n}=d}\lambda
_{a}x_{1}^{a_{1}}x_{2}^{a_{2}}\cdots x_{n}^{a_{n}}\right)  ^{q}=f^{q}.
\]
This proves the instability condition. The rest of (c) is easy: If
$f\in\mathbb{F}_{q}\left[  V\right]  $ is constant, then $f$ is homogeneous of
degree $0$, so the instability condition yields $P^{i}\left(  f\right)  =0$
for all $i>0$; whereas $P^{0}\left(  f\right)  =f$ follows from $P^{0}%
=\operatorname*{id}$. (Alternatively, all claims of (c) follow easily from
(g), since any polynomial is a linear combination of products of linear
forms.) \medskip
\end{noncompile}

(d) From (\ref{eq.def.P.Pi}), we have%
\begin{align*}
\sum_{k}P^{k}(fg)\xi^{k}  &  =P(\xi)(fg)=P(\xi)(f)\cdot P(\xi)(g)\qquad\left(
\text{since }P\left(  \xi\right)  \text{ is a ring morphism}\right) \\
&  =\left(  \sum_{i}P^{i}(f)\xi^{i}\right)  \left(  \sum_{j}P^{j}(g)\xi
^{j}\right)  .
\end{align*}
The Cartan formula follows by comparing $\xi^{k}$-coefficients. \medskip

(e) Extend the pullback $\alpha^{\ast}$ to an algebra morphism $\mathbb{F}%
_{q}[W]\left[  \xi\right]  \rightarrow\mathbb{F}_{q}[V]\left[  \xi\right]  $
by fixing $\xi$. Then, it suffices to prove that the diagram%
\[%
\begin{array}
[c]{ccc}%
\mathbb{F}_{q}[W] & \xrightarrow{\,P(\xi)\,} & \mathbb{F}_{q}[W]\left[
\xi\right] \\
\alpha^{\ast}\downarrow &  & \downarrow\alpha^{\ast}\\
\mathbb{F}_{q}[V] & \xrightarrow{\,P(\xi)\,} & \mathbb{F}_{q}[V]\left[
\xi\right]
\end{array}
\]
commutes (since the commutativity of (\ref{eq.prop.basic.diagram}) can then be
obtained by comparing $\xi^{i}$-coefficients). This is a diagram of
$\mathbb{F}_{q}$-algebra morphisms, so it suffices to check that the two
compositions are equal on all linear forms $\ell\in W^{\ast}$ (since these
linear forms generate $\mathbb{F}_{q}\left[  W\right]  $). But this is a
straightforward computation: For any $\ell\in W^{\ast}$, we have
\[
\alpha^{\ast}\bigl(P(\xi)(\ell)\bigr)=\alpha^{\ast}(\ell+\ell^{q}\xi
)=\ell\circ\alpha+(\ell\circ\alpha)^{q}\xi=P\left(  \xi\right)  \left(
\ell\circ\alpha\right)  =P(\xi)(\alpha^{\ast}\ell).
\]
Thus, (e) is proved. \medskip

(f) Let $M$ be a subset of $V^{\ast}$. Let $A$ be the $\mathbb{F}_{q}%
$-subalgebra of $\mathbb{F}_{q}\left[  V\right]  $ generated by $M$. We must
show that $P^{i}\left(  A\right)  \subseteq A$ for each $i\in\mathbb{N}$.
Clearly, it suffices to show that $P\left(  \xi\right)  \left(  A\right)
\subseteq A\left[  \xi\right]  $. Since $P\left(  \xi\right)  $ is an
$\mathbb{F}_{q}$-algebra morphism, this will follow if we can show that
$P\left(  \xi\right)  \left(  M\right)  \subseteq A\left[  \xi\right]  $
(since $M$ generates $A$ as an $\mathbb{F}_{q}$-algebra). But this is
straightforward: Each $m\in M$ is a linear form on $V$ and thus satisfies
$P\left(  \xi\right)  \left(  m\right)  =\underbrace{m}_{\in M\subseteq
A}+\underbrace{m^{q}}_{\in M^{q}\subseteq A}\xi\in A\left[  \xi\right]  $. So
part (f) is proved. \medskip

(g) Since $P\left(  \xi\right)  $ is an algebra morphism, we have
\begin{align*}
&  P\left(  \xi\right)  \left(  \ell_{1}\ell_{2}\cdots\ell_{d}\right) \\
&  =P\left(  \xi\right)  \left(  \ell_{1}\right)  \cdot P\left(  \xi\right)
\left(  \ell_{2}\right)  \cdot\cdots\cdot P\left(  \xi\right)  \left(
\ell_{d}\right) \\
&  =\left(  \ell_{1}+\ell_{1}^{q}\xi\right)  \cdot\left(  \ell_{2}+\ell
_{2}^{q}\xi\right)  \cdot\cdots\cdot\left(  \ell_{d}+\ell_{d}^{q}\xi\right)
\qquad\left(  \text{by (\ref{eq.def.P.P})}\right) \\
&  =\sum_{J\subseteq\left\{  1,2,\ldots,d\right\}  }\left(  \prod_{j\in J}%
\ell_{j}^{q}\xi\right)  \cdot\left(  \prod_{j\notin J}\ell_{j}\right)
\end{align*}
(by expanding the product into a sum of $2^{d}$ addends). By moving the $\xi$
factors out of the first product, we rewrite this further as
\[
P\left(  \xi\right)  \left(  \ell_{1}\ell_{2}\cdots\ell_{d}\right)
=\sum_{J\subseteq\left\{  1,2,\ldots,d\right\}  }\left(  \prod_{j\in J}%
\ell_{j}^{q}\right)  \cdot\left(  \prod_{j\notin J}\ell_{j}\right)  \cdot
\xi^{\left\vert J\right\vert }.
\]
Comparing $\xi^{i}$-coefficients in this equality, we obtain
\[
P^{i}\left(  \ell_{1}\ell_{2}\cdots\ell_{d}\right)  =\sum
_{\substack{J\subseteq\left\{  1,2,\ldots,d\right\}  ;\\\left\vert
J\right\vert =i}}\left(  \prod_{j\in J}\ell_{j}^{q}\right)  \cdot\left(
\prod_{j\notin J}\ell_{j}\right)  ,
\]
since $P^{i}\left(  \ell_{1}\ell_{2}\cdots\ell_{d}\right)  $ is defined to be
the $\xi^{i}$-coefficient of $P\left(  \xi\right)  \left(  \ell_{1}\ell
_{2}\cdots\ell_{d}\right)  $. This proves (g). \medskip

(c) The claims about constant $f$ are simply saying that $P\left(  \xi\right)
\left(  f\right)  =f$ when $f$ is constant; but this is clear since $P\left(
\xi\right)  $ is an $\mathbb{F}_{q}$-algebra morphism. It remains to prove the
claims about homogeneous $f$.

So let $f\in\mathbb{F}_{q}[V]$ be homogeneous of degree $d$. We must prove the
equalities%
\begin{align}
P^{i}(f)  &  =0\quad\text{for all }i>d,\qquad\text{and}%
\label{pf.prop.basic.c.1}\\
P^{d}(f)  &  =f^{q}. \label{pf.prop.basic.c.2}%
\end{align}
Both sides of each of these equalities are $\mathbb{F}_{q}$-linear in $f$
(since the Frobenius endomorphism $a\mapsto a^{q}$ is $\mathbb{F}_{q}%
$-linear). Thus, it suffices to prove these equalities in the case when $f$ is
a product of $d$ linear forms (since any homogeneous $f$ of degree $d$ can be
written as an $\mathbb{F}_{q}$-linear combination of such products). So let us
assume that $f$ is a product of $d$ linear forms. That is, $f=\ell_{1}\ell
_{2}\cdots\ell_{d}$ for some $\ell_{1},\ell_{2},\ldots,\ell_{d}\in V^{\ast}$.
Then,
\begin{align}
P^{i}\left(  f\right)   &  =P^{i}\left(  \ell_{1}\ell_{2}\cdots\ell_{d}\right)
\nonumber\\
&  =\sum_{\substack{J\subseteq\left\{  1,2,\ldots,d\right\}  ;\\\left\vert
J\right\vert =i}}\left(  \prod_{j\in J}\ell_{j}^{q}\right)  \cdot\left(
\prod_{j\notin J}\ell_{j}\right)  \label{pf.prop.basic.c.3}%
\end{align}
by part (g). If $i>d$, then this sum is empty, since there exist no
$i$-element subsets $J$ of $\left\{  1,2,\ldots,d\right\}  $ in this case;
hence, (\ref{pf.prop.basic.c.3}) simplifies to $P^{i}\left(  f\right)  =0$ in
this case. This proves (\ref{pf.prop.basic.c.1}). To prove
(\ref{pf.prop.basic.c.2}), we apply (\ref{pf.prop.basic.c.3}) to $i=d$,
obtaining%
\begin{align*}
P^{d}\left(  f\right)   &  =\sum_{\substack{J\subseteq\left\{  1,2,\ldots
,d\right\}  ;\\\left\vert J\right\vert =d}}\left(  \prod_{j\in J}\ell_{j}%
^{q}\right)  \cdot\left(  \prod_{j\notin J}\ell_{j}\right)  =\prod
_{j\in\left\{  1,2,\ldots,d\right\}  }\ell_{j}^{q}\\
&  =\ell_{1}^{q}\ell_{2}^{q}\cdots\ell_{d}^{q}=\left(  \ell_{1}\ell_{2}%
\cdots\ell_{d}\right)  ^{q}=f^{q}\qquad\left(  \text{since }\ell_{1}\ell
_{2}\cdots\ell_{d}=f\right)  .
\end{align*}
This proves (\ref{pf.prop.basic.c.2}). Thus, part (c) is proved.
\end{proof}

Parts (a) and (d) of Proposition \ref{prop.basic} make the sequence $\left(
P^{0},P^{1},P^{2},\ldots\right)  $ a so-called \emph{Hasse--Schmidt
derivation} (also known as a \emph{higher derivation}; see \cite[\S IV.9,
Definition 5]{JacobsonIII} or \cite[\S 1]{Hazewinkel}).

\begin{example}
[Powers of a linear form]\label{exa.powers-of-linform}Let $\ell\in V^{\ast}$
and $m\geq0$. Then
\[
P(\xi)(\ell^{m})=(\ell+\ell^{q}\xi)^{m}=\sum_{i=0}^{m}\binom{m}{i}\ell
^{m-i}\left(  \ell^{q}\xi\right)  ^{i}=\sum_{i=0}^{m}\binom{m}{i}%
\ell^{m+i\left(  q-1\right)  }\xi^{i},
\]
so
\begin{equation}
P^{i}(\ell^{m})=\binom{m}{i}\ell^{m+i(q-1)}.
\label{eq.exa.powers-of-linform.Pilm}%
\end{equation}
In particular,
\begin{equation}
P^{1}\left(  \ell^{m}\right)  =m\ell^{m+q-1}.
\label{eq.exa.powers-of-linform.P1lm}%
\end{equation}
When $q=2$, this simplifies to $P^{1}(\ell^{m})=m\ell^{m+1}$.

Suppose that $p=2$ (so $q$ is a power of $2$). We claim that $P^{1}P^{1}=0$.
Indeed, set $D=P^{1}$. By \eqref{eq:Cartan} and $P^{0}=\operatorname{id}$, the
map $D$ is a derivation. Hence, applying the Leibniz rule twice gives
\[
D^{2}(fg)=D^{2}(f)g+2D(f)D(g)+fD^{2}(g).
\]
Since the characteristic is $2$, the middle summand vanishes. Hence $D^{2}$ is
also a derivation. For each linear form $\ell$, we have
\begin{align*}
D^{2}(\ell)  &  =D(\ell^{q})\ \ \ \ \ \ \ \ \ \ \left(  \text{since }D\left(
\ell\right)  =P^{1}\left(  \ell\right)  =\ell^{q}\text{ by
(\ref{eq.exa.powers-of-linform.P1lm})}\right) \\
&  =P^{1}\left(  \ell^{q}\right)  =q\ell^{q+q-1}\ \ \ \ \ \ \ \ \ \ \left(
\text{by (\ref{eq.exa.powers-of-linform.P1lm})}\right) \\
&  =0.
\end{align*}
Thus the derivation $D^{2}$ vanishes on the algebra generators, and
consequently vanishes everywhere. That is, $D^{2}=0$, so that $P^{1}%
P^{1}=DD=D^{2}=0$.

See \cite[\S \S 1.1--1.3]{WalkerWood1} for more about the $q=2$ case.
\end{example}

\begin{remark}
\label{rmk:polring}We need not work with abstract vector spaces. We can just
as well define the operations $P\left(  \xi\right)  $ and $P^{i}$ directly on
polynomial rings $\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $:
First, we define $P\left(  \xi\right)  $ as the unique $\mathbb{F}_{q}%
$-algebra morphism $\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]
\rightarrow\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  \left[
\xi\right]  $ that sends each indeterminate $x_{i}$ to $x_{i}+x_{i}^{q}\xi$;
then we define $P^{i}$ (for each $i\in\mathbb{N}$) as the $\mathbb{F}_{q}%
$-linear map $\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]
\rightarrow\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $ that sends
each polynomial $f\in\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $
to the $\xi^{i}$-coefficient of $P\left(  \xi\right)  \left(  f\right)  $.
This elementary approach defines the same operations as our Definition
\ref{def.P} (upon identification of $\mathbb{F}_{q}\left[  x_{1},x_{2}%
,\ldots,x_{n}\right]  $ with $\mathbb{F}_{q}\left[  V\right]  $ for an
$n$-dimensional $\mathbb{F}_{q}$-vector space $V$), but obscures their full symmetry.

Note that if $m\leq n$, then the polynomial ring $\mathbb{F}_{q}\left[
x_{1},x_{2},\ldots,x_{m}\right]  $ canonically embeds into $\mathbb{F}%
_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $. This embedding (and, more
generally, any embedding of polynomial rings that is obtained by sending
indeterminates to indeterminates) respects all the Steenrod operations
$P\left(  \xi\right)  $ and $P^{i}$. This is completely obvious from the
concrete definition we just outlined, and somewhat less obvious from
Definition \ref{def.P} (although it is clear from Proposition \ref{prop.basic}%
(g)); this is arguably the only case where the concrete definition makes
anything easier.

\end{remark}

\section{The Steenrod algebra}

The product of two operations is their composition. Thus, for any
$a,b\in\mathbb{N}$, we have%
\[
P^{a}P^{b}=P^{a}\circ P^{b},
\]
so $P^{b}$ is applied first. (Despite the power-like notation, this
multiplication is not commutative.)

Let $\operatorname{Vect}_{\mathbb{F}_{q},\mathrm{fd}}$ be the category of
finite-dimensional $\mathbb{F}_{q}$-vector spaces, and let
\[
\mathcal{S}:\operatorname{Vect}_{\mathbb{F}_{q},\mathrm{fd}}^{\mathrm{op}%
}\longrightarrow\operatorname{Vect}_{\mathbb{F}_{q}},\qquad V\longmapsto
\mathbb{F}_{q}[V]
\]
be the vector-space-valued functor of Section~1. We do not require the
morphisms in the target category to preserve the grading or the
multiplication. Thus, a natural endomorphism of $\mathcal{S}$ is a family of
$\mathbb{F}_{q}$-linear maps $T_{V}:\mathbb{F}_{q}[V]\rightarrow\mathbb{F}%
_{q}[V]$ for all finite-dimensional $\mathbb{F}_{q}$-vector spaces $V$
commuting with the pullbacks $\alpha^{\ast}:\mathbb{F}_{q}\left[  W\right]
\rightarrow\mathbb{F}_{q}\left[  V\right]  $ of all linear maps $\alpha
:V\rightarrow W$. These natural endomorphisms form an $\mathbb{F}_{q}$-algebra
under componentwise addition, scalar multiplication and composition. By
naturality (Proposition \ref{prop.basic}(e)), each $P^{i}$ belongs to this
algebra. This algebra is denoted by $\operatorname{Nat}(\mathcal{S}%
,\mathcal{S})$, and its elements will henceforth be simply called
\emph{operations}.

\begin{definition}
The \emph{Steenrod algebra over $\mathbb{F}_{q}$}, denoted $\mathcal{A}_{q}$,
is the $\mathbb{F}_{q}$-subalgebra of $\operatorname{Nat}(\mathcal{S}%
,\mathcal{S})$ generated by the operations%
\[
P^{0}=1,\;P^{1},\;P^{2},\;P^{3},\ldots.
\]

\end{definition}

When $q=p=2$, this is the usual Steenrod algebra (with $P^{i}$ denoting
$\operatorname{Sq}^{i}$). When $q=p$ is odd, it is the reduced-power
subalgebra of the classical mod-$p$ Steenrod algebra, which also involves the
Bockstein operation. For arbitrary $q$, we work with the finite-field
generalization above; compare Wood's survey \cite[Lemma 1.14 and Theorem
1.15]{Wood}. Our grading is the algebraic one (linear forms have degree $1$).

An operation is called \emph{homogeneous of degree $e$} if it sends
homogeneous polynomials of degree $d$ to homogeneous polynomials of degree
$d+e$ for every $V$ and $d$. In particular, $P^{i}$ is homogeneous of degree
$(q-1)i$ (by Proposition \ref{prop.basic}(b)), and a composite $P^{i_{1}%
}P^{i_{2}}\cdots P^{i_{k}}$ is homogeneous of degree $(q-1)(i_{1}+i_{2}%
+\cdots+i_{k})$. The algebra $\mathcal{A}_{q}$ is thus graded by operation
degree: it is spanned by homogeneous operations, and a finite sum of
operations of distinct degrees can vanish only if each summand vanishes (as
one sees by applying it to homogeneous polynomials).

Naturality has an immediate invariant-theoretic consequence. If a finite group
$G$ acts linearly on $V$, then each $P^{i}$ commutes with the induced action
of $G$ on $\mathbb{F}_{q}[V]$. Therefore
\[
P^{i}\bigl(\mathbb{F}_{q}[V]^{G}\bigr)\subseteq\mathbb{F}_{q}[V]^{G}.
\]
Thus Steenrod operations produce new polynomial invariants from old ones. This
is one of the reasons that the algebraic construction is useful outside topology.

\begin{remark}
\label{rmk:porq}We follow \cite{Smith} in defining $\mathcal{A}_{q}$ to be an
$\mathbb{F}_{q}$-subalgebra of $\operatorname{Nat}(\mathcal{S},\mathcal{S})$.
It appears equally natural to consider the $\mathbb{F}_{p}$-subalgebra
$\mathcal{A}_{q}^{\prime}$ of $\operatorname{Nat}(\mathcal{S},\mathcal{S})$
generated by $P^{0},\ P^{1},\ P^{2},\ \ldots$; due to Theorem
\ref{thm:admissible-basis} below, we can identify the $\mathbb{F}_{q}$-algebra
$\mathcal{A}_{q}$ with the base-changed version $\mathbb{F}_{q}\otimes
_{\mathbb{F}_{p}}\mathcal{A}_{q}^{\prime}$ of this $\mathbb{F}_{p}$-algebra
$\mathcal{A}_{q}^{\prime}$. For $p=2$, the $\mathbb{F}_{p}$-algebra
$\mathcal{A}_{q}^{\prime}$ is studied (in a different guise) in \cite[\S 12.3]%
{WalkerWood1}.
\end{remark}

\section{The Bullett--Macdonald identity}

The operations $P^{i}$ are not freely generated. The relations among products
$P^{a}P^{b}$ are the Adem--Wu relations. We derive them from a compact
identity due to Bullett and Macdonald~\cite{BullettMacdonald} (see also
\cite[Proposition 4.2.3]{WalkerWood1} for the case $q=2$).

Let $t$ be a formal variable. In the polynomial ring $\mathbb{F}_{q}\left[
t\right]  $, set
\[
u=(1-t)^{q-1}\ \ \ \ \ \ \ \ \ \ \text{and}\ \ \ \ \ \ \ \ \ \ s=tu.
\]

Let $R$ be a polynomial algebra over $\mathbb{F}_{q}$ in auxiliary variables
(for example, $\mathbb{F}_{q}\left[  t\right]  $). Extend each $P^{i}$ to an
$R$-module endomorphism of $R\otimes_{\mathbb{F}_{q}}\mathbb{F}_{q}[V]$. For
$\lambda\in R$, set
\[
P(\lambda)=\sum_{i\geq0}\lambda^{i}P^{i}\in\operatorname*{End}\nolimits_{R}%
\left(  R\otimes_{\mathbb{F}_{q}}\mathbb{F}_{q}[V]\right)  .
\]
The sum is pointwise finite\footnote{A sum $\sum_{i\in I}f_{i}$ of linear maps
defined on an $R$-module $M$ is said to be \emph{pointwise finite} if for each
$m\in M$, there are only finitely many $i\in I$ for which $f_{i}\left(
m\right)  $ is nonzero.} by the instability condition (Proposition
\ref{prop.basic}(c)). The total operation $P(\lambda)$ is an $R$-algebra
endomorphism: it is obtained by extending $P(\xi)$ by $R$-linearity and
substituting $\lambda$ for $\xi$. In particular, $P(\lambda)$ fixes the
auxiliary variables, whereas $P^{i}$ annihilates them for $i>0$. Furthermore,%
\begin{equation}
P\left(  \lambda\right)  \left(  \ell\right)  =\ell+\ell^{q}\lambda
\ \ \ \ \ \ \ \ \ \ \text{for each }\ell\in V^{\ast}. \label{eq:Plaml}%
\end{equation}

\begin{lemma}
\label{lem:composite} Let $x,y,v,w\in R$ satisfy $x+y=v+w$ and $x^{q}y=v^{q}%
w$. Then,%
\[
P(x)P(y)=P(v)P(w).
\]

\end{lemma}

\begin{proof}
For each linear form $\ell\in V^{\ast}$, we have
\begin{align*}
P(x)P(y)(\ell)  &  =P(x)(\ell+\ell^{q}y)\ \ \ \ \ \ \ \ \ \ \left(
\text{since }P\left(  y\right)  \left(  \ell\right)  =\ell+\ell^{q}y\text{ by
(\ref{eq:Plaml})}\right) \\
&  =P\left(  x\right)  \left(  \ell\right)  +\left(  P\left(  x\right)
\left(  \ell\right)  \right)  ^{q}y\ \ \ \ \ \ \ \ \ \ \left(  \text{since
}P\left(  x\right)  \text{ is an }R\text{-algebra morphism}\right) \\
&  =\ell+\ell^{q}x+(\ell+\ell^{q}x)^{q}y\ \ \ \ \ \ \ \ \ \ \left(
\text{since }P\left(  x\right)  \left(  \ell\right)  =\ell+\ell^{q}x\text{ by
(\ref{eq:Plaml})}\right) \\
&  =\ell+\ell^{q}x+\left(  \ell^{q}+\ell^{q^{2}}x^{q}\right)
y\ \ \ \ \ \ \ \ \ \ \left(
\begin{array}
[c]{c}%
\text{since }c\mapsto c^{q}\text{ is a ring}\\
\text{endomorphism in characteristic }p
\end{array}
\right) \\
&  =\ell+(x+y)\ell^{q}+x^{q}y\ell^{q^{2}}%
\end{align*}
and similarly%
\[
P\left(  v\right)  P\left(  w\right)  \left(  \ell\right)  =\ell+(v+w)\ell
^{q}+v^{q}w\ell^{q^{2}}.
\]
The right-hand sides are equal because of $x+y=v+w$ and $x^{q}y=v^{q}w$.
Hence, the left-hand sides are equal as well. Thus the maps $P(x)P(y)$ and
$P(v)P(w)$ agree on all linear forms $\ell\in V^{\ast}$. As both maps are
$R$-algebra endomorphisms, and the linear forms generate $R\otimes
_{\mathbb{F}_{q}}\mathbb{F}_{q}[V]$ as an $R$-algebra, the two endomorphisms
are equal.
\end{proof}

\begin{theorem}
[Bullett--Macdonald identity]\label{thm:BM}We have%
\begin{equation}
P(s)P(1)=P(u)P(t^{q}) \label{eq:BM}%
\end{equation}
as $\mathbb{F}_{q}[t]$-algebra endomorphisms of $\mathbb{F}_{q}[V][t]$.
\end{theorem}

\begin{proof}
We have $u=(1-t)^{q-1}$. Multiplying this by $1-t$, we obtain $\left(
1-t\right)  u=\left(  1-t\right)  ^{q}=1-t^{q}$ (since $c\mapsto c^{q}$ is a
ring endomorphism in characteristic $p$). Hence, $1-t^{q}=\left(  1-t\right)
u=u-\underbrace{tu}_{=s}=u-s$, so that $s+1=u+t^{q}$. Together with
$s^{q}1=s^{q}=\left(  tu\right)  ^{q}=t^{q}u^{q}=u^{q}t^{q}$, this allows us
to apply Lemma~\ref{lem:composite} with $R=\mathbb{F}_{q}[t]$, $(x,y)=(s,1)$
and $(v,w)=(u,t^{q})$. Thus we obtain $P(s)P(1)=P(u)P(t^{q})$, as desired.
\end{proof}

Let us expand the Bullett--Macdonald identity (\ref{eq:BM}) in terms of the
Steenrod reduced powers $P^{i}$. Rewriting each of the four factors $P\left(
s\right)  ,\ P\left(  1\right)  ,\ P\left(  u\right)  ,\ P\left(
t^{q}\right)  $ in (\ref{eq:BM}) using the definition $P(\lambda)=\sum
_{i\geq0}\lambda^{i}P^{i}$, we obtain%
\[
\left(  \sum_{i\geq0}s^{i}P^{i}\right)  \left(  \sum_{i\geq0}P^{i}\right)
=\left(  \sum_{i\geq0}u^{i}P^{i}\right)  \left(  \sum_{i\geq0}t^{qi}%
P^{i}\right)  .
\]
Upon expanding both sides, this becomes%
\begin{equation}
\sum_{i,j\geq0}s^{i}P^{i}P^{j}=\sum_{i,j\geq0}u^{i}t^{qj}P^{i}P^{j}.
\label{eq:BM-exp}%
\end{equation}
This is an equality of infinite sums that are pointwise finite. If $V$ is any
finite-dimensional $\mathbb{F}_{q}$-vector space, and if $f\in\mathbb{F}%
_{q}[V]$ be any homogeneous polynomial of degree $d$, then we can apply the
equality (\ref{eq:BM-exp}) to $f$, obtaining%
\begin{equation}
\sum_{i,j\geq0}s^{i}(P^{i}P^{j})(f)=\sum_{i,j\geq0}u^{i}t^{qj}(P^{i}P^{j})(f),
\label{eq:BM-exp-f}%
\end{equation}
which is an equality in the ordinary polynomial ring $\mathbb{F}_{q}[V][t]$:
Indeed, we have $P^{j}\left(  f\right)  =0$ for all $j>d$ (by the instability
condition), and furthermore $\left(  P^{i}P^{j}\right)  \left(  f\right)  =0$
for all $i>d+j\left(  q-1\right)  $ (again by the instability condition, this
time applied to $P^{j}\left(  f\right)  $ instead of $f$, because Proposition
\ref{prop.basic}(b) shows that $P^{j}\left(  f\right)  $ is homogeneous of
degree $d+j\left(  q-1\right)  $); therefore only finitely many addends of the
infinite sum $\sum_{i,j\geq0}s^{i}(P^{i}P^{j})(f)$ are nonzero (only the
addends with $j\leq d$ and $i\leq d+j\left(  q-1\right)  $), and likewise only
finitely many addends of the infinite sum $\sum_{i,j\geq0}u^{i}t^{qj}%
(P^{i}P^{j})(f)$ are nonzero (only the addends with $j\leq d$ and $i\leq
d+j\left(  q-1\right)  $).

\section{A binomial identity for polynomial coefficient extraction}

We use the following coefficient-extraction notation: If $K$ is a commutative
ring, $z$ is an indeterminate and $F(z)=\sum_{k\geq0}c_{k}z^{k}\in K[z]$, then
$[z^{a}]F(z)$ denotes the coefficient $c_{a}\in K$ (with $c_{a}=0$ for $a<0$).
In a polynomial ring in several indeterminates, taking the coefficient of a
power of one of them means treating the other indeterminates as part of the
coefficient ring. For example,
\[
[x^{2}](x^{2}y+xy^{2})=y\qquad\text{and}\qquad[y][x^{2}](x^{2}y+xy^{2})=1.
\]
Thus a coefficient taken with respect to just one indeterminate can itself be
a polynomial in the remaining indeterminates.

By comparing $t^{m}$-coefficients in (\ref{eq:BM-exp}), we can obtain explicit
identities between sums of products of Steenrod reduced powers. For example,
comparing $t^{1}$-coefficients yields (after some simplifications, which are
left to the reader as a tangential exercise)
\begin{equation}
\sum_{j\geq0}P^{1}P^{j}=\sum_{i\geq0}iP^{i}P^{0}
\label{eq:t1-comparison-in-BM}%
\end{equation}
(which, of course, can be simplified further using $P^{0}=\operatorname*{id}$).

\begin{noncompile}
Proof details: Recall that $s=t(1-t)^{q-1}$, so that
\[
\left[  t^{1}\right]  s^{i}=%
\begin{cases}
1, & \text{if }i=1;\\
0, & \text{otherwise}.
\end{cases}
\]
On the other hand, $u^{i}t^{qj}=(1-t)^{(q-1)i}t^{qj}$; hence,
\[
\left[  t^{1}\right]  \left(  u^{i}t^{qj}\right)  =%
\begin{cases}
-(q-1)i=i, & \text{if }j=0;\\
0, & \text{if }j>0
\end{cases}
\qquad\text{in }\mathbb{F}_{q}.
\]
(Here we have used $q\geq2$ and $q=0$ in $\mathbb{F}_{q}$.) Thus, comparing
$t^{1}$-coefficients in (\ref{eq:BM-exp}) yields (\ref{eq:t1-comparison-in-BM}).
\end{noncompile}


These identities are a first answer to the question \textquotedblleft what
relations do the Steenrod reduced powers satisfy?\textquotedblright. However,
we need not content ourselves with this answer, as these identities do not
qualify as reduction rules: neither side is visibly simpler than the other. It
turns out that there is a better way to repackage the Bullett--Macdonald
identity, ensuring that the left-hand sides of the resulting identities
contain a single product $P^{i}P^{j}$. The resulting identities are known as
the \emph{Adem--Wu relations}. Moreover, these identities have the additional
advantage of relating \textbf{finite} sums of products, as opposed to infinite
ones as in (\ref{eq:t1-comparison-in-BM}).

To obtain these relations, we will use a sequence of polynomials $H_{a}\left(
t\right)  $ and a lemma (Lemma \ref{lem:coefficient}) that will allow us to
extract coefficients from certain products. This all will look rather
unmotivated and artificial; Appendix \ref{sec:LB} will explain how it actually
arises from Lagrange--B\"{u}rmann inversion, which is a more conceptual
reformulation of Smith's residue computation \cite{Smith}. In this section, we
shall instead prove all we need with the most elementary tools possible. We
have separated the parts of the proof as far as possible according to their
generalizability: some are general properties of binomial coefficients, some
are specific to characteristic $p$; nothing in this section concerns the
Steenrod algebra specifically. In the next section, we will then apply these
tools to the Steenrod algebra, obtaining the Adem--Wu identities.\footnote{For
the case $q=2$, a derivation from the Bullett--Macdonald identity using a
change of variable in a formal power series ring is given in \cite[Proposition
4.2.4]{WalkerWood1}; in particular, the restriction to a fixed homogeneous
degree below also appears there.}

We use generalized binomial coefficients: for $N\in\mathbb{Z}$ and
$r\in\mathbb{N}$, let
\begin{equation}
\binom{N}{r}=\dfrac{N\left(  N-1\right)  \left(  N-2\right)  \cdots\left(
N-r+1\right)  }{r!}\in\mathbb{Z}, \label{eq:binom-def}%
\end{equation}
and set $\binom{N}{r}=0$ for $r\notin\mathbb{N}$. In particular, we have the
\emph{upper negation formula}
\begin{equation}
(-1)^{k}\binom{-N-1}{k}=\binom{N+k}{k}\qquad\text{for all }N\in\mathbb{Z}%
\text{ and }k\in\mathbb{N}. \label{eq:binom-negation}%
\end{equation}
When used as coefficients in $\mathbb{F}_{q}$, these integers are mapped to
its prime subfield $\mathbb{F}_{p}$. We recall a well-known identity for
generalized binomial coefficients:

\begin{lemma}
[Vandermonde convolution identity]\label{lem:vdmNZ}Let $A\in\mathbb{N}$,
$B\in\mathbb{Z}$ and $k\in\mathbb{N}$. Then,%
\[
\sum_{i=0}^{k}\binom{A}{i}\binom{B}{k-i}=\binom{A+B}{k}.
\]

\end{lemma}

\begin{proof}
This easily follows by induction on $A$ using Pascal's identity.

(In fact, Lemma \ref{lem:vdmNZ} can be generalized further: $A$ can be any
integer, not necessarily nonnegative. More generally, $A$ and $B$ can be
rational numbers or elements of any commutative $\mathbb{Q}$-algebra, provided
that our definition of binomial coefficients is generalized accordingly.
However, induction on $A$ works only for the case $A\in\mathbb{N}$; the
generalizations require different proofs, such as the ones given in
\cite[Theorem 3.29]{detnotes}.)
\end{proof}

Return now to the polynomials of Section~3: namely, $u=(1-t)^{q-1}$ and
$s=tu$, both of which are polynomials in the single indeterminate $t$ over
$\mathbb{F}_{q}$. We seek a way to extract one particular summand from a
linear combination of powers of the polynomial $s$ by just multiplying by
another polynomial and then taking an ordinary coefficient of $t$.
Lagrange--B\"{u}rmann inversion suggests the following polynomial: For each
$a\in\mathbb{N}$, set
\begin{equation}
H_{a}(t)=\sum_{k=0}^{a}\binom{(q-1)a+k}{k}t^{k}\in\mathbb{F}_{q}[t].
\label{eq:Ha}%
\end{equation}
The next lemma shows that it does what we want. Its proof uses only
polynomials and elementary binomial coefficient identities.

\begin{lemma}
\label{lem:coefficient} Let $a,m,r\in\mathbb{N}$. Then,
\begin{equation}
\left[  t^{a}\right]  \left(  H_{a}(t)u^{m}t^{r}\right)  =(-1)^{a-r}%
\binom{(q-1)(m-a)-1}{a-r}. \label{eq:coefficient}%
\end{equation}
In particular,
\begin{equation}
\left[  t^{a}\right]  \left(  H_{a}(t)s^{r}\right)  =%
\begin{cases}
1, & \text{if }r=a;\\
0, & \text{if }r\neq a.
\end{cases}
\label{eq:Ha-duality}%
\end{equation}
(Note that (\ref{eq:coefficient}) would hold for any base ring instead of
$\mathbb{F}_{q}$, but (\ref{eq:Ha-duality}) requires $q$ to be $0$ in the base ring.)
\end{lemma}

\begin{proof}
We begin by proving (\ref{eq:coefficient}).

First, if $r>a$, then both sides of \eqref{eq:coefficient} are zero: the
polynomial on the left-hand side is divisible by $t^{r}$, whereas the binomial
coefficient on the right-hand side has a negative lower index. Thus, for the
rest of the proof of \eqref{eq:coefficient}, assume that $r\leq a$, and set
$k=a-r$. Hence,%
\[
\left[  t^{a}\right]  \left(  H_{a}(t)u^{m}t^{r}\right)  =[t^{k}]\left(
H_{a}(t)u^{m}\right)  .
\]

By \eqref{eq:binom-negation} (with $k$ renamed as $h$), the polynomial
\eqref{eq:Ha} can be rewritten as
\[
H_{a}(t)=\sum_{h=0}^{a}(-1)^{h}\binom{-(q-1)a-1}{h}t^{h}.
\]
On the other hand,
\[
u^{m}=(1-t)^{(q-1)m}=\sum_{i\geq0}\left(  -1\right)  ^{i}\dbinom{\left(
q-1\right)  m}{i}t^{i}%
\]
by the binomial theorem. Multiplying these two equalities, we obtain%
\begin{align*}
H_{a}(t)u^{m}  &  =\left(  \sum_{h=0}^{a}(-1)^{h}\binom{-(q-1)a-1}{h}%
t^{h}\right)  \left(  \sum_{i\geq0}\left(  -1\right)  ^{i}\dbinom{\left(
q-1\right)  m}{i}t^{i}\right) \\
&  =\left(  \sum_{i\geq0}\left(  -1\right)  ^{i}\dbinom{\left(  q-1\right)
m}{i}t^{i}\right)  \left(  \sum_{h=0}^{a}(-1)^{h}\binom{-(q-1)a-1}{h}%
t^{h}\right)
\end{align*}
and therefore (by the Cauchy product)
\begin{align*}
&  [t^{k}]\left(  H_{a}(t)u^{m}\right) \\
&  =\sum_{i=0}^{k}(-1)^{i}\binom{(q-1)m}{i}(-1)^{k-i}\binom{-(q-1)a-1}%
{k-i}\qquad\left(  \text{since }k\leq a\right) \\
&  =\left(  -1\right)  ^{k}\sum_{i=0}^{k}\binom{(q-1)m}{i}\binom
{-(q-1)a-1}{k-i}\\
&  =\left(  -1\right)  ^{k}\dbinom{\left(  q-1\right)  m+\left(  -\left(
q-1\right)  a-1\right)  }{k}\\
&  \qquad\qquad\qquad\left(  \text{by Lemma \ref{lem:vdmNZ}, applied to
}A=\left(  q-1\right)  m\text{ and }B=-\left(  q-1\right)  a-1\right) \\
&  =(-1)^{k}\binom{(q-1)(m-a)-1}{k}.
\end{align*}
This proves \eqref{eq:coefficient}, since $a-r=k$ and $[t^{a}]\left(
H_{a}(t)u^{m}t^{r}\right)  =[t^{k}]\left(  H_{a}(t)u^{m}\right)  $.

It remains to prove \eqref{eq:Ha-duality}. Since $s^{r}=u^{r}t^{r}$ (because
$s=tu=ut$), the left-hand side is precisely the left-hand side of
\eqref{eq:coefficient} for $m=r$. If $r>a$, its right-hand side is zero.
Otherwise, let $k=a-r\in\mathbb{N}$. Then, \eqref{eq:coefficient} gives us
\begin{align}
\left[  t^{a}\right]  \left(  H_{a}(t)s^{r}\right)   &  =(-1)^{k}%
\binom{-(q-1)k-1}{k}\qquad\left(  \text{since }m-a=r-a=-k\right) \nonumber\\
&  =\binom{(q-1)k+k}{k}\qquad\text{(by \eqref{eq:binom-negation})}\nonumber\\
&  =\binom{qk}{k}. \label{eq:qk-bin-k}%
\end{align}
If $k=0$ (that is, if $r=a$), this is $1$, as desired. If $k>0$, we claim that
$\dbinom{qk}{k}=0$ in $\mathbb{F}_{q}$. Indeed, the absorption identity for
binomial coefficients says that
\[
\dbinom{A}{B}=\dfrac{A}{B}\dbinom{A-1}{B-1}\qquad\text{in }\mathbb{Q}%
\]
for all $A\in\mathbb{Z}$ and $B\in\left\{  1,2,3,\ldots\right\}  $ (this
follows quite easily from \eqref{eq:binom-def}). Applying this to $A=qk$ and
$B=k$, we obtain $\dbinom{qk}{k}=\dfrac{qk}{k}\dbinom{qk-1}{k-1}%
=q\dbinom{qk-1}{k-1}$, which is an equality in $\mathbb{Z}$ (since the
denominator has disappeared). The latter shows that $\dbinom{qk}{k}$ is
divisible by $q$ and thus by $p$ (since $q=p^{\nu}$ is a nontrivial power of
$p$). That is, $\dbinom{qk}{k}=0$ in $\mathbb{F}_{q}$. This, in combination
with (\ref{eq:qk-bin-k}), establishes \eqref{eq:Ha-duality}.
\end{proof}

\section{The Adem--Wu relations}

A monomial $P^{i_{1}}P^{i_{2}}\cdots P^{i_{k}}$ in the generators $P^{i}$ of
the Steenrod algebra $\mathcal{A}_{q}$ is called \emph{admissible} if
$i_{h}\geq qi_{h+1}$ for all $1\leq h<k$, and \emph{inadmissible}
otherwise.\footnote{Note that admissibility is a property of a monomial viewed
as a formal expression: e.g., the two monomials $P^{1}P^{0}$ and $P^{0}P^{1}$
are equal, but the former is admissible whereas the latter is not.} In
particular, the two-factor monomial $P^{a}P^{b}$ is inadmissible if and only
if $a<qb$. The Adem--Wu relations (see \cite{Adem,Wu,Smith}) express these
inadmissible two-factor monomials in terms of admissible ones. We will prove
an identity valid for all $a,b\in\mathbb{N}$, which specializes to these
relations when $a<qb$.

We first split the Bullett--Macdonald identity into finite polynomial
identities. Recall that $u=(1-t)^{q-1}$ and $s=tu$. Throughout this section,
for any (possibly noncommutative) $\mathbb{F}_{q}$-algebra $B$, the notation
$B[t]$ denotes the polynomial algebra over $B$ in a central indeterminate $t$.
In particular, the scalar polynomials from $\mathbb{F}_{q}[t]$ commute with
every element of $B[t]$.

\begin{proposition}
[Homogeneous Bullett--Macdonald identities]\label{prop:BM-degree} For every
$n\in\mathbb{N}$, we have
\begin{equation}
\sum_{i+j=n}s^{i}P^{i}P^{j}=\sum_{i+j=n}u^{i}t^{qj}P^{i}P^{j} \qquad\text{in
}\mathcal{A}_{q}[t], \label{eq:BM-degree}%
\end{equation}
where the indices $i,j$ in both sums range over $\mathbb{N}$.
\end{proposition}

\begin{proof}
Let $V$ be any finite-dimensional $\mathbb{F}_{q}$-vector space, and let
$f\in\mathbb{F}_{q}[V]$ be any homogeneous polynomial of degree $d$. Recall
from Section~3 that \eqref{eq:BM-exp-f} is an equality of polynomials in
$\mathbb{F}_{q}[V][t]$.

Set $e=d+(q-1)n$. Extend the grading of $\mathbb{F}_{q}[V]$ to $\mathbb{F}%
_{q}[V][t]$ by giving $t$ degree $0$. Let
\[
\pi_{e}:\mathbb{F}_{q}[V][t]\longrightarrow\mathbb{F}_{q}[V][t]
\]
be the $\mathbb{F}_{q}[t]$-linear projection onto its homogeneous component of
degree $e$.

For any $i,j\in\mathbb{N}$, Proposition \ref{prop.basic}(b) shows that
$(P^{i}P^{j})(f)$ is homogeneous of degree $d+(q-1)(i+j)$. Since $q-1>0$, we
have
\[
d+(q-1)(i+j)=e\quad\Longleftrightarrow\quad i+j=n.
\]
Consequently,
\begin{equation}
\pi_{e}\left(  (P^{i}P^{j})(f)\right)  =%
\begin{cases}
(P^{i}P^{j})(f), & \text{if }i+j=n;\\
0, & \text{otherwise}.
\end{cases}
\label{eq:AW-projection}%
\end{equation}
Applying $\pi_{e}$ to both sides of \eqref{eq:BM-exp-f}, and using its
$\mathbb{F}_{q}[t]$-linearity, we obtain
\[
\sum_{i,j\geq0}s^{i}\pi_{e}\left(  (P^{i}P^{j})(f)\right)  =\sum_{i,j\geq
0}u^{i}t^{qj}\pi_{e}\left(  (P^{i}P^{j})(f)\right)  .
\]
By \eqref{eq:AW-projection}, this simplifies to
\begin{equation}
\sum_{i+j=n}s^{i}(P^{i}P^{j})(f)=\sum_{i+j=n}u^{i}t^{qj}(P^{i}P^{j})(f).
\label{eq:BM-degree-f}%
\end{equation}

We have thus proved \eqref{eq:BM-degree-f} for each homogeneous $f
\in\mathbb{F}_{q}[V]$. But both sides of \eqref{eq:BM-degree-f} are
$\mathbb{F}_{q}$-linear in $f$. Since every polynomial in $\mathbb{F}_{q}[V]$
is a sum of homogeneous polynomials, \eqref{eq:BM-degree-f} holds for every
$f\in\mathbb{F}_{q}[V]$. Comparing the coefficients of each power of $t$ in
this equality gives an equality of two linear maps on $\mathbb{F}_{q}[V]$. As
$V$ was arbitrary, these coefficients are equal as natural operations. This is
precisely \eqref{eq:BM-degree} in $\mathcal{A}_{q}[t]$.
\end{proof}

The remaining step, which extracts the coefficient of $t^{a}$ after
multiplication by $H_{a}(t)$, is purely algebraic: it can be performed in any
$\mathbb{F}_{q}$-algebra. We formulate it in this generality, as we will use
it again in Section~\ref{sec:Hopf}.

\begin{lemma}
[From Bullett--Macdonald to Adem--Wu]\label{lem:BM-to-AW} Let $B$ be an
$\mathbb{F}_{q}$-algebra, let $n\in\mathbb{N}$, and let $Q^{0},Q^{1}%
,\ldots,Q^{n}$ be elements of $B$ (the superscripts are labels, not powers).
Assume that
\begin{equation}
\sum_{i+j=n}s^{i}Q^{i}Q^{j}=\sum_{i+j=n}u^{i}t^{qj}Q^{i}Q^{j} \qquad\text{in
}B[t]. \label{eq:BM-Q}%
\end{equation}
Then, for every $a,b\in\mathbb{N}$ with $a+b=n$, we have
\begin{equation}
Q^{a}Q^{b}=\sum_{j=0}^{\lfloor a/q\rfloor}(-1)^{a-qj} \binom{(q-1)(b-j)-1}%
{a-qj}Q^{a+b-j}Q^{j} \qquad\text{in }B. \label{eq:AW-Q}%
\end{equation}

\end{lemma}

\begin{proof}
Fix $a,b\in\mathbb{N}$ with $a+b=n$. Substituting $j=n-i$ on the left-hand
side of \eqref{eq:BM-Q} and $i=n-j$ on the right-hand side, we can rewrite it
as
\[
\sum_{i=0}^{n}s^{i}Q^{i}Q^{n-i}=\sum_{j=0}^{n}u^{n-j}t^{qj}Q^{n-j}Q^{j}.
\]
Multiplying both sides by the polynomial $H_{a}(t)$ defined in \eqref{eq:Ha},
and subsequently taking the coefficient of $t^{a}$, we obtain
\begin{align}
&  [t^{a}]\left(  H_{a}(t)\sum_{i=0}^{n}s^{i}Q^{i}Q^{n-i}\right) \nonumber\\
&  \qquad=[t^{a}]\left(  H_{a}(t)\sum_{j=0}^{n}u^{n-j}t^{qj}Q^{n-j}%
Q^{j}\right)  . \label{eq:AW-extract}%
\end{align}
The coefficient-extraction map $[t^{a}]:B[t]\longrightarrow B$ is right
$B$-linear (as is seen by multiplying a polynomial by a constant element of
$B$ on the right). Thus, the left-hand side of \eqref{eq:AW-extract} equals
\begin{align*}
\left[  t^{a}\right]  \left(  H_{a}(t)\sum_{i=0}^{n}s^{i}Q^{i}Q^{n-i}\right)
&  =\sum_{i=0}^{n}\underbrace{[t^{a}]\left(  H_{a}(t)s^{i}\right)
}_{\substack{=\,%
\begin{cases}
1, & \text{if }i=a;\\
0, & \text{otherwise}%
\end{cases}
\\\text{(by \eqref{eq:Ha-duality})}}}Q^{i}Q^{n-i}\\
&  =Q^{a}Q^{n-a}\qquad\left(  \text{since }0\leq a\leq n\right) \\
&  =Q^{a}Q^{b}\qquad\left(  \text{since }n=a+b\right)  .
\end{align*}
Similarly, the right-hand side of \eqref{eq:AW-extract} equals
\begin{align*}
\left[  t^{a}\right]  \left(  H_{a}(t)\sum_{j=0}^{n}u^{n-j}t^{qj}Q^{n-j}%
Q^{j}\right)   &  =\sum_{j=0}^{n}[t^{a}]\left(  H_{a}(t)u^{n-j}t^{qj}\right)
Q^{n-j}Q^{j}\\
&  =\sum_{j=0}^{n}C_{j}Q^{n-j}Q^{j},
\end{align*}
where we have set
\[
C_{j}=[t^{a}]\left(  H_{a}(t)u^{n-j}t^{qj}\right)  \in\mathbb{F}_{q}%
\qquad\text{for each }j\in\{0,1,\ldots,n\}.
\]
Substituting these two computations into \eqref{eq:AW-extract}, we obtain
\begin{equation}
Q^{a}Q^{b}=\sum_{j=0}^{n}C_{j}Q^{n-j}Q^{j}. \label{eq:AW-C}%
\end{equation}
It remains to determine the coefficients $C_{j}$. For each $j\in
\{0,1,\ldots,n\}$, we have
\begin{align}
C_{j}  &  =[t^{a}]\left(  H_{a}(t)u^{n-j}t^{qj}\right) \nonumber\\
&  =(-1)^{a-qj}\binom{(q-1)(n-j-a)-1}{a-qj}\nonumber\\
&  \qquad\qquad\left(  \text{by \eqref{eq:coefficient}, applied to
}m=n-j\text{ and }r=qj\right) \nonumber\\
&  =(-1)^{a-qj}\binom{(q-1)(b-j)-1}{a-qj}\qquad\left(  \text{since
}n=a+b\right)  . \label{eq:Cj=binom}%
\end{align}
In particular, $C_{j}=0$ whenever $j>\lfloor a/q\rfloor$, since then $a-qj<0$.
Since $\lfloor a/q\rfloor\leq a\leq n$, we can thus replace the upper limit of
the summation in \eqref{eq:AW-C} by $\lfloor a/q\rfloor$, obtaining
\begin{align*}
Q^{a}Q^{b}  &  =\sum_{j=0}^{\lfloor a/q\rfloor}C_{j}Q^{n-j}Q^{j}\\
&  =\sum_{j=0}^{\lfloor a/q\rfloor}(-1)^{a-qj}\binom{(q-1)(b-j)-1}%
{a-qj}Q^{a+b-j}Q^{j}%
\end{align*}
(by \eqref{eq:Cj=binom} and by $n=a+b$). This proves \eqref{eq:AW-Q}.
\end{proof}

Applying this lemma to the reduced powers themselves now gives the desired identity.

\begin{theorem}
[Adem--Wu identity]\label{thm:AW} Let $a,b\in\mathbb{N}$. Then, in
$\mathcal{A}_{q}$, we have
\begin{equation}
P^{a}P^{b}=\sum_{j=0}^{\lfloor a/q\rfloor}(-1)^{a-qj} \binom{(q-1)(b-j)-1}%
{a-qj}P^{a+b-j}P^{j}. \label{eq:AW}%
\end{equation}

\end{theorem}

\begin{proof}
Apply Lemma \ref{lem:BM-to-AW} with $n=a+b$, $B=\mathcal{A}_{q}$ and
$Q^{i}=P^{i}$ for each $0\leq i\leq n$. The hypothesis \eqref{eq:BM-Q} is
guaranteed by Proposition \ref{prop:BM-degree}.
\end{proof}

Appendix \ref{sec:AW-Cartan} gives a direct proof of Theorem \ref{thm:AW} that
does not use the Bullett--Macdonald identity. It generalizes \cite[Proposition
3.2.1]{WalkerWood1} from $q=2$ to arbitrary $q$. The above derivation,
however, has the advantage that Lemma \ref{lem:BM-to-AW} works in an arbitrary
$\mathbb{F}_{q}$-algebra; this lemma will be useful again in Section
\ref{sec:Hopf}.

\begin{corollary}
[Adem--Wu relations]\label{cor:AW} If $a,b\in\mathbb{N}$ satisfy $a<qb$, then
\eqref{eq:AW} expresses the inadmissible product $P^{a}P^{b}$ as a linear
combination of admissible two-factor products, with coefficients in
$\mathbb{F}_{p}$.
\end{corollary}

\begin{proof}
For each $j\in\left\{  0,1,\ldots,\lfloor a/q\rfloor\right\}  $, we have
$qj\leq a<qb$. Hence, $j<b$ and therefore
\[
a+b-j=\underbrace{a}_{\geq qj}+\underbrace{(b-j)}_{>0}>qj.
\]
Thus each product $P^{a+b-j}P^{j}$ on the right-hand side of \eqref{eq:AW} is
admissible. Furthermore, $a+b-j>a$ (since $j<b$), so this product is different
as a formal monomial from $P^{a}P^{b}$. Finally, each coefficient
\[
(-1)^{a-qj}\binom{(q-1)(b-j)-1}{a-qj}
\]
in \eqref{eq:AW} is the image of an integer in $\mathbb{F}_{q}$, and thus
belongs to the prime subfield $\mathbb{F}_{p}$.
\end{proof}

If instead $a\geq qb$, the index $j=b$ occurs in \eqref{eq:AW}, and the
corresponding addend is
\[
(-1)^{a-qb}\binom{(q-1)(b-b)-1}{a-qb}P^{a+b-b}P^{b}=\underbrace{(-1)^{a-qb}%
\binom{-1}{a-qb}}_{=\,1\ \text{(by \eqref{eq:binom-negation} with }%
N=0\text{)}}P^{a}P^{b}=P^{a}P^{b}.
\]
Thus, in this case, the right-hand side already contains the left-hand side.
This explains why Smith imposes the inequality $a<qb$ in his statement of the
Adem--Wu relations \cite[\S 2]{Smith}: it makes the identity a rewriting rule
that removes the original inadmissible pair.

\begin{example}
[The case $a=1$]\label{exa:AW-a1}Let $n$ be a positive integer. Theorem
\ref{thm:AW}, applied to $a=1$ and $b=n-1$, yields
\begin{align}
P^{1}P^{n-1}  &  =\underbrace{(-1)^{1}}_{=-1}\underbrace{\binom{(q-1)(n-1)-1}%
{1}}_{=\left(  q-1\right)  \left(  n-1\right)  -1}P^{n}\underbrace{P^{0}%
}_{=\operatorname*{id}}\qquad\left(  \text{since }\lfloor1/q\rfloor=0\right)
\nonumber\\
&  =\left(  1-(q-1)(n-1)\right)  P^{n}\nonumber\\
&  =nP^{n}\qquad\left(  \text{since }q=0\text{ in }\mathbb{F}_{q}\right)  .
\label{eq:exa:AW-a1:1n-1}%
\end{align}
We can also obtain this same identity directly from
\eqref{eq:t1-comparison-in-BM}, by composing both sides with the projection
onto the $\left(  d+\left(  q-1\right)  n\right)  $-th homogeneous component
(when acting on homogeneous polynomials of degree $d$); we leave the details
to the interested reader).

\begin{noncompile}
We can also obtain this same identity directly from
\eqref{eq:t1-comparison-in-BM}. Indeed, recall that each operation $P^{i}$ is
homogeneous of degree $(q-1)i$. Thus, $P^{1}P^{j}$ is homogeneous of degree
$(q-1)(1+j)$, whereas $iP^{i}P^{0}$ is homogeneous of degree $(q-1)i$.
Comparing the components of operation degree $(q-1)n$ on both sides of
\eqref{eq:t1-comparison-in-BM} (or, equivalently, applying both sides to a
homogeneous polynomial of degree $d$ and then taking the homogeneous component
of degree $d+(q-1)n$), we obtain
\[
P^{1}P^{n-1}=nP^{n}P^{0}=nP^{n}.
\]
This is the identity just found. In this example, no nontrivial use of the
polynomial $H_{a}(t)$ is needed: \eqref{eq:Ha} gives $H_{1}(t)=1+qt=1$ in
$\mathbb{F}_{q}[t]$.
\end{noncompile}

When $n=q$, the identity (\ref{eq:exa:AW-a1:1n-1}) simplifies further to
$P^{1}P^{q-1}=0$ (since $q=0$ in $\mathbb{F}_{q}$). In particular, for $q=2$,
this becomes $P^{1}P^{1}=0$, which we already found in Example
\ref{exa.powers-of-linform} above. This is the relation usually written
$\operatorname{Sq}^{1}\operatorname{Sq}^{1}=0$, but here we are using the
uniform notation $P^{i}$.
\end{example}

\begin{noncompile}
Take $q=2$ and $a=b=1$. Theorem \ref{thm:AW} gives
\[
P^{1}P^{1}=(-1)^{1}\binom{0}{1}P^{2}P^{0}=0,
\]
which we already found in Example \ref{exa.powers-of-linform} above. This is
the relation usually written $\operatorname{Sq}^{1}\operatorname{Sq}^{1}=0$,
but here we are using the uniform notation $P^{i}$.
\end{noncompile}

As we said, the Adem--Wu relations (Theorem \ref{thm:AW}) can be used to
rewrite one adjacent inadmissible pair in a longer monomial as a linear
combination of admissible pairs. This need not make the entire monomial
admissible right away. Nevertheless, repeating the procedure always suffices:

\begin{corollary}
\label{cor:AW-spanning}The admissible monomials span $\mathcal{A}_{q}$ over
$\mathbb{F}_{q}$.
\end{corollary}

\begin{proof}
We follow \cite[proof of Theorem 3.1]{Smith}.\footnote{Alternatively, one can
use lexicographic orders as in \cite[Proposition 3.1.7]{WalkerWood1} for
$q=2$.} For each $k\in\mathbb{N}$ and each sequence $I=(i_{1},i_{2}%
,\ldots,i_{k})\in\mathbb{N}^{k}$ (including the empty sequence when $k=0$),
set
\[
P^{I}=P^{i_{1}}P^{i_{2}}\cdots P^{i_{k}}\in\mathcal{A}_{q}\qquad
\text{and}\qquad w(I)=\sum_{h=1}^{k}hi_{h}\in\mathbb{N}.
\]
The $P^{I}$ span $\mathcal{A}_{q}$ (since the $P^{i}$ generate $\mathcal{A}%
_{q}$). Thus, it suffices to show that each $P^{I}$ is a linear combination of
admissible monomials. We prove this by strong induction on the nonnegative
integer $w(I)$.

If $P^{I}$ is admissible (that is, $i_{h}\geq qi_{h+1}$ for every $1\leq
h<k$), then there is nothing to prove. Otherwise, choose $h$ with $1\leq h<k$
and $i_{h}<qi_{h+1}$. Set $a=i_{h}$ and $b=i_{h+1}$, so that $a<qb$. The
Adem--Wu relation \eqref{eq:AW} gives
\begin{align}
P^{I}  &  =P^{i_{1}}\cdots P^{i_{h-1}}(P^{a}P^{b})P^{i_{h+2}}\cdots P^{i_{k}%
}\nonumber\\
&  =\sum_{j=0}^{\lfloor a/q\rfloor}(-1)^{a-qj}\binom{(q-1)(b-j)-1}%
{a-qj}P^{I(j)}, \label{pf:cor:AW-spanning:3}%
\end{align}
where, for each $j$ in this sum, we have set
\[
I(j)=(i_{1},\ldots,i_{h-1},a+b-j,j,i_{h+2},\ldots,i_{k}).
\]
Only entries $h$ and $h+1$ can have changed from $I$ to $I\left(  j\right)  $,
so
\begin{align*}
w(I(j))-w(I)  &  =h(a+b-j)+(h+1)j-ha-(h+1)b\\
&  =j-b\\
&  <0\qquad\left(  \text{since }j\leq a/q<b\right)
\end{align*}
and thus $w\left(  I\left(  j\right)  \right)  <w\left(  I\right)  $. Hence,
by the induction hypothesis, each $P^{I(j)}$ is a linear combination of
admissible monomials. The equality (\ref{pf:cor:AW-spanning:3}) then shows
that the same is true of $P^{I}$. This completes the induction.
\end{proof}

\section{The admissible basis}

\label{sec:admissible-basis}

We have seen in Corollary \ref{cor:AW-spanning} that the admissible monomials
span $\mathcal{A}_{q}$. The other half of the admissible basis theorem is
their linear independence. We prove this below, following the general strategy
of Cartan~\cite{Cartan},
and Smith~\cite[\S 3]{Smith}, but computing the leading monomials by
successive coefficient extractions.\footnote{We note that Smith's proof sketch
\cite[page 337]{Smith} is incorrect: For $q=2$ and $n=2$ and $I=\left(
2,1\right)  $, we have $P^{I}\left(  e_{n}\right)  =P^{2}\left(  P^{1}\left(
x_{1}x_{2}\right)  \right)  =x_{1}^{4}x_{2}+x_{1}x_{2}^{4}$, which has a
different leading term than $e_{n}\cdot e_{2}\left(  x_{1}^{q-1},x_{2}%
^{q-1}\right)  \cdot e_{1}\left(  x_{1}^{q-1},x_{2}^{q-1}\right)  =e_{2}\cdot
e_{2}\cdot e_{1}=x_{1}^{3}x_{2}^{2}+x_{1}^{2}x_{2}^{3}$.} For the case $q=2$,
compare Cohen~\cite[Lemma 10.54]{Cohen}, Lurie~\cite[Propositions 2 and 3 of
Lecture 7]{Lurie}, and particularly Walker and Wood \cite[Propositions
3.4.2--3.4.5]{WalkerWood1}. Their Proposition 3.4.3 computes the same leading
monomial as our Lemma \ref{lem:AW-leading} for $q=2$, by a combinatorial
argument with successive applications of Steenrod squares (under the stronger
assumption that $n$ is at least the degree of the operation). An alternative
proof, due to Serre, is given by Thom~\cite[Lemmas II.8 and II.8']{Thom} (for
$q=2$, but it can be adapted to the general case).

\subsection{Notations and basic observations}

For each $k\in\mathbb{N}$ and each sequence $I=(i_{1},i_{2},\ldots,i_{k}%
)\in\mathbb{N}^{k}$ (including the empty sequence when $k=0$), define the
operation
\[
P^{I}=P^{i_{1}}P^{i_{2}}\cdots P^{i_{k}}\in\mathcal{A}_{q}%
\]
(which we often call a \textquotedblleft monomial\textquotedblright\ despite
it belonging to the noncommutative algebra $\mathcal{A}_{q}$ rather than a
commutative algebra of polynomials).

A sequence $\left(  i_{1},i_{2},\ldots,i_{s}\right)  \in\mathbb{N}^{s}$ of
nonnegative integers will be called \emph{admissible} if it satisfies
$i_{h}\geq qi_{h+1}$ for all $1\leq h<s$. This is tautologically satisfied
when $s\leq1$ (including the case of an empty sequence, when $s=0$). Thus, the
admissible sequences $I=\left(  i_{1},i_{2},\ldots,i_{s}\right)  $ index the
admissible monomials $P^{I}=P^{i_{1}}P^{i_{2}}\cdots P^{i_{s}}$. Note that an
admissible sequence $\left(  i_{1},i_{2},\ldots,i_{s}\right)  $ always
satisfies
\begin{equation}
i_{a}\geq q^{b-a}i_{b}\qquad\text{for all }1\leq a\leq b\leq s
\label{eq:adm-ineq-ab}%
\end{equation}
(by induction on $b$). Also, an admissible sequence is weakly decreasing, so
it cannot contain any zeroes except at its very end (forming a final run).
Since $P^{0}=\operatorname*{id}=1\in\mathcal{A}_{q}$, the monomial $P^{I}$
corresponding to a sequence $I$ is not affected by any zeroes in $I$.

For each $s\in\mathbb{N}$, we define the sequence
\begin{equation}
D_{s}=(q^{s-1},q^{s-2},\ldots,q,1)\in\mathbb{N}^{s} \label{eq:Ds}%
\end{equation}
(in particular, $D_{0}=()$). This is an admissible sequence. Actually, it is
the \textquotedblleft smallest\textquotedblright\ admissible sequence of
length $s$ consisting of positive integers, in the sense that any admissible
sequence $I\in\mathbb{N}^{s}$ whose entries are positive satisfies $I\geq
D_{s}$ entrywise (as we will see in the proof of Lemma \ref{lem:highest-coeff} below).

\subsection{Reduced powers on powers of a linear form}

Let $V$ be a finite-dimensional $\mathbb{F}_{q}$-vector space, and let $x$ be
a nonzero linear form on $V$. Since $x$ can be included in a basis of
$V^{\ast}$, the subalgebra $\mathbb{F}_{q}[x]$ of $\mathbb{F}_{q}[V]$ is a
polynomial ring in the single indeterminate $x$. Recall that $P(\xi
)(x)=x+x^{q}\xi$, and that $P(\xi)$ is an algebra morphism. Thus, $P(\xi)$
sends $\mathbb{F}_{q}[x]$ into $\mathbb{F}_{q}[x][\xi]$, and each reduced
power $P^{i}$ preserves $\mathbb{F}_{q}[x]$. Hence, for each $h\in\mathbb{N}$,
we have
\begin{align*}
P(\xi)(x^{q^{h}})  &  =\left(  P(\xi)(x)\right)  ^{q^{h}}\qquad\left(
\text{since }P\left(  \xi\right)  \text{ is an algebra morphism}\right) \\
&  =(x+x^{q}\xi)^{q^{h}}\\
&  =x^{q^{h}}+x^{q^{h+1}}\xi^{q^{h}}\qquad\left(  \text{by the Frobenius
endomorphism}\right)  .
\end{align*}
Comparing the coefficients of $\xi^{i}$, we obtain
\begin{equation}
P^{i}(x^{q^{h}})=%
\begin{cases}
x^{q^{h}}, & \text{if }i=0;\\
x^{q^{h+1}}, & \text{if }i=q^{h};\\
0, & \text{otherwise}%
\end{cases}
\qquad\text{for all }i,h\in\mathbb{N}. \label{eq:one-var-frobenius}%
\end{equation}

\begin{lemma}
\label{lem:one-var-highest} Let $s\in\mathbb{N}$ and $J=(j_{1},j_{2}%
,\ldots,j_{s})\in\mathbb{N}^{s}$. Then $P^{J}(x)$ is a polynomial in the
single indeterminate $x$ with no monomial of degree greater than $q^{s}$, and
we have
\begin{equation}
\left[  x^{q^{s}}\right]  P^{J}(x)=%
\begin{cases}
1, & \text{if }J=D_{s};\\
0, & \text{otherwise}.
\end{cases}
\label{eq:one-var-highest}%
\end{equation}

\end{lemma}

\begin{proof}
By \eqref{eq:one-var-frobenius}, applying a reduced power operation $P^{i}$ to
a monomial of the form $x^{q^{h}}$ either leaves it unchanged, or raises it to
its $q$-th power, or gives $0$. Thus, $P^{J}(x)$ is either $0$ or $x^{q^{h}}$
for some $h\in\{0,1,\ldots,s\}$. In order to obtain $x^{q^{s}}$ after $s$
reduced powers, the exponent must be multiplied by $q$ at \emph{every} step,
i.e., we must have
\[
P^{j_{s-h}}(x^{q^{h}})=x^{q^{h+1}}\qquad\text{for each }0\leq h<s.
\]
By \eqref{eq:one-var-frobenius}, this happens if and only if $j_{s-h}=q^{h}$
for each $0\leq h<s$, i.e., if and only if $J=D_{s}$. In this case
$P^{J}(x)=x^{q^{s}}$, proving \eqref{eq:one-var-highest}.
\end{proof}

\subsection{The iterated Cartan formula}

Next, we record a version of the Cartan formula for composites of reduced
powers (using the notation $P^{I}$ just introduced, with $P^{()}=1$).

\begin{lemma}
[Iterated Cartan formula]\label{lem:iterated-Cartan} Let $s\in\mathbb{N}$ and
$I\in\mathbb{N}^{s}$. Then any two polynomials $f,g\in\mathbb{F}_{q}[V]$
satisfy
\begin{equation}
P^{I}(fg)=\sum_{J+K=I}P^{J}(f)P^{K}(g), \label{eq:iterated-Cartan}%
\end{equation}
where the sum ranges over all pairs $\left(  J,K\right)  $ of $s$-tuples
$J,K\in\mathbb{N}^{s}$ whose entrywise sum $J+K$ is $I$.
\end{lemma}

\begin{proof}
We induct on $s$. For $s=0$, both sides of \eqref{eq:iterated-Cartan} equal
$fg$. Now, let $s\geq1$, and write $I=\left(  i_{1},i_{2},\ldots,i_{s}\right)
=(i_{1},I^{\prime})$, where $I^{\prime}=(i_{2},i_{3},\ldots,i_{s}%
)\in\mathbb{N}^{s-1}$. Then,
\begin{align*}
P^{I}(fg)  &  =P^{i_{1}}\left(  P^{I^{\prime}}(fg)\right) \\
&  =P^{i_{1}}\left(  \sum_{J^{\prime}+K^{\prime}=I^{\prime}}P^{J^{\prime}%
}(f)P^{K^{\prime}}(g)\right)  \qquad\text{(by the induction hypothesis)}\\
&  =\sum_{J^{\prime}+K^{\prime}=I^{\prime}}\ \ \sum_{j+k=i_{1}}%
\underbrace{P^{j}\left(  P^{J^{\prime}}(f)\right)  }_{=P^{\left(  j,J^{\prime
}\right)  }\left(  f\right)  }\underbrace{P^{k}\left(  P^{K^{\prime}%
}(g)\right)  }_{=P^{\left(  k,K^{\prime}\right)  }\left(  g\right)  }%
\qquad\text{(by \eqref{eq:Cartan})}\\
&  =\sum_{J^{\prime}+K^{\prime}=I^{\prime}}\ \ \sum_{j+k=i_{1}}P^{\left(
j,J^{\prime}\right)  }\left(  f\right)  P^{\left(  k,K^{\prime}\right)
}\left(  g\right) \\
&  =\sum_{J+K=I}P^{J}(f)P^{K}(g).
\end{align*}
Here the last step reindexes the sum by setting $J=(j,J^{\prime})$ and
$K=(k,K^{\prime})$. This completes the induction.
\end{proof}

Iterating (\ref{eq:iterated-Cartan}) further, we obtain a formula for iterated
Steenrod operations on products of any number of polynomials: If
$s\in\mathbb{N}$ and $I\in\mathbb{N}^{s}$ and if $f_{1},f_{2},\ldots,f_{k}$
are any $k$ polynomials in $\mathbb{F}_{q}\left[  V\right]  $, then%
\begin{equation}
P^{I}\left(  f_{1}f_{2}\cdots f_{k}\right)  =\sum_{J_{1}+J_{2}+\cdots+J_{k}%
=I}P^{J_{1}}\left(  f_{1}\right)  P^{J_{2}}\left(  f_{2}\right)  \cdots
P^{J_{k}}\left(  f_{k}\right)  , \label{eq:iterated-Cartan-k}%
\end{equation}
where the sum ranges over all $k$-tuples $\left(  J_{1},J_{2},\ldots
,J_{k}\right)  $ of $s$-tuples $J_{1},J_{2},\ldots,J_{k}\in\mathbb{N}^{s}$
whose entrywise sum $J_{1}+J_{2}+\cdots+J_{k}$ is $I$. (Strictly speaking,
this is proved by induction on $k$; the base case $k=0$ follows from
$P^{i}\left(  1\right)  =0$ for all $i>0$.)

\subsection{Extracting a coefficient in several variables}

We shall next apply Steenrod operations $P^{i}$ and their composites $P^{I}$
to polynomials in rings of the form $\mathbb{F}_{q}\left[  x_{1},x_{2}%
,\ldots,x_{n}\right]  $. As we said in Remark \ref{rmk:polring}, these
polynomial rings can be identified with the $\mathbb{F}_{q}\left[  V\right]  $
we have been working with, so this is not a new setting. Any embeddings of
polynomial rings obtained by adding further variables respect the operations
$P^{i}$ and $P^{I}$ (as we said in Remark \ref{rmk:polring}).

\begin{lemma}
\label{lem:highest-coeff} Let $I=(i_{1},i_{2},\ldots,i_{s})$ be an admissible
sequence of positive integers with $s\geq1$. Let $n\geq1$, and work in the
polynomial ring $\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $. Let
$g\in\mathbb{F}_{q}[x_{2},x_{3},\ldots,x_{n}]$. Then the polynomial
$P^{I}(x_{1}g)$ has degree at most $q^{s}$ in $x_{1}$, and satisfies
\begin{equation}
\left[  x_{1}^{q^{s}}\right]  P^{I}(x_{1}g)=P^{I-D_{s}}(g).
\label{eq:highest-coeff}%
\end{equation}
Here $I-D_{s}$ is the entrywise difference of the two $s$-tuples. The
coefficient extraction $[x_{1}^{q^{s}}]$ on the left-hand side is taken in the
polynomial ring $\mathbb{F}_{q}[x_{1},x_{2},\ldots,x_{n}]=\mathbb{F}_{q}%
[x_{2},x_{3},\ldots,x_{n}][x_{1}]$; thus its result is an element of
$\mathbb{F}_{q}[x_{2},x_{3},\ldots,x_{n}]$.
\end{lemma}

\begin{proof}
Set $R=\mathbb{F}_{q}[x_{2},x_{3},\ldots,x_{n}]$, so that we are working in
$\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  =R[x_{1}]$ and we have
$g\in R$. As we discussed in Remark \ref{rmk:polring}, the embedding of $R$
into $R[x_{1}]$ respects the operations $P^{i}$ and thus also their
composites. In particular, for any sequence $K\in\mathbb{N}^{s}$, the
operation $P^{K}$ preserves $R$.

Since the sequence $I$ is admissible, the inequalities (\ref{eq:adm-ineq-ab})
and $i_{s}\geq1$ yield
\[
i_{h}\geq q^{s-h}i_{s}\geq q^{s-h}\qquad\text{for each }1\leq h\leq s.
\]
Thus, $I-D_{s}\in\mathbb{N}^{s}$. By \eqref{eq:iterated-Cartan}, we have
\begin{equation}
P^{I}(x_{1}g)=\sum_{J+K=I}P^{J}(x_{1})P^{K}(g).
\label{eq:highest-coeff-Cartan}%
\end{equation}
For each $K$ in this sum, the polynomial $P^{K}(g)$ is independent of $x_{1}$
(since $g\in R$, and since $P^{K}$ preserves $R$). Moreover, no $P^{J}(x_{1})$
has any monomials of degree greater than $q^{s}$, by Lemma
\ref{lem:one-var-highest}. Thus, the asserted bound on the degree in $x_{1}$
follows from \eqref{eq:highest-coeff-Cartan}. Furthermore,
\eqref{eq:highest-coeff-Cartan} gives
\begin{align*}
\left[  x_{1}^{q^{s}}\right]  P^{I}(x_{1}g)  &  =\sum_{J+K=I}%
\underbrace{[x_{1}^{q^{s}}]P^{J}(x_{1})}_{\substack{=\,1\text{ if }%
J=D_{s},\ \text{and }0\text{ otherwise}\\\text{(by
\eqref{eq:one-var-highest})}}}P^{K}(g)\\
&  =P^{I-D_{s}}(g).
\end{align*}
This proves \eqref{eq:highest-coeff}.
\end{proof}

\subsection{Leading monomials}

We will henceforth index admissible monomials by admissible sequences of
\emph{positive} integers, including the empty sequence. This incurs no loss,
since any zero entries of an admissible sequence are at its end, and can be
removed without changing the corresponding operation (since $P^{0}=1$). When
indexing entries of a sequence, we allow ourselves to pad it with trailing
zeros. Thus, for $I=(i_{1},i_{2},\ldots,i_{s})$, we set $i_{h}=0$ for all
$h>s$.

For each such $I$, set
\begin{equation}
r_{h}(I)=i_{h}-qi_{h+1}\qquad\text{for each }h\geq1.
\label{eq:admissible-differences}%
\end{equation}
These integers are nonnegative by admissibility, and satisfy $r_{h}(I)=0$ for
all $h>s$. Moreover, they determine $I$ uniquely up to trailing zeros, since
each $h\geq1$ satisfies
\begin{align}
\sum_{j\geq h}q^{j-h}r_{j}(I)  &  =\sum_{j\geq h}q^{j-h}(i_{j}-qi_{j+1}%
)\nonumber\\
&  =i_{h}\qquad\text{(by telescoping)}.
\label{eq:admissible-differences-inverse}%
\end{align}
We define the \emph{excess} of $I$ to be the nonnegative integer
\begin{equation}
\epsilon(I)=\sum_{h\geq1}r_{h}(I)=i_{1}-(q-1)\sum_{h\geq2}i_{h}.
\label{eq:admissible-excess}%
\end{equation}
In particular, $\epsilon(())=0$, whereas $\epsilon(I)\geq1$ for any nonempty
admissible sequence $I$ of positive integers (since $r_{s}(I)=i_{s}>0$ if $s$
is the length of $I$).

Suppose that $I=(i_{1},i_{2},\ldots,i_{s})$ is a nonempty admissible sequence
of positive integers, and let $\widetilde{I}=I-D_{s}$ (this belongs to
$\mathbb{N}^{s}$, as we saw in the proof of Lemma \ref{lem:highest-coeff}).
Since
\[
(i_{h}-q^{s-h})-q(i_{h+1}-q^{s-h-1})=i_{h}-qi_{h+1}\qquad\text{for }1\leq
h<s,
\]
while $i_{s}-1\geq0$, the sequence $\widetilde{I}$ is again admissible.
Furthermore,
\begin{equation}
r_{h}(\widetilde{I})=%
\begin{cases}
r_{h}(I)-1, & \text{if }h=s;\\
r_{h}(I), & \text{otherwise}.
\end{cases}
\label{eq:admissible-subtract-D}%
\end{equation}
In particular,
\begin{equation}
\epsilon(\widetilde{I})=\epsilon(I)-1. \label{eq:admissible-subtract-e}%
\end{equation}

We will order monomials in $\mathbb{F}_{q}[x_{1},x_{2},\ldots,x_{n}]$ by the
\emph{lexicographic order} with $x_{1}>x_{2}>\cdots>x_{n}$: the larger of two
distinct monomials is the one with the larger exponent in the first variable
whose exponents differ. (For instance, $x_{1}^{2}>x_{1}x_{2}>x_{1}>x_{2}%
^{2}>x_{2}$ when $n\geq2$.) The \emph{leading monomial} of a nonzero
polynomial is its largest monomial with nonzero coefficient in this order. The
\emph{exponent sequence} of a monomial $x_{1}^{a_{1}}x_{2}^{a_{2}}\cdots
x_{n}^{a_{n}}$ is the $n$-tuple $\left(  a_{1},a_{2},\ldots,a_{n}\right)
\in\mathbb{N}^{n}$.

\begin{lemma}
[Leading monomial]\label{lem:AW-leading} Let $n\in\mathbb{N}$, and set
$e_{n}=x_{1}x_{2}\cdots x_{n}$ (with $e_{0}=1$). Let $I=(i_{1},i_{2}%
,\ldots,i_{s})$ be an admissible sequence of nonnegative integers (or the
empty sequence) such that $\epsilon(I)\leq n$. Then the leading monomial of
the polynomial $P^{I}(e_{n})$ has coefficient $1$, and its exponent sequence
is
\begin{equation}
\left(  \underbrace{q^{s},\ldots,q^{s}}_{r_{s}(I)\text{ entries}%
},\ \underbrace{q^{s-1},\ldots,q^{s-1}}_{r_{s-1}(I)\text{ entries}}%
,\ \ldots,\ \underbrace{q^{1},\ldots,q^{1}}_{r_{1}(I)\text{ entries}%
},\ \underbrace{1,\ldots,1}_{n-\epsilon(I)\text{ entries}}\right)  .
\label{eq:AW-leading}%
\end{equation}
Here the blocks of equal entries $q^{h}$ are taken for $h=s,s-1,\ldots,1$ (in
this order), followed by the block of entries $1$. Thus, for $s=0$, only the
last block is present.
\end{lemma}

\begin{proof}
We induct on $n$, proving the statement for every admissible sequence of
excess at most $n$.

We can assume without loss of generality that all entries of $I$ are positive,
since removing trailing zeros from $I$ changes neither the operation $P^{I}$
nor the numbers $r_{h}\left(  I\right)  $ nor the excess $\epsilon\left(
I\right)  $ nor the sequence (\ref{eq:AW-leading}) (the latter sequence merely
loses some empty blocks: if the last $k$ entries $i_{s-k+1},i_{s-k+2}%
,\ldots,i_{s}$ of $I$ are $0$, then $r_{s}\left(  I\right)  =r_{s-1}\left(
I\right)  =\cdots=r_{s-k+1}\left(  I\right)  =0$, and thus the first $k$
blocks
\[
\underbrace{q^{s},\ldots,q^{s}}_{r_{s}(I)\text{ entries}}%
,\ \underbrace{q^{s-1},\ldots,q^{s-1}}_{r_{s-1}(I)\text{ entries}}%
,\ \ldots,\ \underbrace{q^{s-k+1},\ldots,q^{s-k+1}}_{r_{s-k+1}\left(
I\right)  \text{ entries}}
\]
in (\ref{eq:AW-leading}) are empty).

If $I$ is empty, then $P^{I}(e_{n})=e_{n}$ and the claim holds. This also
covers the base case $n=0$, since nonempty admissible sequences of positive
integers have positive excess.

Now suppose that $I$ is nonempty, so that $s\geq1$ and $n\geq\epsilon(I)\geq
1$. Set $\widetilde{I}=I-D_{s}$; as we saw above, this is again an admissible
sequence. Furthermore, (\ref{eq:admissible-subtract-e}) yields $\epsilon
(\widetilde{I})=\epsilon(I)-1\leq n-1$. By Lemma \ref{lem:highest-coeff}
(applied to $g=x_{2}x_{3}\cdots x_{n}$), we see that the polynomial
$P^{I}(e_{n})$ has degree at most $q^{s}$ in $x_{1}$, and that%
\begin{equation}
\left[  x_{1}^{q^{s}}\right]  P^{I}(e_{n})=P^{\widetilde{I}}(x_{2}x_{3}\cdots
x_{n}). \label{eq:AW-leading-induction}%
\end{equation}
Therefore, since we are using the lexicographic order with $x_{1}$ as the
highest variable, the leading monomial of $P^{I}\left(  e_{n}\right)  $ is
$x_{1}^{q^{s}}$ times the leading monomial of $P^{\widetilde{I}}(x_{2}%
x_{3}\cdots x_{n})$ (assuming that the latter polynomial is nonzero), while
its coefficient equals the coefficient of the latter. It remains to compute
the leading monomial of $P^{\widetilde{I}}(x_{2}x_{3}\cdots x_{n})$.

Since $\widetilde{I}$ is an admissible sequence such that $\epsilon
(\widetilde{I})\leq n-1$, we can apply the induction hypothesis for the $n-1$
variables $x_{2},x_{3},\ldots,x_{n}$ and this sequence $\widetilde{I}$ (and
the subring $\mathbb{F}_{q}\left[  x_{2},x_{3},\ldots,x_{n}\right]  $ of
$\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $). We conclude that
the leading monomial of $P^{\widetilde{I}}(x_{2}x_{3}\cdots x_{n})$ has
coefficient $1$ (as we said, the embedding of $\mathbb{F}_{q}\left[
x_{2},x_{3},\ldots,x_{n}\right]  $ into $\mathbb{F}_{q}\left[  x_{1}%
,x_{2},\ldots,x_{n}\right]  $ respects the $P^{i}$ and thus $P^{\widetilde{I}%
}$, so we need not worry about different meanings of $P^{\widetilde{I}}%
(x_{2}x_{3}\cdots x_{n})$), and that its exponent sequence (with respect to
$x_{2},x_{3},\ldots,x_{n}$) is%
\[
\left(  \underbrace{q^{s},\ldots,q^{s}}_{r_{s}(\widetilde{I})\text{ entries}%
},\ \underbrace{q^{s-1},\ldots,q^{s-1}}_{r_{s-1}(\widetilde{I})\text{
entries}},\ \ldots,\ \underbrace{q^{1},\ldots,q^{1}}_{r_{1}(\widetilde{I}%
)\text{ entries}},\ \underbrace{1,\ldots,1}_{n-1-\epsilon(\widetilde{I})\text{
entries}}\right)  .
\]
By \eqref{eq:admissible-subtract-D}, this latter sequence is precisely the
sequence obtained from \eqref{eq:AW-leading} by deleting one entry $q^{s}$:
the number of entries $q^{s}$ has decreased by $1$, while the number of
entries $1$ is unchanged (since $(n-1)-\epsilon(\widetilde{I})=\left(
n-1\right)  -\left(  \epsilon\left(  I\right)  -1\right)  =n-\epsilon(I)$).

By \eqref{eq:AW-leading-induction}, the leading monomial of $P^{I}(e_{n})$ is
therefore $x_{1}^{q^{s}}$ times this leading monomial of $P^{\widetilde{I}%
}(x_{2}x_{3}\cdots x_{n})$, with the same coefficient $1$. Its exponent
sequence is precisely \eqref{eq:AW-leading}. The induction is complete.
\end{proof}

\subsection{Linear independence and the presentation}

\begin{corollary}
\label{cor:AW-independent-on-en} Let $n\in\mathbb{N}$. Set $e_{n}=x_{1}%
x_{2}\cdots x_{n}$ in $\mathbb{F}_{q}[x_{1},x_{2},\ldots,x_{n}]$. Then, the
polynomials $P^{I}(e_{n})$ in $\mathbb{F}_{q}[x_{1},x_{2},\ldots,x_{n}]$,
indexed by admissible sequences $I$ of positive integers (including the empty
sequence) of excess at most $n$, are linearly independent over $\mathbb{F}%
_{q}$.
\end{corollary}

\begin{proof}
By Lemma \ref{lem:AW-leading}, all these polynomials $P^{I}(e_{n})$ have
leading monomials with coefficient $1$. Moreover, their leading monomials are
distinct: the number of exponents equal to $q^{h}$ in \eqref{eq:AW-leading}
recovers $r_{h}(I)$ for each $h\geq1$, and
\eqref{eq:admissible-differences-inverse} then recovers $I$.

But there is a general fact that if $\left(  p_{I}\right)  _{I\in\Omega}$ is a
family of polynomials that have pairwise distinct leading monomials, each
appearing with coefficient $1$, then this family must be linearly
independent.\footnote{The proof of this fact is easy: Assume the contrary.
Thus, some nontrivial finite linear combination of this family is zero. Write
this combination as $\sum_{I\in\Lambda}c_{I}p_{I}$, where $\Lambda$ is a
nonempty finite subset of $\Omega$, and the coefficients $c_{I}$ are nonzero
scalars. By assumption, the leading monomials of the polynomials $p_{I}$ for
the $I\in\Lambda$ are distinct; let us pick the largest of them (this can be
done since $\Lambda$ is finite). Let $m$ be this monomial, and let $I_{0}%
\in\Lambda$ be the index $I$ of the polynomial $p_{I}$ whose leading monomial
is $m$. Since $m$ appears with coefficient $1$ in $p_{I_{0}}$, it appears with
coefficient $c_{I_{0}}\neq0$ in the addend $c_{I_{0}}p_{I_{0}}$ of the linear
combination $\sum_{I\in\Lambda}c_{I}p_{I}$. Because the latter combination is
zero, $m$ must therefore also appear in some other $p_{J}$ with $J\in
\Lambda\setminus\{I_{0}\}$, in order for the nonzero coefficient to get
cancelled out. Hence, $m$ must be smaller than or equal to the leading
monomial of $p_{J}$. This contradicts the choice of $m$, since the leading
monomial of $p_{J}$ is distinct from $m$ and hence smaller than $m$. This
contradiction shows that our assumption was wrong, qed.}

Applying this general fact to our family $\left(  P^{I}\left(  e_{n}\right)
\right)  $ (with $I$ ranging over the admissible sequences of positive
integers of excess at most $n$), we obtain the claim of the corollary.
\end{proof}

\begin{theorem}
[Admissible basis theorem]\label{thm:admissible-basis} The admissible
monomials $P^{I}$, indexed by admissible sequences $I$ of positive integers
including the empty sequence, form a basis of $\mathcal{A}_{q}$ over
$\mathbb{F}_{q}$.
\end{theorem}

\begin{proof}
These monomials span $\mathcal{A}_{q}$ by Corollary \ref{cor:AW-spanning} (and
the fact that trailing zeros can be deleted from an admissible sequence $I$
without changing $P^{I}$). To prove their linear independence, suppose we have
a finite linear relation
\begin{equation}
\sum_{I\in\mathcal{I}}c_{I}P^{I}=0\qquad\text{in }\mathcal{A}_{q},
\label{eq:AW-linear-relation}%
\end{equation}
where $\mathcal{I}$ is a finite set of admissible sequences of positive
integers (possibly including the empty sequence), and where each $c_{I}%
\in\mathbb{F}_{q}$. Choose $n\in\mathbb{N}$ large enough that $\epsilon(I)\leq
n$ for all $I\in\mathcal{I}$. Applying both sides of
\eqref{eq:AW-linear-relation} to $e_{n}$ in $\mathbb{F}_{q}[x_{1},x_{2}%
,\ldots,x_{n}]$, we obtain
\[
\sum_{I\in\mathcal{I}}c_{I}P^{I}(e_{n})=0.
\]
By Corollary \ref{cor:AW-independent-on-en}, this entails $c_{I}=0$ for all
$I\in\mathcal{I}$. This establishes the desired linear independence.
\end{proof}

\begin{corollary}
[Presentation of the Steenrod algebra]\label{cor:AW-presentation} The Adem--Wu
relations (\ref{eq:AW}) for $a,b\in\mathbb{N}$ with $a<qb$, along with the
relation $P^{0}=1$, are a complete set of defining relations for the
$\mathbb{F}_{q}$-algebra $\mathcal{A}_{q}$. More precisely: the $\mathbb{F}%
_{q}$-algebra generated by symbols $X^{0},X^{1},X^{2},X^{3},\ldots$ subject to
the relations $X^{0}=1$ and%
\begin{equation}
X^{a}X^{b}=\sum_{j=0}^{\lfloor a/q\rfloor}(-1)^{a-qj}\binom{(q-1)(b-j)-1}%
{a-qj}X^{a+b-j}X^{j}\qquad\text{for }a,b\in\mathbb{N}\text{ with }a<qb,
\label{eq:AW-presentation}%
\end{equation}
is isomorphic to $\mathcal{A}_{q}$ via $X^{i}\mapsto P^{i}$. (Here the
superscripts on the symbols $X^{i}$ are merely labels, not powers.)
\end{corollary}

\begin{proof}
Let $B$ be the algebra defined by the generators and relations specified in
the corollary. Let $X^{I}=X^{i_{1}}X^{i_{2}}\cdots X^{i_{s}}$ for any sequence
$I=(i_{1},i_{2},\ldots,i_{s})\in\mathbb{N}^{s}$. By Theorem \ref{thm:AW} (and
the fact that $P^{0}=\operatorname*{id}=1$), the assignment $X^{i}\mapsto
P^{i}$ extends to a well-defined algebra morphism $B\longrightarrow
\mathcal{A}_{q}$, which is surjective since the $P^{i}$ generate
$\mathcal{A}_{q}$.

The proof of Corollary \ref{cor:AW-spanning} applies verbatim to $B$ (with the
$P^{i}$ replaced by the $X^{i}$), as it uses only the relations
\eqref{eq:AW-presentation}. Hence, $B$ is spanned by the $X^{I}$ for
admissible sequences $I$ of positive integers including the empty sequence (we
can again remove all zeros from the sequence because $X^{0}=1$). The images of
these $X^{I}$ under our morphism $B\longrightarrow\mathcal{A}_{q}$ are the
corresponding $P^{I}$, which are linearly independent by Theorem
\ref{thm:admissible-basis}. Thus, the morphism $B\longrightarrow
\mathcal{A}_{q}$ is injective as well (since it sends a spanning family of its
domain $B$ to a linearly independent family in its target $\mathcal{A}_{q}$),
and hence is an isomorphism.
\end{proof}

\section{The Hopf algebra structure}

\label{sec:Hopf}

We can now establish the Hopf algebra structure of $\mathcal{A}_{q}$ without
using any further information about the action of the reduced powers. The key
is the compatibility of the Bullett--Macdonald identity with tensor products,
as suggested by Smith~\cite[footnote 8 on p.~339]{Smith}. A different approach
for $q=2$ is given in \cite[\S \S 11.2--11.3]{WalkerWood1}: they use the
faithful realization of the Steenrod algebra via its action on products of
sufficiently many indeterminates to construct the coproduct by splitting the
set of indeterminates into two sets.

Throughout this section, set $A=\mathcal{A}_{q}$, and take all tensor products
over $\mathbb{F}_{q}$ unless a different base ring is specified. We use the
ordinary tensor-product algebra structure on $A\otimes A$ (with multiplication
$(a\otimes b)(c\otimes d)=ac\otimes bd$); in particular, our Hopf algebras are
\textbf{not} signed. The basic definitions related to Hopf algebras that we
shall use are explained in most texts on combinatorial Hopf algebras, such as
\cite[Chapter 1]{GriRei} or \cite{CarPat}.

\subsection{The coproduct}

\begin{proposition}
[Coproduct]\label{prop:AW-coproduct} There exists a unique $\mathbb{F}_{q}%
$-algebra morphism $\Delta:A\longrightarrow A\otimes A$ such that
\begin{equation}
\Delta(P^{k})=\sum_{i+j=k}P^{i}\otimes P^{j}\qquad\text{for each }%
k\in\mathbb{N}. \label{eq:AW-coproduct}%
\end{equation}
Here, the sum ranges over all pairs $\left(  i,j\right)  $ of nonnegative
integers satisfying $i+j=k$.
\end{proposition}

\begin{proof}
For each $k\in\mathbb{N}$, set
\begin{equation}
Q^{k}=\sum_{i+j=k}P^{i}\otimes P^{j}\in A\otimes A. \label{eq:Hopf-Q}%
\end{equation}
So we must prove that there exists a unique $\mathbb{F}_{q}$-algebra morphism
$\Delta:A\longrightarrow A\otimes A$ that sends each $P^{k}$ to $Q^{k}$.

By the presentation of $A$ in Corollary \ref{cor:AW-presentation}, it suffices
to show that $Q^{0},Q^{1},Q^{2},\ldots$ satisfy the Adem--Wu relations
(\ref{eq:AW-Q}) and that $Q^{0}=1\otimes1$. The latter equality is clear from
\eqref{eq:Hopf-Q}. Instead of checking the Adem--Wu relations directly, we
will verify the homogeneous Bullett--Macdonald identities for the $Q^{k}$'s,
so that Lemma \ref{lem:BM-to-AW} can be applied.

Recall that $s=tu$ and $u=(1-t)^{q-1}$. For each $n\in\mathbb{N}$, define
polynomials $L_{n},R_{n}\in A[t]$ by
\begin{equation}
L_{n}=\sum_{i+j=n}s^{i}P^{i}P^{j},\qquad R_{n}=\sum_{i+j=n}u^{i}t^{qj}%
P^{i}P^{j}. \label{eq:Hopf-LR}%
\end{equation}
By Proposition \ref{prop:BM-degree}, we have
\begin{equation}
L_{n}=R_{n}\qquad\text{for every }n\in\mathbb{N}. \label{eq:Hopf-LR-equal}%
\end{equation}

We identify the tensor-product algebra $A[t]\otimes_{\mathbb{F}_{q}[t]}A[t]$
with $(A\otimes A)[t]$ via the natural isomorphism which sends
\[
(af(t))\otimes_{\mathbb{F}_{q}[t]}(bg(t)) \longmapsto(a\otimes
b)f(t)g(t)\qquad\text{for all }a,b\in A\text{ and }f(t),g(t)\in\mathbb{F}%
_{q}[t].
\]
Thus, if $F,G\in A\left[  t\right]  $ are any two polynomials, then the tensor
$F\otimes_{\mathbb{F}_{q}[t]}G\in A[t]\otimes_{\mathbb{F}_{q}[t]}A[t]$ will be
identified with its image in $(A\otimes A)[t]$. The scalars in $\mathbb{F}%
_{q}[t]$ can be moved from either factor into the other when computing such a tensor.

For any $n\in\mathbb{N}$, we can therefore compute the left-hand side of the
desired identity as follows:
\begin{align}
\sum_{i+j=n}s^{i}Q^{i}Q^{j}  &  =\sum_{i+j=n}s^{i}\left(  \sum_{a+b=i}%
P^{a}\otimes P^{b}\right)  \left(  \sum_{c+d=j}P^{c}\otimes P^{d}\right)
\qquad\left(  \text{by \eqref{eq:Hopf-Q}}\right) \nonumber\\
&  =\sum_{i+j=n}\ \ \sum_{a+b=i}\ \ \sum_{c+d=j}s^{i}\left(  P^{a}P^{c}\otimes
P^{b}P^{d}\right) \nonumber\\
&  =\sum_{a+b+c+d=n}s^{a+b}(P^{a}P^{c}\otimes P^{b}P^{d})\nonumber\\
&  =\sum_{a+b+c+d=n}(s^{a}P^{a}P^{c})\otimes_{\mathbb{F}_{q}[t]}(s^{b}%
P^{b}P^{d})\nonumber\\
&  =\sum_{r=0}^{n}\ \ \sum_{a+c=r}\ \ \sum_{b+d=n-r}\left(  s^{a}P^{a}%
P^{c}\right)  \otimes_{\mathbb{F}_{q}[t]}\left(  s^{b}P^{b}P^{d}\right)
\nonumber\\
&  \qquad\qquad\qquad\left(
\begin{array}
[c]{c}%
\text{here, we have grouped the summands}\\
\text{according to }r=a+c
\end{array}
\right) \nonumber\\
&  =\sum_{r=0}^{n}\left(  \sum_{a+c=r}s^{a}P^{a}P^{c}\right)  \otimes
_{\mathbb{F}_{q}[t]}\left(  \sum_{b+d=n-r}s^{b}P^{b}P^{d}\right) \nonumber\\
&  =\sum_{r=0}^{n}L_{r}\otimes_{\mathbb{F}_{q}[t]}L_{n-r}\qquad\left(
\text{by \eqref{eq:Hopf-LR}}\right)  . \label{eq:Hopf-left}%
\end{align}
Likewise, the right-hand side is
\begin{align}
\sum_{i+j=n}u^{i}t^{qj}Q^{i}Q^{j}  &  =\sum_{a+b+c+d=n}u^{a+b}t^{q(c+d)}%
(P^{a}P^{c}\otimes P^{b}P^{d})\nonumber\\
&  =\sum_{a+b+c+d=n}(u^{a}t^{qc}P^{a}P^{c})\otimes_{\mathbb{F}_{q}[t]}%
(u^{b}t^{qd}P^{b}P^{d})\nonumber\\
&  =\sum_{r=0}^{n}\left(  \sum_{a+c=r}u^{a}t^{qc}P^{a}P^{c}\right)
\otimes_{\mathbb{F}_{q}[t]}\left(  \sum_{b+d=n-r}u^{b}t^{qd}P^{b}P^{d}\right)
\nonumber\\
&  =\sum_{r=0}^{n}R_{r}\otimes_{\mathbb{F}_{q}[t]}R_{n-r}.
\label{eq:Hopf-right}%
\end{align}
By \eqref{eq:Hopf-LR-equal}, the right-hand sides of \eqref{eq:Hopf-left} and
\eqref{eq:Hopf-right} are equal. We conclude that the left-hand sides are
equal as well. In other words, we have shown that
\[
\sum_{i+j=n}s^{i}Q^{i}Q^{j}=\sum_{i+j=n}u^{i}t^{qj}Q^{i}Q^{j}\qquad\text{in
}(A\otimes A)[t]
\]
for every $n\in\mathbb{N}$. This is precisely the hypothesis of Lemma
\ref{lem:BM-to-AW} for $B=A\otimes A$. Hence Lemma \ref{lem:BM-to-AW} shows
that for every $n\in\mathbb{N}$ and every $a,b\in\mathbb{N}$ with $a+b=n$, we
have (\ref{eq:AW-Q}). In other words, the equality (\ref{eq:AW-Q}) holds for
all $a,b\in\mathbb{N}$. That is, the elements $Q^{k}$ satisfy all the Adem--Wu
identities \eqref{eq:AW-Q}, and in particular the Adem--Wu relations (the ones
with $a<qb$). But the latter relations are precisely the relations
(\ref{eq:AW-presentation}) from Corollary \ref{cor:AW-presentation}, with each
$X^{k}$ replaced by $Q^{k}$.

Thus, Corollary \ref{cor:AW-presentation} yields an algebra morphism
$\Delta:A\longrightarrow A\otimes A$ sending each $P^{k}$ to $Q^{k}$, as
desired. It is unique since the $P^{k}$'s generate $A$.
\end{proof}

The algebra morphism $\Delta:A\rightarrow A\otimes A$ will serve as the
coproduct in a Hopf algebra structure on $A$ that we will soon define. We note
that it mirrors the Cartan formula. For instance, for any $I=(i_{1}%
,i_{2},\ldots,i_{s})\in\mathbb{N}^{s}$, its multiplicativity gives
\[
\Delta(P^{I})=\prod_{h=1}^{s}\Delta(P^{i_{h}})=\prod_{h=1}^{s}\left(
\sum_{j_{h}+k_{h}=i_{h}}P^{j_{h}}\otimes P^{k_{h}}\right)  =\sum_{J+K=I}%
P^{J}\otimes P^{K},
\]
where the products are taken in order of increasing $h$. This is the same sum
that appears in the iterated Cartan formula \eqref{eq:iterated-Cartan}. This
leads without much difficulty to the following general form of the Cartan formula:

\begin{proposition}
Let $V$ be a finite-dimensional $\mathbb{F}_{q}$-vector space. Let
$k\in\mathbb{N}$, and let $\alpha,\beta_{1},\beta_{2},\ldots,\beta_{k}%
,\gamma_{1},\gamma_{2},\ldots,\gamma_{k}\in A$ be elements satisfying
$\Delta\left(  \alpha\right)  =\sum_{i=1}^{k}\beta_{i}\otimes\gamma_{i}$ in
$A\otimes A$. Then,
\[
\alpha\left(  fg\right)  =\sum_{i=1}^{k}\beta_{i}\left(  f\right)  \cdot
\gamma_{i}\left(  g\right)  \qquad\text{for all }f,g\in\mathbb{F}_{q}\left[
V\right]  .
\]

\end{proposition}

We leave the details of the proof to the interested reader. (Hint: For fixed
$f,g\in\mathbb{F}_{q}[V]$, apply the linear map $A\otimes A\longrightarrow
\mathbb{F}_{q}[V]$ sending each $\beta\otimes\gamma$ to $\beta(f)\gamma(g)$,
and use the iterated Cartan formula.)

\subsection{The bialgebra axioms}

Recall from Section~2 that $A$ is a nonnegatively graded algebra, with each
$P^{i}$ homogeneous of degree $(q-1)i$. Write $A_{d}$ for the degree-$d$
component of $A$. In particular, $A_{0}=\mathbb{F}_{q}\cdot1$, since all the
generators $P^{i}$ for $i>0$ have positive degree. Let $\varepsilon
:A\longrightarrow\mathbb{F}_{q}$ be the projection to degree $0$ (identifying
$A_{0}$ with $\mathbb{F}_{q}$). This is an algebra morphism, since $A$ is
nonnegatively graded. In particular, for each $k\in\mathbb{N}$, we have
\begin{equation}
\varepsilon(P^{k})=%
\begin{cases}
1, & \text{if }k=0;\\
0, & \text{if }k>0.
\end{cases}
\label{eq:AW-counit}%
\end{equation}

We next verify that the algebra morphisms $\Delta$ and $\varepsilon$ make $A$
a \emph{cocommutative graded bialgebra}. We give the tensor-product algebra
$A\otimes A$ the grading in which the degree of a tensor of two homogeneous
elements is the sum of their degrees. Formula \eqref{eq:AW-coproduct} shows
that $\Delta$ preserves degree on the generators $P^{k}$, and hence on all of
$A$. Similarly, $\varepsilon$ preserves degree when $\mathbb{F}_{q}$ is placed
in degree $0$. Thus, the maps $\Delta$ and $\varepsilon$ are graded. It
remains to prove that they satisfy the axioms of a coalgebra (coassociativity
and counitality), and that $\Delta$ is cocommutative.

\medskip\noindent\textit{Coassociativity.} We must show that $(\Delta
\otimes\operatorname{id})\circ\Delta=(\operatorname{id}\otimes\Delta
)\circ\Delta$. Since both sides are algebra morphisms $A\longrightarrow
A\otimes A\otimes A$, it suffices to check this on the generators $P^{k}$ of
$A$. For each $k\in\mathbb{N}$, formula \eqref{eq:AW-coproduct} gives
\begin{align*}
((\Delta\otimes\operatorname{id})\circ\Delta)(P^{k})  &  =\left(
\Delta\otimes\operatorname*{id}\right)  \left(  \sum_{i+j=k}P^{i}\otimes
P^{j}\right)  =\sum_{i+j=k}\Delta(P^{i})\otimes P^{j}\\
&  =\sum_{i+j=k}\ \ \left(  \sum_{a+b=i}P^{a}\otimes P^{b}\right)  \otimes
P^{j}\qquad\left(  \text{by \eqref{eq:AW-coproduct} again}\right) \\
&  =\sum_{i+j=k}\ \ \sum_{a+b=i}P^{a}\otimes P^{b}\otimes P^{j}=\sum
_{a+b+c=k}P^{a}\otimes P^{b}\otimes P^{c}.
\end{align*}
Likewise,
\begin{align*}
((\operatorname{id}\otimes\Delta)\circ\Delta)(P^{k})  &  =\sum_{i+j=k}%
P^{i}\otimes\Delta(P^{j})\\
&  =\sum_{a+b+c=k}P^{a}\otimes P^{b}\otimes P^{c},
\end{align*}
which visibly gives the same result. Thus $\Delta$ is coassociative.

\medskip\noindent\textit{Counitality.} We identify $\mathbb{F}_{q}\otimes A$
and $A\otimes\mathbb{F}_{q}$ with $A$ in the usual way. For each
$k\in\mathbb{N}$, the formula \eqref{eq:AW-coproduct} gives%
\begin{align*}
((\varepsilon\otimes\operatorname{id})\circ\Delta)(P^{k})  &  =\sum
_{i+j=k}\varepsilon(P^{i})P^{j}=P^{k}\qquad\left(  \text{by
\eqref{eq:AW-counit}}\right)  ,\\
((\operatorname{id}\otimes\varepsilon)\circ\Delta)(P^{k})  &  =\sum
_{i+j=k}P^{i}\varepsilon(P^{j})=P^{k}\qquad\left(  \text{by
\eqref{eq:AW-counit}}\right)  .
\end{align*}
Thus the equalities $(\varepsilon\otimes\operatorname{id})\circ\Delta
=(\operatorname{id}\otimes\varepsilon)\circ\Delta=\operatorname{id}$ hold on
all generators $P^{k}$ of $A$ and therefore (since all the maps involved are
algebra morphisms) on the whole algebra $A$. Hence $\varepsilon$ is a counit
for $\Delta$.

\medskip\noindent\textit{Cocommutativity.} Let $\tau:A\otimes A\longrightarrow
A\otimes A$ be the algebra morphism sending each $a\otimes b$ to $b\otimes a$.
For each $k\in\mathbb{N}$, we have
\[
(\tau\circ\Delta)(P^{k})=\sum_{i+j=k}P^{j}\otimes P^{i}=\sum_{j+i=k}%
P^{i}\otimes P^{j}=\sum_{i+j=k}P^{i}\otimes P^{j}=\Delta(P^{k}).
\]
Again, since the maps are algebra morphisms, this shows that $\tau\circ
\Delta=\Delta$. In other words, the comultiplication $\Delta$ is cocommutative.

We have now verified all the graded bialgebra axioms and cocommutativity. This
shows that the Steenrod algebra $A=\mathcal{A}_{q}$, equipped with the
comultiplication $\Delta$ and the counit $\varepsilon$, is a graded
cocommutative $\mathbb{F}_{q}$-bialgebra.

\subsection{The antipode}

A bialgebra $B$ over a field $K$ is a \emph{Hopf algebra} if it admits an
\emph{antipode}, i.e., a $K$-linear map $S:B\longrightarrow B$ satisfying
\begin{equation}
m\circ(S\otimes\operatorname{id})\circ\Delta=\eta\circ\varepsilon
=m\circ(\operatorname{id}\otimes S)\circ\Delta, \label{eq:antipode-axioms}%
\end{equation}
where $\Delta$ and $\varepsilon$ are the comultiplication and the counit of
$B$, where $m:B\otimes B\longrightarrow B$ is the multiplication map (given by
$m(a\otimes b)=ab$), and where $\eta:K\longrightarrow B$ is the unit map
(given by $\eta(c)=c\cdot1$). Here the tensor products are over $K$.

A nonnegatively graded bialgebra over a field $K$ is called \emph{connected}
if its degree-$0$ component is $K\cdot1$. The following standard lemma
(\cite[Proposition 1.4.16]{GriRei}, \cite[Remark 4.1.2 combined with Example
4.1.3]{CarPat}) ensures the existence of an antipode in our situation:

\begin{lemma}
[Takeuchi's existence theorem for the antipode]\label{lem:connected-antipode}
Let $K$ be a field. Every connected nonnegatively graded bialgebra over $K$
admits a graded (i.e., degree-preserving) antipode.
\end{lemma}

We give a self-contained proof of Lemma \ref{lem:connected-antipode} in
Appendix \ref{sec:connected-antipode}. Applying this lemma to our graded
bialgebra $A=\mathcal{A}_{q}$ (which is connected since $A_{0}=\mathbb{F}%
_{q}\cdot1$), we conclude that it has an antipode. Thus, it is a Hopf algebra.

We can summarize the preceding results as follows:

\begin{theorem}
[Hopf algebra structure]\label{thm:AW-Hopf} The Steenrod algebra
$\mathcal{A}_{q}$ with comultiplication $\Delta$ given by
\eqref{eq:AW-coproduct} and counit $\varepsilon$ given by \eqref{eq:AW-counit}
is a connected, cocommutative, graded Hopf algebra over $\mathbb{F}_{q}$.
\end{theorem}

\begin{remark}
\label{rmk:NSym-quotient} The Hopf algebra $\operatorname{NSym}$ of
noncommutative symmetric functions over $\mathbb{F}_{q}$ (see \cite[Chapter
5]{GriRei} or \cite{Hazewinkel}, where it is denoted by $\operatorname{NSymm}%
$) is the free associative algebra on generators $H_{1},H_{2},H_{3},\ldots$,
with coproduct and counit given by
\[
\Delta(H_{n})=\sum_{i+j=n}H_{i}\otimes H_{j} \qquad\text{and}\qquad
\varepsilon(H_{n})=0\quad\text{for }n>0,
\]
where $H_{0}=1$. We rescale its usual grading by setting $\deg H_{n}=(q-1)n$.
Thus, there is a surjective graded algebra morphism
\begin{align*}
\pi:\operatorname{NSym}  &  \longrightarrow\mathcal{A}_{q},\\
H_{n}  &  \longmapsto P^{n},
\end{align*}
which is a coalgebra morphism as well by \eqref{eq:AW-coproduct} and
\eqref{eq:AW-counit}. Hence, it is a surjective morphism of graded Hopf
algebras. Corollary \ref{cor:AW-presentation} describes its kernel explicitly:
it is the two-sided ideal generated by the Adem--Wu relations, with each
$P^{i}$ replaced by $H_{i}$.

Taking graded duals therefore yields an injective Hopf algebra morphism
\[
\pi^{\vee}:\mathcal{A}_{q}^{\vee}\longrightarrow\operatorname{QSym},
\]
where $\operatorname{QSym}$ is the Hopf algebra of quasisymmetric functions
over $\mathbb{F}_{q}$ (with its usual grading multiplied by $q-1$). The case
$q=2$ of this relationship is explored in \cite{Turgay,TurgayKaji}. We will
describe the image of $\pi^{\vee}$ explicitly in Remark
\ref{rmk:QSym-subalgebra} below.
\end{remark}

\begin{remark}
If $q=2^{\nu}$, then the Steenrod algebra $\mathcal{A}_{q}$ studied here can
be compared with the Hopf subalgebra $A_{q}$ of $A_{2}$ constructed in
\cite[\S 12.3]{WalkerWood1}. The latter is defined over $\mathbb{F}_{2}$, not
over $\mathbb{F}_{q}$. Walker and Wood's Propositions 12.3.3 and 12.3.5 show
that the generators $\operatorname{Sq}^{i}_{\nu}$ of $A_{q}$ satisfy the same
Adem--Wu relations as our $P^{i}$'s and that the corresponding admissible
monomials form a basis of $A_{q}$ over $\mathbb{F}_{2}$. Hence, by Corollary
\ref{cor:AW-presentation}, we have an isomorphism
\[
\mathcal{A}_{q}\cong\mathbb{F}_{q}\otimes_{\mathbb{F}_{2}} A_{q}
\qquad\text{sending }P^{i}\text{ to }1\otimes\operatorname{Sq}^{i}_{\nu}.
\]
It is an isomorphism of graded Hopf algebras, since the coproduct formulas
\eqref{eq:AW-coproduct} and \cite[Proposition 12.3.6(i)]{WalkerWood1} agree
(as do the degrees and counits). See also \cite[Proposition 12.3.7]%
{WalkerWood1} for a description of the dual of $A_{q}$ as a quotient of the
dual of $A_{2}$.
\end{remark}

\section{The dual Steenrod algebra}

\label{sec:dual-Steenrod}

We next describe the graded dual of the Steenrod algebra, both as an algebra
and as a coalgebra. Over the prime field, the description of the dual of the
algebra of reduced powers goes back to Milnor~\cite{Milnor}. For an arbitrary
finite field, see \cite[Lemma 4.2 and Theorem 4.3]{Smith}. For $q=2$, see also
\cite[\S 3.5 and \S 11.5]{WalkerWood1}, where the Milnor basis is first
constructed from the action on products of variables and then used to describe
the dual Hopf algebra. We will obtain the triangularity argument in Milnor's
lemma directly from our leading monomial lemma (Lemma \ref{lem:AW-leading}),
and give a proof of the coproduct formula that uses only polynomials.

\subsection{The graded dual \texorpdfstring{$A^{\vee}$}{A-dual} and its Hopf
structure}

As before, we set $A=\mathcal{A}_{q}$, and all tensor products in this section
are over $\mathbb{F}_{q}$. Let $A_{d}$ be the homogeneous component of $A$ of
degree $d$. Each $A_{d}$ is finite-dimensional, since by Theorem
\ref{thm:admissible-basis} it has a basis consisting of the admissible
monomials of degree $d$, and any such monomial is indexed by a sequence of
positive integers summing to $d/(q-1)$. Thus, $A$ has a \emph{graded dual}
\[
A^{\vee}=\bigoplus_{d\geq0}A_{d}^{\ast}, \qquad\text{where }A_{d}^{\ast
}=\operatorname{Hom}_{\mathbb{F}_{q}}(A_{d},\mathbb{F}_{q})
\]
(see \cite[\S 1.6]{GriRei} for proofs and more on graded duals; note that
$A^{\vee}$ is called $A^{o}$ there). We regard each $A_{d}^{\ast}$ as a
subspace of the full linear dual of $A$ by extending its elements to be zero
on all homogeneous components other than $A_{d}$. For $\alpha\in A$ and
$\lambda\in A^{\vee}$, we write $\langle\alpha,\lambda\rangle=\lambda(\alpha)$
for the evaluation pairing. We also use the tensor-product pairing, given by
\[
\langle\alpha\otimes\beta,\lambda\otimes\mu\rangle=\langle\alpha
,\lambda\rangle\langle\beta,\mu\rangle.
\]

The graded dual $A^{\vee}$ of the graded Hopf algebra $A$ is itself a graded
Hopf algebra, with multiplication, unit, coproduct, counit and antipode
obtained by dualizing the coproduct, counit, multiplication, unit and antipode
of $A$, respectively. Here the identification $(A\otimes A)^{\vee}\cong
A^{\vee}\otimes A^{\vee}$ is justified by finite-dimensionality in each degree
(the degree-$d$ component of $A\otimes A$ is $\bigoplus_{i+j=d}A_{i}\otimes
A_{j}$). In particular, the product $\lambda\mu$ of any two elements
$\lambda,\mu\in A^{\vee}$ and the coproduct $\Delta^{\vee}(\lambda)$ of any
element $\lambda\in A^{\vee}$ are characterized by
\begin{align}
\langle\alpha,\lambda\mu\rangle &  =\langle\Delta(\alpha),\lambda\otimes
\mu\rangle\qquad\text{for all }\alpha\in A,\label{eq:dual-product}\\
\langle\alpha\otimes\beta,\Delta^{\vee}(\lambda)\rangle &  =\langle\alpha
\beta,\lambda\rangle\qquad\text{for all }\alpha,\beta\in A.
\label{eq:dual-coproduct}%
\end{align}
The unit of $A^{\vee}$ is $\varepsilon$ (the counit of $A$), while its counit
is given by $\lambda\mapsto\lambda(1)$. Dualizing the Hopf algebra axioms
shows that these operations make $A^{\vee}$ a Hopf algebra (see \cite[\S 1.6]%
{GriRei} for details). Since $A$ is cocommutative, the algebra $A^{\vee}$ is commutative.

\subsection{The distinguished elements \texorpdfstring{$\xi_{k}$}{xi-k} of
\texorpdfstring{$A^{\vee}$}{A-dual}}

Let $x$ be a single indeterminate, and consider the action of $A =
\mathcal{A}_{q}$ on $\mathbb{F}_{q}[x]$ (as explained in Remark
\ref{rmk:polring}). For each $h\in\mathbb{N}$, define a linear functional
$\xi_{h} : A \to\mathbb{F}_{q}$ by
\begin{equation}
\langle\alpha,\xi_{h}\rangle=[x^{q^{h}}]\alpha(x) \qquad\text{for all }%
\alpha\in A. \label{eq:dual-xi}%
\end{equation}
This functional belongs to $A^{\vee}$ and is homogeneous of degree $q^{h}-1$,
since a homogeneous operation $\alpha$ of degree $d$ sends $x$ to a
homogeneous polynomial of degree $d+1$. Also, $\xi_{0}=\varepsilon=1_{A^{\vee
}}$: indeed, the functional $\xi_{0}$ is zero in all positive degrees and
sends $1$ to $1$.

We can describe $\xi_{h}$ in terms of the admissible basis. Recall the
sequence $D_{s}$ from (\ref{eq:Ds}).\footnote{For $s>0$, the sequence $D_{s}$
has excess $1$, not $0$ as stated on p.~340 of \cite{Smith}. Indeed, in
\eqref{eq:admissible-excess}, its only nonzero difference $r_{h}(D_{s})$ is
$r_{s}(D_{s})=1$.} For any sequence $I$ of positive integers of length $s$
(allowing $I=()$ when $s=0$), applying each of its reduced powers in turn to
$x$ either raises the exponent by a factor of $q$ or gives $0$, by
\eqref{eq:one-var-frobenius} (the $i=0$ case in that formula is excluded by
positivity, so the exponent cannot stay unchanged). Thus, $P^{I}(x)$ is either
$0$ or $x^{q^{s}}$. By \eqref{eq:one-var-highest}, the latter occurs precisely
when $I=D_{s}$. Hence, for all such $I$, we have
\begin{equation}
P^{I}(x)=%
\begin{cases}
x^{q^{s}}, & \text{if }I=D_{s};\\
0, & \text{otherwise}.
\end{cases}
\label{eq:PI-x}%
\end{equation}
Together with \eqref{eq:dual-xi}, this shows that, for every sequence $I$ of
positive integers (including the empty sequence), we have
\begin{equation}
\langle P^{I},\xi_{h}\rangle=%
\begin{cases}
1, & \text{if }I=D_{h};\\
0, & \text{otherwise}.
\end{cases}
\label{eq:PI-xih}%
\end{equation}

Theorem \ref{thm:admissible-basis} says that the elements $P^{I}$, where $I$
ranges over all admissible sequences of positive integers, form a homogeneous
basis of $A$. The equality (\ref{eq:PI-xih}) shows that each $\xi_{h}$ is an
element of the \emph{dual basis} of this basis: it is a linear functional on
$A$ that sends one of the $P^{I}$ to $1$ while sending all others to $0$.

\begin{noncompile}
Thus, their coordinate functionals form a basis of $A^{\vee}$ (the \emph{dual
basis} of this admissible basis). The preceding equalities show that $\xi_{h}$
is the coordinate functional corresponding to $P^{D_{h}}$ in this dual basis.
\end{noncompile}

By linearity and using \eqref{eq:PI-x} and \eqref{eq:PI-xih}, we see that
every $\alpha\in A$ satisfies
\begin{equation}
\alpha(x)=\sum_{h\geq0}x^{q^{h}}\langle\alpha,\xi_{h}\rangle.
\label{eq:dual-action-on-x}%
\end{equation}
The sum here is finite: $\alpha$ is a linear combination of finitely many
homogeneous elements, and $\xi_{h}$ has degree $q^{h}-1$, so we have
$\left\langle \alpha,\xi_{h}\right\rangle =0$ for all sufficiently large $h$.

\subsection{The polynomial algebra structure}

The following coefficient identity connects products in the dual $A^{\vee}$
with the action of $A$ on the polynomial $e_{n}=x_{1}x_{2}\cdots x_{n}%
\in\mathbb{F}_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $ (see Remark
\ref{rmk:polring}).

\begin{lemma}
\label{lem:dual-pairing-coeff} Let $n\in\mathbb{N}$, and let $h_{1}%
,h_{2},\ldots,h_{n}\in\mathbb{N}$. Then every $\alpha\in A$ satisfies
\begin{equation}
\langle\alpha,\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{n}}\rangle=[x_{1}^{q^{h_{1}%
}}x_{2}^{q^{h_{2}}}\cdots x_{n}^{q^{h_{n}}}]\,\alpha(e_{n}).
\label{eq:dual-pairing-coeff}%
\end{equation}

\end{lemma}

\begin{proof}
The case $n=0$ is trivial; we thus assume that $n$ is positive.

Both sides of \eqref{eq:dual-pairing-coeff} are linear in $\alpha$, so it
suffices to prove it for $\alpha=P^{I}$, where $I\in\mathbb{N}^{s}$ for some
$s\in\mathbb{N}$.

So let $s\in\mathbb{N}$ and $I\in\mathbb{N}^{s}$. Let $\Delta_{n}%
:A\longrightarrow A^{\otimes n}$ be the iterated coproduct into $n$ factors,
with $\Delta_{1}=\operatorname{id}$. Iterating \eqref{eq:AW-coproduct} gives%
\[
\Delta_{n}\left(  P^{i}\right)  =\sum_{j_{1}+j_{2}+\cdots+j_{n}=i}P^{j_{1}%
}\otimes P^{j_{2}}\otimes\cdots\otimes P^{j_{n}}\qquad\text{for each }%
i\in\mathbb{N}.
\]
Since the map $\Delta_{n}$ is multiplicative (being an algebra morphism), we
thus have%
\begin{equation}
\Delta_{n}(P^{I})=\sum_{J_{1}+J_{2}+\cdots+J_{n}=I}P^{J_{1}}\otimes P^{J_{2}%
}\otimes\cdots\otimes P^{J_{n}}, \label{pf.lem:dual-pairing-coeff.3}%
\end{equation}
where each $J_{a}$ ranges over $\mathbb{N}^{s}$ and the addition is entrywise.
On the other hand, (\ref{eq:iterated-Cartan-k}) gives
\begin{equation}
P^{I}(e_{n})=\sum_{J_{1}+J_{2}+\cdots+J_{n}=I}P^{J_{1}}(x_{1})P^{J_{2}}\left(
x_{2}\right)  \cdots P^{J_{n}}(x_{n}). \label{pf.lem:dual-pairing-coeff.4}%
\end{equation}
In each summand on the right-hand side, each factor $P^{J_{a}}(x_{a})$ is a
polynomial in $x_{a}$ alone (since Remark \ref{rmk:polring} shows that the
embedding of $\mathbb{F}_{q}\left[  x_{a}\right]  $ into $\mathbb{F}%
_{q}\left[  x_{1},x_{2},\ldots,x_{n}\right]  $ respects the operations $P^{i}%
$), and thus we have%
\begin{align}
&  [x_{1}^{q^{h_{1}}}x_{2}^{q^{h_{2}}}\cdots x_{n}^{q^{h_{n}}}]P^{J_{1}}%
(x_{1})P^{J_{2}}\left(  x_{2}\right)  \cdots P^{J_{n}}(x_{n})\nonumber\\
&  =\prod_{a=1}^{n}[x_{a}^{q^{h_{a}}}]P^{J_{a}}(x_{a})\nonumber\\
&  =\prod_{a=1}^{n}[x^{q^{h_{a}}}]P^{J_{a}}(x)
\label{pf.lem:dual-pairing-coeff.5}%
\end{align}
(since the polynomial ring $\mathbb{F}_{q}\left[  x_{a}\right]  $ can be
identified with $\mathbb{F}_{q}\left[  x\right]  $ by renaming the variable
$x_{a}$ as $x$).

Extracting the coefficient on the right-hand side of
\eqref{eq:dual-pairing-coeff}, we now obtain
\begin{align*}
&  \left[  x_{1}^{q^{h_{1}}}x_{2}^{q^{h_{2}}}\cdots x_{n}^{q^{h_{n}}}\right]
P^{I}(e_{n})\\
&  =\sum_{J_{1}+J_{2}+\cdots+J_{n}=I}[x_{1}^{q^{h_{1}}}x_{2}^{q^{h_{2}}}\cdots
x_{n}^{q^{h_{n}}}]P^{J_{1}}(x_{1})P^{J_{2}}\left(  x_{2}\right)  \cdots
P^{J_{n}}(x_{n})\qquad\left(  \text{by \eqref{pf.lem:dual-pairing-coeff.4}}%
\right) \\
&  =\sum_{J_{1}+J_{2}+\cdots+J_{n}=I}\ \ \prod_{a=1}^{n}[x^{q^{h_{a}}%
}]P^{J_{a}}(x)\qquad\left(  \text{by \eqref{pf.lem:dual-pairing-coeff.5}}%
\right) \\
&  =\sum_{J_{1}+J_{2}+\cdots+J_{n}=I}\ \ \prod_{a=1}^{n}\langle P^{J_{a}}%
,\xi_{h_{a}}\rangle\qquad\left(  \text{since \eqref{eq:dual-xi} yields
}\langle P^{J_{a}},\xi_{h_{a}}\rangle=[x^{q^{h_{a}}}]P^{J_{a}}(x)\right) \\
&  =\sum_{J_{1}+J_{2}+\cdots+J_{n}=I}\langle P^{J_{1}}\otimes P^{J_{2}}%
\otimes\cdots\otimes P^{J_{n}},\xi_{h_{1}}\otimes\xi_{h_{2}}\otimes
\cdots\otimes\xi_{h_{n}}\rangle\\
&  =\left\langle \sum_{J_{1}+J_{2}+\cdots+J_{n}=I}P^{J_{1}}\otimes P^{J_{2}%
}\otimes\cdots\otimes P^{J_{n}},\xi_{h_{1}}\otimes\xi_{h_{2}}\otimes
\cdots\otimes\xi_{h_{n}}\right\rangle \\
&  =\langle\Delta_{n}(P^{I}),\xi_{h_{1}}\otimes\xi_{h_{2}}\otimes\cdots
\otimes\xi_{h_{n}}\rangle\qquad\left(  \text{by
\eqref{pf.lem:dual-pairing-coeff.3}}\right) \\
&  =\langle P^{I},\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{n}}\rangle
\end{align*}
(by the equality \eqref{eq:dual-product}, or, rather, its iterated version
$\left\langle \Delta_{n}\left(  \alpha\right)  ,\lambda_{1}\otimes\lambda
_{2}\otimes\cdots\otimes\lambda_{n}\right\rangle =\left\langle \alpha
,\lambda_{1}\lambda_{2}\cdots\lambda_{n}\right\rangle $).

This proves the claim (\ref{eq:dual-pairing-coeff}) for $\alpha=P^{I}$, which
(as we have explained) is sufficient.
\end{proof}

Let $\mathcal{R}$ be the set of all sequences $R=(r_{1},r_{2},r_{3},\ldots)$
of nonnegative integers with finitely many nonzero entries. For $R\in
\mathcal{R}$, we set
\[
\left\vert R\right\vert =\sum_{h\geq1}r_{h}\qquad\text{and}\qquad\xi^{R}%
=\prod_{h\geq1}\xi_{h}^{r_{h}}\in A^{\vee}.
\]
In view of \eqref{eq:admissible-differences} and
\eqref{eq:admissible-differences-inverse}, the elements of $\mathcal{R}$
correspond bijectively to the admissible sequences of positive integers
(including the empty sequence). Namely, for any $R=(r_{1},r_{2},r_{3}%
,\ldots)\in\mathcal{R}$, we let $I(R)$ be the admissible sequence $\left(
i_{1},i_{2},\ldots,i_{s}\right)  $ obtained from the sequence
\[
\left(  i_{1},i_{2},i_{3},\ldots\right)  ,\qquad\text{where }i_{h}=\sum_{j\geq
h}q^{j-h}r_{j},
\]
by discarding its trailing zeros (which begin precisely at the point where the
trailing zeroes of $R$ begin). Then $r_{h}(I(R))=r_{h}$ for each $h\geq1$, and
thus $\epsilon(I(R))=|R|$. Thus, the map
\begin{align*}
\mathcal{R}  &  \rightarrow\left\{  \text{admissible sequences of positive
integers}\right\}  ,\\
R  &  \mapsto I\left(  R\right)
\end{align*}
is a bijection (the surjectivity follows from
(\ref{eq:admissible-differences-inverse})).

Order the elements of $\mathcal{R}$ lexicographically from the right: for
distinct sequences $R=(r_{1},r_{2},r_{3},\ldots)$ and $T=(t_{1},t_{2}%
,t_{3},\ldots)$ in $\mathcal{R}$, we write $R<T$ if $r_{h}<t_{h}$ for the
\textbf{largest} $h$ such that $r_{h}\neq t_{h}$. This defines a total order,
since only finitely many entries of each sequence are nonzero (so all relevant
axioms for a total order can be checked after truncating the infinite
sequences to finite prefixes).

We can now prove Milnor's triangularity lemma. (Compare the related
triangularity argument in \cite[Theorem 3.5.1]{WalkerWood1}, which likewise
builds on the leading monomial calculation.)\footnote{The proof of \cite[Lemma
4.2]{Smith} needs some care: in Smith's notation, $K^{\prime}$ should be
obtained from $K$ by decrementing its last nonzero entry by $1$, rather than
by removing that entry altogether. Also, the definition of $\xi_{\ell}$ as a
dual basis element cannot be applied directly to the possibly inadmissible
sequence $J^{\prime\prime}$ in his formula (4). The action on a linear form
and the restrictions on the lengths of the sequences can be used to justify
the required vanishing. Our proof proceeds differently.}

\begin{lemma}
[Milnor's triangularity lemma]\label{lem:dual-triangular} Let $R,T\in
\mathcal{R}$. Then,
\begin{equation}
\langle P^{I(R)},\xi^{T}\rangle=
\begin{cases}
1, & \text{if }R=T;\\
0, & \text{if }R<T.
\end{cases}
\label{eq:dual-triangular}%
\end{equation}

\end{lemma}

\begin{proof}
Choose a positive integer $n$ such that $n\geq|R|$ and $n\geq|T|$. For any
$U=(u_{1},u_{2},u_{3},\ldots)\in\mathcal{R}$ with $\left\vert U\right\vert
\leq n$, let $m_{U}$ be the monomial in $\mathbb{F}_{q}[x_{1},x_{2}%
,\ldots,x_{n}]$ whose exponent sequence is
\[
\left(  \underbrace{q^{s},\ldots,q^{s}}_{u_{s}\text{ entries}}%
,\ \underbrace{q^{s-1},\ldots,q^{s-1}}_{u_{s-1}\text{ entries}},\ \ldots
,\ \underbrace{q^{1},\ldots,q^{1}}_{u_{1}\text{ entries}}%
,\ \underbrace{1,\ldots,1}_{n-|U|\text{ entries}}\right)  ,
\]
where $s$ is any integer $\geq3$ with $u_{h}=0$ for all $h>s$.

Now, write $R$ and $T$ as $R=\left(  r_{1},r_{2},r_{3},\ldots\right)  $ and
$T=\left(  t_{1},t_{2},t_{3},\ldots\right)  $. Choose an integer $s\geq3$ with
$t_{h}=0$ for all $h>s$, and set
\[
(h_{1},h_{2},\ldots,h_{n})=\left(  \underbrace{s,\ldots,s}_{t_{s}\text{
entries}},\ \underbrace{s-1,\ldots,s-1}_{t_{s-1}\text{ entries}}%
,\ \ldots,\ \underbrace{1,\ldots,1}_{t_{1}\text{ entries}}%
,\ \underbrace{0,\ldots,0}_{n-|T|\text{ entries}}\right)  .
\]
(The sequence on the right has length $n$, since $\sum_{j=1}^{s}t_{j}=|T|$.)
Thus, by the definition of $m_{T}$, we have
\[
m_{T}=x_{1}^{q^{h_{1}}}x_{2}^{q^{h_{2}}}\cdots x_{n}^{q^{h_{n}}}.
\]
Furthermore, since $A^{\vee}$ is commutative and $\xi_{0}=1$, we have
\[
\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{n}}=\xi_{s}^{t_{s}}\xi_{s-1}^{t_{s-1}%
}\cdots\xi_{1}^{t_{1}}\xi_{0}^{n-|T|}=\xi^{T}.
\]
Hence, Lemma \ref{lem:dual-pairing-coeff}, applied to this sequence
$(h_{1},h_{2},\ldots,h_{n})$ and to $\alpha=P^{I(R)}$, yields
\begin{equation}
\langle P^{I(R)},\xi^{T}\rangle=[m_{T}]P^{I(R)}(e_{n}).
\label{eq:dual-pairing-mon}%
\end{equation}
Since $\epsilon(I(R))=\left\vert R\right\vert \leq n$ (and since $r_{h}\left(
I\left(  R\right)  \right)  =r_{h}$ for each $h\geq1$), Lemma
\ref{lem:AW-leading} says that $m_{R}$ is the leading monomial of
$P^{I(R)}(e_{n})$, and that its coefficient is $1$. Thus, if $R=T$, then the
right-hand side of \eqref{eq:dual-pairing-mon} is $1$. It remains to handle
the case when $R<T$. In this case, let $h$ be the largest index for which
$r_{h}\neq t_{h}$; then, $r_{h}<t_{h}$. The exponent sequences of $m_{R}$ and
$m_{T}$ have the same blocks of powers $q^{j}$ for $j>h$ (since $r_{j}=t_{j}$
for $j>h$), but the latter has more entries equal to $q^{h}$ (since
$r_{h}<t_{h}$). Hence, $m_{T}$ is strictly larger than $m_{R}$ in the
lexicographic order on monomials. Consequently, its coefficient in
$P^{I(R)}(e_{n})$ is zero (since $m_{R}$ is the leading monomial of
$P^{I(R)}(e_{n})$). This completes the proof of \eqref{eq:dual-triangular}.
\end{proof}

\begin{theorem}
[Polynomiality of the dual Steenrod algebra]\label{thm:dual-polynomial} The
graded algebra $A^{\vee}$ is a polynomial algebra freely generated by the
homogeneous elements $\xi_{1},\xi_{2},\xi_{3},\ldots$, with $\deg\xi_{h}%
=q^{h}-1$.
\end{theorem}

\begin{proof}
Write each $R\in\mathcal{R}$ as $R=\left(  r_{1},r_{2},r_{3},\ldots\right)  $.
For each $R\in\mathcal{R}$, we have $P^{I\left(  R\right)  }=P^{i_{1}}%
P^{i_{2}}P^{i_{3}}\cdots$ for $i_{h}=\sum_{j\geq h}q^{j-h}r_{j}$, and
therefore%
\begin{align}
\deg P^{I(R)}  &  =(q-1)\sum_{h\geq1}\sum_{j\geq h}q^{j-h}r_{j}=\sum_{j\geq
1}\underbrace{(q-1)\sum_{h=1}^{j}q^{j-h}}_{=q^{j}-1}r_{j}\nonumber\\
&  =\sum_{j\geq1}(q^{j}-1)r_{j}. \label{eq:dual-degree-match1}%
\end{align}
Also, for each $R\in\mathcal{R}$, we have $\xi^{R}=\prod_{j\geq1}\xi
_{j}^{r_{j}}$ and thus%
\begin{equation}
\deg\xi^{R}=\sum_{j\geq1}\underbrace{\left(  \deg\xi_{j}\right)  }_{=q^{j}%
-1}r_{j}=\sum_{j\geq1}(q^{j}-1)r_{j}. \label{eq:dual-degree-match2}%
\end{equation}

Fix $d\in\mathbb{N}$, and let $\mathcal{R}_{d}=\{R\in\mathcal{R}\mid
\sum_{j\geq1}(q^{j}-1)r_{j}=d\}$. This is a finite set: each $r_{j}$ is
bounded by $d/(q^{j}-1)$, and must vanish if $q^{j}-1>d$. By Theorem
\ref{thm:admissible-basis} and \eqref{eq:dual-degree-match1}, the elements
$P^{I(R)}$ for $R\in\mathcal{R}_{d}$ form a basis of $A_{d}$, whereas
(\ref{eq:dual-degree-match2}) shows that the elements $\xi^{R}$ for
$R\in\mathcal{R}_{d}$ belong to $A_{d}^{\ast}$. By Lemma
\ref{lem:dual-triangular}, the square matrix
\[
\left(  \langle P^{I(R)},\xi^{T}\rangle\right)  _{R,T\in\mathcal{R}_{d}}%
\]
(with rows and columns both indexed in increasing order) is lower triangular
with all diagonal entries equal to $1$. It is thus invertible. Therefore the
$\xi^{R}$ for $R\in\mathcal{R}_{d}$ form a basis of $A_{d}^{\ast}$ (since this
matrix is the matrix of their values on a basis of $A_{d}$). As $d$ was
arbitrary, we see that the monomials $\xi^{R}$ for $R\in\mathcal{R}$ form a
basis of $A^{\vee}$. As $A^{\vee}$ is commutative, this shows that the algebra
morphism from the polynomial algebra $\mathbb{F}_{q}[z_{1},z_{2},z_{3}%
,\ldots]$ to $A^{\vee}$ sending each $z_{h}$ to $\xi_{h}$ sends a basis to a
basis (namely, it sends the basis of all monomials $z_{1}^{r_{1}}z_{2}^{r_{2}%
}z_{3}^{r_{3}}\cdots$ to the basis of all monomials $\xi_{1}^{r_{1}}\xi
_{2}^{r_{2}}\xi_{3}^{r_{3}}\cdots=\xi^{R}$), and hence is an isomorphism.
\end{proof}

The basis of $A$ dual to this monomial basis of $A^{\vee}$ is known as the
\emph{Milnor basis} (see \cite[\S 5]{Smith}). In \cite[Theorem 3.5.1 and
Theorem 11.5.1]{WalkerWood1}, the Milnor basis is instead constructed first
and used to show that the graded dual is a polynomial algebra.

\begin{remark}
\label{rmk:QSym-subalgebra} We can now describe the image of the Steenrod
algebra's graded dual $A^{\vee}$ under the embedding $\pi^{\vee}$ from Remark
\ref{rmk:NSym-quotient}. Recall that $\operatorname*{NSym}$ has a basis
consisting of the products $H_{i_{1}}H_{i_{2}}\cdots H_{i_{s}}$ (indexed by
sequences $I=(i_{1},i_{2},\ldots,i_{s})$ of positive integers). The basis of
$\operatorname{QSym}$ dual to this basis consists of the monomial
quasisymmetric functions $M_{I}$. Thus, for each such $I$, the $M_{I}%
$-coefficient of $\pi^{\vee}\left(  \xi_{h}\right)  $ is
\[
\bigl\langle H_{i_{1}}H_{i_{2}}\cdots H_{i_{s}},\pi^{\vee}(\xi_{h}%
)\bigr\rangle=\bigl\langle P^{I},\xi_{h}\bigr\rangle=%
\begin{cases}
1, & \text{if }I=D_{h};\\
0, & \text{otherwise}%
\end{cases}
\]
by \eqref{eq:PI-xih} (which holds even when $I$ is not admissible).
Consequently,
\[
\pi^{\vee}(\xi_{h})=M_{D_{h}}.
\]
Theorem \ref{thm:dual-polynomial} thus identifies $\mathcal{A}_{q}^{\vee}$
with the polynomial subalgebra
\[
\mathbb{F}_{q}\bigl[M_{(1)},M_{(q,1)},M_{(q^{2},q,1)},\ldots\bigr]\subseteq
\operatorname{QSym}.
\]
It is a Hopf subalgebra of $\operatorname{QSym}$.
\end{remark}

\subsection{The coproduct in the dual}

The following formula due to Milnor helps explicitly compute the coproduct in
$A^{\vee}$ in the generating set $\left\{  \xi_{1},\xi_{2},\xi_{3}%
,\ldots\right\}  $:

\begin{theorem}
[Milnor's coproduct formula]\label{thm:dual-coproduct} For each $k\in
\mathbb{N}$, we have
\begin{equation}
\Delta^{\vee}(\xi_{k})=\sum_{i+j=k}\xi_{i}^{q^{j}}\otimes\xi_{j},
\label{eq:dual-Milnor-coproduct}%
\end{equation}
where $i$ and $j$ range over $\mathbb{N}$ in the sum (recall that $\xi
_{0}=1_{A^{\vee}}$). Moreover, the counit of $A^{\vee}$ sends $\xi_{k}$ to $0$
for $k>0$.
\end{theorem}

For example, for $k=1$ and $k=2$, the coproduct formula
(\ref{eq:dual-Milnor-coproduct}) says%
\begin{align*}
\Delta^{\vee}(\xi_{1})  &  =\xi_{1}\otimes1+1\otimes\xi_{1},\\
\Delta^{\vee}(\xi_{2})  &  =\xi_{2}\otimes1+\xi_{1}^{q}\otimes\xi_{1}%
+1\otimes\xi_{2}.
\end{align*}
Since $\Delta^{\vee}$ is an algebra morphism, Theorem \ref{thm:dual-coproduct}
describes it completely. For $q=2$, a derivation of this coproduct formula
from the product formula for Milnor basis elements is given in
\cite[Proposition 11.5.2(i)]{WalkerWood1}.

\begin{proof}
[First proof of Theorem \ref{thm:dual-coproduct}.]Fix $k\in\mathbb{N}$. We
first compute the action of arbitrary Steenrod operations on $x^{q^{j}}%
\in\mathbb{F}_{q}\left[  x\right]  $ for $j\in\mathbb{N}$. More precisely, we
claim that
\begin{equation}
\left[  x^{q^{k}}\right]  \alpha(x^{q^{j}})=%
\begin{cases}
\langle\alpha,\xi_{k-j}^{q^{j}}\rangle, & \text{if }j\leq k;\\
0, & \text{if }j>k
\end{cases}
\label{eq:dual-x-qj}%
\end{equation}
for every $\alpha\in A$. The case $j>k$ is clear because all homogeneous
operations in $A$ have nonnegative degree, so that every monomial of
$\alpha(x^{q^{j}})$ has degree at least $q^{j}>q^{k}$.

To prove the other case, we first make explicit the action of $\alpha$ on a
power $x^{m}$ of $x$, where $m$ is any positive integer.

Recall that $e_{m}=x_{1}x_{2}\cdots x_{m}$. We first observe that every
monomial of $\alpha(e_{m})$ has the form $x_{1}^{q^{h_{1}}}x_{2}^{q^{h_{2}}%
}\cdots x_{m}^{q^{h_{m}}}$ for some $(h_{1},h_{2},\ldots,h_{m})\in
\mathbb{N}^{m}$. Indeed, it suffices to check this for $\alpha=P^{I}$, where
$I\in\mathbb{N}^{s}$ for some $s\in\mathbb{N}$ (since these elements span
$A$). But the equality \eqref{pf.lem:dual-pairing-coeff.4} (with $n=m$) gives
\[
P^{I}(e_{m})=\sum_{J_{1}+\cdots+J_{m}=I}P^{J_{1}}(x_{1})P^{J_{2}}(x_{2})\cdots
P^{J_{m}}(x_{m}).
\]
Each factor $P^{J_{a}}(x_{a})$ in each addend is either $0$ or a monomial of
the form $x_{a}^{q^{h_{a}}}$, by \eqref{eq:one-var-frobenius} (applied
repeatedly, as in the proof of Lemma \ref{lem:one-var-highest}). This proves
our observation.

By Lemma \ref{lem:dual-pairing-coeff} (applied with $n=m$), we have
\[
\left[  x_{1}^{q^{h_{1}}}x_{2}^{q^{h_{2}}}\cdots x_{m}^{q^{h_{m}}}\right]
\alpha(e_{m})=\langle\alpha,\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{m}}%
\rangle\qquad\text{for all }h_{1},h_{2},\ldots,h_{m}\in\mathbb{N}.
\]
Combining this with our observation about monomials of $\alpha\left(
e_{m}\right)  $ gives
\begin{equation}
\alpha(e_{m})=\sum_{h_{1},h_{2},\ldots,h_{m}\in\mathbb{N}}\langle\alpha
,\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{m}}\rangle\,x_{1}^{q^{h_{1}}}%
x_{2}^{q^{h_{2}}}\cdots x_{m}^{q^{h_{m}}}. \label{eq:dual-action-on-em}%
\end{equation}
Although the sum ranges over infinitely many tuples, only finitely many
addends are nonzero: the monomials indexed by the tuples are distinct, and
$\alpha(e_{m})$ is a polynomial.

Next, consider the $\mathbb{F}_{q}$-algebra morphism
\[
\sigma:\mathbb{F}_{q}[x_{1},x_{2},\ldots,x_{m}]\longrightarrow\mathbb{F}%
_{q}[x],\qquad x_{a}\longmapsto x.
\]
This morphism is the pullback along the diagonal linear map $\mathbb{F}%
_{q}\rightarrow\mathbb{F}_{q}^{m}$ sending $v$ to $(v,v,\ldots,v)$. Thus, by
the naturality of the reduced powers (Proposition \ref{prop.basic}(e)), we
have $\sigma\circ P^{i}=P^{i}\circ\sigma$ for each $i\in\mathbb{N}$. As
$\alpha$ is a linear combination of composites of reduced powers, this
entails
\[
\sigma(\alpha(f))=\alpha(\sigma(f))\qquad\text{for all }f\in\mathbb{F}%
_{q}[x_{1},x_{2},\ldots,x_{m}].
\]
Therefore, and because of $\sigma(e_{m})=x^{m}$, we can apply $\sigma$ to
\eqref{eq:dual-action-on-em} and obtain%
\begin{equation}
\alpha(x^{m})=\sum_{h_{1},h_{2},\ldots,h_{m}\in\mathbb{N}}\langle\alpha
,\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{m}}\rangle\,x^{q^{h_{1}}+q^{h_{2}}%
+\cdots+q^{h_{m}}}. \label{eq:dual-action-on-xm}%
\end{equation}
Unlike in \eqref{eq:dual-action-on-em}, different tuples on the right-hand
side of \eqref{eq:dual-action-on-xm} can yield the same monomial. The
coefficient of $x^{q^{k}}$ is therefore a sum over all tuples $(h_{1}%
,h_{2},\ldots,h_{m})$ satisfying $q^{h_{1}}+q^{h_{2}}+\cdots+q^{h_{m}}=q^{k}$.
Each $h_{a}$ in such a tuple must be at most $k$, since $q^{h_{a}}\leq
q^{h_{1}}+q^{h_{2}}+\cdots+q^{h_{m}}$. Thus, we obtain
\begin{equation}
\left[  x^{q^{k}}\right]  \alpha(x^{m})=\sum_{\substack{0\leq h_{1}%
,h_{2},\ldots,h_{m}\leq k;\\q^{h_{1}}+q^{h_{2}}+\cdots+q^{h_{m}}=q^{k}%
}}\langle\alpha,\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{m}}\rangle.
\label{eq:dual-action-on-xm-coeff}%
\end{equation}

The sum on the right-hand side can be computed without enumerating these
tuples. To do so, consider the polynomial
\begin{equation}
T_{k}(x)=\sum_{i=0}^{k}\xi_{i}x^{q^{i}}\in A^{\vee}[x]. \label{eq:dual-Tk}%
\end{equation}
(Here $x$ is an indeterminate over $A^{\vee}$, and the coefficients belong to
$A^{\vee}$ rather than to $\mathbb{F}_{q}$.) Expanding the $m$ factors of
$T_{k}(x)^{m}$ gives
\[
T_{k}(x)^{m}=\sum_{0\leq h_{1},h_{2},\ldots,h_{m}\leq k}\xi_{h_{1}}\xi_{h_{2}%
}\cdots\xi_{h_{m}}x^{q^{h_{1}}+q^{h_{2}}+\cdots+q^{h_{m}}}.
\]
Extracting the coefficient of $x^{q^{k}}$, we obtain
\[
\left[  x^{q^{k}}\right]  (T_{k}(x)^{m})=\sum_{\substack{0\leq h_{1}%
,h_{2},\ldots,h_{m}\leq k;\\q^{h_{1}}+q^{h_{2}}+\cdots+q^{h_{m}}=q^{k}}%
}\xi_{h_{1}}\xi_{h_{2}}\cdots\xi_{h_{m}}.
\]
Comparing this equality with \eqref{eq:dual-action-on-xm-coeff}, and using the
linearity of the pairing in its second entry, we conclude that
\begin{equation}
\left[  x^{q^{k}}\right]  \alpha(x^{m})=\langle\alpha,[x^{q^{k}}](T_{k}%
(x)^{m})\rangle. \label{eq:dual-Tk-pair}%
\end{equation}
Note that the coefficient extraction inside the pairing yields an element of
$A^{\vee}$, which can then be paired with $\alpha$.

We now specialize to $m=q^{j}$, where $j\leq k$. Since $A^{\vee}[x]$ is a
commutative algebra in characteristic $p$, the $q^{j}$-th power map on this
algebra is a ring endomorphism. Consequently, the definition of $T_{k}\left(
x\right)  $ yields
\[
T_{k}(x)^{q^{j}}=\sum_{i=0}^{k}(\xi_{i}x^{q^{i}})^{q^{j}}=\sum_{i=0}^{k}%
\xi_{i}^{q^{j}}x^{q^{i+j}}.
\]
In this last sum, the exponent of $x$ equals $q^{k}$ precisely when $i=k-j$.
As $j\leq k$, this index indeed belongs to $\{0,1,\ldots,k\}$. Therefore,
\[
\left[  x^{q^{k}}\right]  (T_{k}(x)^{q^{j}})=\xi_{k-j}^{q^{j}}.
\]
Substituting $m=q^{j}$ into \eqref{eq:dual-Tk-pair} and using this last
equality, we obtain $[x^{q^{k}}]\alpha(x^{q^{j}})=\langle\alpha,\xi
_{k-j}^{q^{j}}\rangle$. This completes the proof of \eqref{eq:dual-x-qj}.

For arbitrary $\alpha,\beta\in A$, we now have
\begin{align*}
\langle\alpha\beta,\xi_{k}\rangle &  =[x^{q^{k}}]\alpha(\beta(x))\qquad\left(
\text{by \eqref{eq:dual-xi}}\right) \\
&  =[x^{q^{k}}]\alpha\left(  \sum_{j\geq0}x^{q^{j}}\langle\beta,\xi_{j}%
\rangle\right)  \qquad\left(  \text{by \eqref{eq:dual-action-on-x}, applied to
}\beta\text{ instead of }\alpha\right) \\
&  =\sum_{j\geq0}\langle\beta,\xi_{j}\rangle\left[  x^{q^{k}}\right]
\alpha(x^{q^{j}})\\
&  =\sum_{j=0}^{k}\langle\beta,\xi_{j}\rangle\langle\alpha,\xi_{k-j}^{q^{j}%
}\rangle\qquad\left(  \text{by \eqref{eq:dual-x-qj}}\right) \\
&  =\sum_{j=0}^{k}\langle\alpha,\xi_{k-j}^{q^{j}}\rangle\langle\beta,\xi
_{j}\rangle=\left\langle \alpha\otimes\beta,\sum_{j=0}^{k}\xi_{k-j}^{q^{j}%
}\otimes\xi_{j}\right\rangle \\
&  =\left\langle \alpha\otimes\beta,\sum_{i+j=k}\xi_{i}^{q^{j}}\otimes\xi
_{j}\right\rangle \qquad\left(  \text{upon substituting }i\text{ for
}k-j\right)  .
\end{align*}
On the other hand, \eqref{eq:dual-coproduct} says that $\langle\alpha\beta
,\xi_{k}\rangle=\langle\alpha\otimes\beta,\Delta^{\vee}(\xi_{k})\rangle$.
Comparing these two equalities, we obtain
\[
\langle\alpha\otimes\beta,\Delta^{\vee}(\xi_{k})\rangle=\left\langle
\alpha\otimes\beta,\sum_{i+j=k}\xi_{i}^{q^{j}}\otimes\xi_{j}\right\rangle
\qquad\text{for all }\alpha,\beta\in A.
\]
Since the tensor-product pairing between $A\otimes A$ and $A^{\vee}\otimes
A^{\vee}$ is nondegenerate, and since the pure tensors $\alpha\otimes\beta$
span $A\otimes A$, this proves \eqref{eq:dual-Milnor-coproduct}.

Finally, the claim about the counit is easy: If $k>0$, then $\varepsilon
_{A^{\vee}}\left(  \xi_{k}\right)  =\xi_{k}(1)=\left\langle 1,\xi
_{k}\right\rangle =[x^{q^{k}}]x=0$ (since $k>0$ entails $q^{k}\neq1$). Thus
Theorem \ref{thm:dual-coproduct} is proved.
\end{proof}

\begin{proof}
[Alternative proof of Theorem \ref{thm:dual-coproduct} using quasisymmetric
functions.]Remark \ref{rmk:QSym-subalgebra} gives a short explanation of the
coproduct formula as well. Recall that $M_{I}$ is the element of
$\operatorname{QSym}$ dual to the product $H_{i_{1}}H_{i_{2}}\cdots H_{i_{s}}$
for $I=(i_{1},i_{2},\ldots,i_{s})$. Since multiplication of two such products
in $\operatorname{NSym}$ concatenates their indexing sequences, the coproduct
in $\operatorname{QSym}$ satisfies
\[
\Delta_{\operatorname{QSym}}(M_{I})=\sum_{I=JK}M_{J}\otimes M_{K},
\]
where $JK$ denotes concatenation and the sum ranges over all ways of splitting
$I$ into a prefix $J$ and a suffix $K$ (either of which can be empty). In
particular, if $i,j,k\in\mathbb{N}$ satisfy $i+j=k$, then the prefix of length
$i$ and suffix of length $j$ of $D_{k}$ are $q^{j}D_{i}$ (entrywise
multiplication by $q^{j}$) and $D_{j}$, respectively. Thus,
\begin{equation}
\Delta_{\operatorname{QSym}}(M_{D_{k}})=\sum_{i+j=k}M_{q^{j}D_{i}}\otimes
M_{D_{j}}. \label{pf:thm:dual-coproduct:Qsym:2}%
\end{equation}
But in characteristic $p$ we have $M_{q^{j}I}=M_{I}^{q^{j}}$ for every
sequence $I$ of positive integers: this follows from the usual monomial
expansion $M_{I}=\sum_{a_{1}<a_{2}<\cdots<a_{s}}y_{a_{1}}^{i_{1}}y_{a_{2}%
}^{i_{2}}\cdots y_{a_{s}}^{i_{s}}$ and the Frobenius endomorphism, first in
any finite number of variables and then in $\operatorname{QSym}$. (It also
holds for the empty sequence, since $M_{()}=1$.) Hence, in characteristic $p$,
the equality (\ref{pf:thm:dual-coproduct:Qsym:2}) rewrites as%
\[
\Delta_{\operatorname{QSym}}(M_{D_{k}})=\sum_{i+j=k}M_{D_{i}}^{q^{j}}\otimes
M_{D_{j}}.
\]
As $\pi^{\vee}(\xi_{h})=M_{D_{h}}$ for each $h\in\mathbb{N}$ (see Remark
\ref{rmk:QSym-subalgebra}), and since $\pi^{\vee}$ is an injective Hopf
algebra morphism, this proves \eqref{eq:dual-Milnor-coproduct} (using the
injectivity of $\pi^{\vee}\otimes\pi^{\vee}$). The counit formula follows from
$\deg\xi_{k}=q^{k}-1>0$ for $k>0$ (since the counit of $A^{\vee}$ sends any
homogeneous element of positive degree to $0$).
\end{proof}

\begin{remark}
Smith's proof of (\ref{eq:dual-Milnor-coproduct}) in his \cite[proof of
Theorem 4.3]{Smith}, after a slight repair, amounts to reformulating our first
proof in the language of coactions. Smith purports to define a map
$\lambda^{\ast}:\mathbb{F}_{q}\left[  x\right]  \rightarrow\mathbb{F}%
_{q}\left[  x\right]  \otimes A^{\vee}$ by the formula (in our notation)
\[
\lambda^{\ast}(x^{m})=\sum_{R\in\mathcal{R}}P^{I(R)}(x^{m})\otimes\xi^{R}.
\]
Two qualifications are necessary here. First, the target of this map must be a
completed tensor product (the sum on the right hand side is generally
infinite). Second, the bases $P^{I(R)}$ and $\xi^{R}$ are merely triangularly
paired (Lemma \ref{lem:dual-triangular}), not dual bases. In fact, contrary to
Smith's claim, the map need not be an algebra morphism.\footnote{For example,
if $q=2$, then the coefficient of $x^{6}$ in $\lambda^{*}(x^{3})$ is $\xi
_{1}^{3}$ (since $P^{3}(x^{3})=x^{6}$ and $P^{2}P^{1}(x^{3})=0$), whereas that
in $\lambda^{*}(x)^{3}$ is $\xi_{1}^{3}+\xi_{2}$.}

However, we can restrict the map $\lambda^{\ast}$ to the subspace
\[
W=\bigoplus_{j\geq0}\mathbb{F}_{q}x^{q^{j}}\subseteq\mathbb{F}_{q}[x]
\]
(which is an $A$-submodule by \eqref{eq:one-var-frobenius}). On this subspace,
Smith's formula gives
\begin{equation}
\lambda^{\ast}(x^{q^{j}})=\sum_{h\geq0}x^{q^{j+h}}\otimes\xi_{h}^{q^{j}}%
\qquad\text{for all }j\in\mathbb{N}. \label{eq:Smith-restricted-coaction}%
\end{equation}
Indeed, by \eqref{eq:one-var-frobenius}, the only admissible sequences of
positive integers whose corresponding Steenrod operations act nontrivially on
$x^{q^{j}}$ are $\left(  q^{j+h-1},q^{j+h-2},\ldots,q^{j}\right)  $ for
$h\geq0$ (this means the empty sequence when $h=0$); the corresponding
monomial $\xi^{R}$ is $\xi_{h}^{q^{j}}$, by the definition of $I(R)$.

Thus, the restricted map $\lambda^{\ast}$ takes values in the completion
\[
W\widehat{\otimes}A^{\vee}:=\prod_{d\geq0}\left(  W\otimes(A^{\vee}%
)_{d}\right)  .
\]
Moreover, \eqref{eq:dual-x-qj} and the fact that $W$ is an $A$-submodule show
that pairing the second tensor factor of $\lambda^{\ast}(w)$ with any
$\alpha\in A$ yields $\alpha(w)$ for each $w\in W$. (The pairing is
well-defined on the completion, since $\alpha$ has only finitely many nonzero
homogeneous components.) Therefore, $\lambda^{\ast}$ is coassociative, i.e.,
\begin{equation}
(\lambda^{\ast}\otimes\operatorname{id})\lambda^{\ast}=(\operatorname{id}%
\otimes\Delta^{\vee})\lambda^{\ast}, \label{eq:Smith-restricted-coaction.coas}%
\end{equation}
as maps from $W$ to the doubly completed tensor product $\prod_{d,e\geq
0}W\otimes(A^{\vee})_{d}\otimes(A^{\vee})_{e}$. Indeed, pairing the last two
tensor factors with any $\alpha,\beta\in A$ reduces this identity to
$\alpha(\beta(w))=(\alpha\beta)(w)$ (using \eqref{eq:dual-coproduct}).

Applying the coassociativity identity (\ref{eq:Smith-restricted-coaction.coas}%
) to $x$ and using \eqref{eq:Smith-restricted-coaction}, we obtain
\[
\sum_{i,j\geq0}x^{q^{i+j}}\otimes\xi_{i}^{q^{j}}\otimes\xi_{j}=\sum_{k\geq
0}x^{q^{k}}\otimes\Delta^{\vee}(\xi_{k}).
\]
Comparing the coefficients of $x^{q^{k}}$ now yields
\eqref{eq:dual-Milnor-coproduct}. Thus Smith's idea works after restricting to
$W$, without any assertion of multiplicativity. Our first proof above is
essentially this argument with the completed coaction replaced by finite
coefficient calculations.
\end{remark}

\begin{remark}
\label{rmk:FdB-quotient} Milnor's coproduct formula has a simple
interpretation in terms of composition of formal power series (compare
\cite{Yamaguchi}). Let $R$ be a commutative $\mathbb{F}_{q}$-algebra. Let
$G_{q}(R)$ be the set of formal power series of the form
\[
f(x)=x+a_{1}x^{q}+a_{2}x^{q^{2}}+\cdots\in R[[x]] \qquad(a_{1},a_{2},\ldots\in
R).
\]
These series are additive and $\mathbb{F}_{q}$-linear (by the Frobenius
endomorphism). For two series $f(x)=\sum_{i\geq0}a_{i}x^{q^{i}}$ and
$g(x)=\sum_{j\geq0}b_{j}x^{q^{j}}$ in $G_{q}(R)$ (with $a_{0}=b_{0}=1$), we
have
\begin{equation}
g(f(x))=\sum_{j\geq0}b_{j}f(x)^{q^{j}} =\sum_{i,j\geq0}a_{i}^{q^{j}}%
b_{j}x^{q^{i+j}}. \label{eq:FdB-additive-composition}%
\end{equation}
Thus, $G_{q}(R)$ is closed under composition. Moreover, the compositional
inverse of any such series $f(x)$ is again of this form: the equations
$\sum_{i+j=k}a_{i}^{q^{j}}b_{j}=0$ for $k>0$ (which say that $g(f(x))=x$)
recursively determine $b_{k}$, starting with $b_{0}=1$, since the term with
$j=k$ is precisely $b_{k}$. Hence, $G_{q}(R)$ is a group under composition.

By Theorem \ref{thm:dual-polynomial}, the elements of $G_{q}(R)$ correspond
bijectively to the $\mathbb{F}_{q}$-algebra morphisms $A^{\vee}\rightarrow R$:
a series $f(x)=\sum_{i\geq0}a_{i}x^{q^{i}}$ corresponds to the morphism
$\chi_{f}:A^{\vee}\rightarrow R$ with $\chi_{f}(\xi_{i})=a_{i}$ for each
$i\in\mathbb{N}$. The group law on these morphisms induced by the coproduct of
$A^{\vee}$ is composition of series in reverse order. Indeed, by
\eqref{eq:FdB-additive-composition} and \eqref{eq:dual-Milnor-coproduct}, we
have
\[
\chi_{g\circ f}(\xi_{k})=[x^{q^{k}}]g(f(x))=\sum_{i+j=k}a_{i}^{q^{j}}%
b_{j}=m_{R}\bigl((\chi_{f}\otimes\chi_{g})(\Delta^{\vee}(\xi_{k}))\bigr),
\]
where $m_{R}:R\otimes_{\mathbb{F}_{q}}R\rightarrow R$ is multiplication. This
proves the claim about the group law. In other words, $A^{\vee}$ is the
coordinate Hopf algebra of the group functor $G_{q}$ with the opposite
composition law.

Now, $G_{q}(R)$ is a subgroup of the group of all formal power series
$x+c_{1}x^{2}+c_{2}x^{3}+\cdots$ over $R$ under composition. The coordinate
Hopf algebra of this larger group (again with the opposite composition law) is
the \emph{Fa\`{a} di Bruno Hopf algebra} $\mathcal{F}=\mathbb{F}_{q}%
[c_{1},c_{2},c_{3},\ldots]$ (see \cite[\S 4.3, formula (4.2)]{FrabettiManchon}%
; the formula in terms of multinomial coefficients makes sense over any
field). Here $c_{n}$ is the coefficient of $x^{n+1}$, so we take $\deg
c_{n}=n$. The inclusion of the subgroup $G_{q}(R)$ into this larger group
therefore corresponds to a surjective morphism of graded Hopf algebras
\begin{align*}
\mathcal{F}  &  \longrightarrow A^{\vee},\\
c_{n}  &  \longmapsto%
\begin{cases}
\xi_{h}, & \text{if }n=q^{h}-1\text{ for some }h>0;\\
0, & \text{otherwise}.
\end{cases}
\end{align*}
Indeed, this is just restriction of the coefficient functions to $G_{q}(R)$,
and it respects both the coproducts and the counits since the group laws and
identities agree on the subgroup. (For checking the coproducts, it suffices to
take $R=A^{\vee}\otimes A^{\vee}$ and the two series with coefficients
$a_{i}=\xi_{i}\otimes1$ and $b_{i}=1\otimes\xi_{i}$.) Its kernel is the ideal
generated by all the $c_{n}$ for which $n+1$ is not a power of $q$ (since the
remaining generators map bijectively to the polynomial generators of $A^{\vee
}$). Thus, $A^{\vee}$ is not only a Hopf subalgebra of $\operatorname{QSym}$
(as in Remark \ref{rmk:QSym-subalgebra}), but also a Hopf quotient of the
Fa\`{a} di Bruno Hopf algebra.
\end{remark}

\section{Finite-dimensional Hopf subalgebras and nilpotence}

\label{sec:nilpotence}

The description of the graded dual in Section \ref{sec:dual-Steenrod} allows
us to show that the Steenrod algebra is a union of finite-dimensional graded
Hopf subalgebras. (In the $q=2$ case, compare \cite[Propositions 12.4.7 and
12.4.8]{WalkerWood1}.) This will imply the nilpotence assertion made by Smith
in \cite[footnote 6]{Smith}, with the necessary restriction to elements of the
augmentation ideal.

\begin{theorem}
[Finite-dimensional Hopf subalgebras]\label{thm:finite-sub-Hopf} Every finite
subset of $\mathcal{A}_{q}$ is contained in a finite-dimensional graded Hopf
subalgebra of $\mathcal{A}_{q}$.
\end{theorem}

\begin{proof}
Again, set $A=\mathcal{A}_{q}$, and take all tensor products over
$\mathbb{F}_{q}$. Fix a positive integer $N$. For each positive integer $k$,
set $b_{k}=\max\{N+1-k,0\}$, so that $\left(  b_{1},b_{2},b_{3},\ldots\right)
=\left(  N,N-1,\ldots,1,0,0,0,\ldots\right)  $. Let $J_{N}$ be the ideal of
$A^{\vee}$ generated by the elements $\xi_{k}^{q^{b_{k}}}$ for all $k>0$. In
other words,
\[
J_{N}=\left(  \xi_{1}^{q^{N}},\xi_{2}^{q^{N-1}},\ldots,\xi_{N}^{q},\xi
_{N+1},\xi_{N+2},\ldots\right)  .
\]
This is a homogeneous ideal, generated by elements of positive degree.

We claim that
\begin{equation}
\Delta^{\vee}(J_{N})\subseteq J_{N}\otimes A^{\vee}+A^{\vee}\otimes J_{N}.
\label{eq:nilpotence-coideal}%
\end{equation}
Indeed, for each positive integer $k$, we have
\begin{align}
\Delta^{\vee}\left(  \xi_{k}^{q^{b_{k}}}\right)   &  =\left(  \Delta^{\vee
}(\xi_{k})\right)  ^{q^{b_{k}}}\qquad\left(  \text{since }\Delta^{\vee}\text{
is an algebra morphism}\right) \nonumber\\
&  =\left(  \sum_{i+j=k}\xi_{i}^{q^{j}}\otimes\xi_{j}\right)  ^{q^{b_{k}}%
}\qquad\left(  \text{by \eqref{eq:dual-Milnor-coproduct}}\right) \nonumber\\
&  =\sum_{i+j=k}\xi_{i}^{q^{j+b_{k}}}\otimes\xi_{j}^{q^{b_{k}}},
\label{eq:nilpotence-coideal:pf:1}%
\end{align}
because raising to the $q^{b_{k}}$-th power is a ring endomorphism of
$A^{\vee}\otimes A^{\vee}$ (since $q$ is a power of the characteristic $p$ and
since the $\mathbb{F}_{p}$-algebra $A^{\vee}\otimes A^{\vee}$ is commutative).

We take a closer look at the addends on the right-hand side of
\eqref{eq:nilpotence-coideal:pf:1}. The addend with $i=0$ belongs to $A^{\vee
}\otimes J_{N}$, since it is $1\otimes\xi_{k}^{q^{b_{k}}}$. Consider any other
addend (i.e., one with $i>0$). Since $i+j=k$, we have $b_{k}=b_{i+j}%
=\max\{N+1-i-j,0\}$ and thus
\[
j+b_{k}=j+\max\{N+1-i-j,0\}=\max\{N+1-i,j\}\geq\max\{N+1-i,0\}=b_{i}.
\]
Hence, the first tensor factor $\xi_{i}^{q^{j+b_{k}}}$ of our addend is
divisible by $\xi_{i}^{q^{b_{i}}}$ and thus belongs to the ideal $J_{N}$.
Therefore, this addend belongs to $J_{N}\otimes A^{\vee}$. So we have shown
that each addend on the right-hand side of \eqref{eq:nilpotence-coideal:pf:1}
belongs to $A^{\vee}\otimes J_{N}$ (if $i=0$) or to $J_{N}\otimes A^{\vee}$
(if $i>0$). Therefore, the whole right-hand side belongs to $J_{N}\otimes
A^{\vee}+A^{\vee}\otimes J_{N}$.

Consequently, the coproduct of each generator of the ideal $J_{N}$ belongs to
$J_{N}\otimes A^{\vee}+A^{\vee}\otimes J_{N}$. Since the latter is an ideal of
$A^{\vee}\otimes A^{\vee}$ (because $J_{N}$ is an ideal of $A^{\vee}$), and
since $\Delta^{\vee}$ is an algebra morphism, this proves \eqref{eq:nilpotence-coideal}.

Moreover, the counit of $A^{\vee}$ vanishes on $J_{N}$ (since $J_{N}$ is
generated by homogeneous elements of positive degree). Hence, $J_{N}$ is a
so-called \emph{two-sided coideal} of $A^{\vee}$ (see \cite[Definition
1.3.12]{GriRei}); this means that the coproduct and the counit of $A^{\vee}$
descend to the quotient
\[
C_{N}=A^{\vee}/J_{N}.
\]
They make $C_{N}$ into a graded bialgebra, and the quotient map $A^{\vee
}\rightarrow C_{N}$ is a morphism of graded bialgebras. Moreover, $C_{N}$ is
connected, since $A^{\vee}$ is connected and $J_{N}$ has trivial degree-$0$
component. Thus, by Lemma \ref{lem:connected-antipode}, $C_{N}$ is a graded
Hopf algebra.

By Theorem \ref{thm:dual-polynomial}, the algebra $A^{\vee}$ is the polynomial
ring $\mathbb{F}_{q}\left[  \xi_{1},\xi_{2},\xi_{3},\ldots\right]  $. Hence,
its quotient $C_{N}$ is the quotient
\[
\mathbb{F}_{q}\left[  \xi_{1},\xi_{2},\xi_{3},\ldots\right]  /\left(  \xi
_{1}^{q^{N}},\xi_{2}^{q^{N-1}},\ldots,\xi_{N}^{q},\xi_{N+1},\xi_{N+2}%
,\ldots\right)  ,
\]
and thus is isomorphic to the quotient
\[
\mathbb{F}_{q}[z_{1},z_{2},\ldots,z_{N}]/\left(  z_{1}^{q^{N}},z_{2}^{q^{N-1}%
},\ldots,z_{N}^{q}\right)
\]
(where $z_{i}$ corresponds to the residue class of $\xi_{i}$). In particular,
$C_{N}$ is finite-dimensional (it has a basis consisting of the residue
classes of the monomials $z_{1}^{u_{1}}z_{2}^{u_{2}}\cdots z_{N}^{u_{N}}$ with
$0\leq u_{i}<q^{N+1-i}$ for each $i\in\{1,2,\ldots,N\}$).

Now, the quotient map $A^{\vee}\rightarrow C_{N}$ is a surjective morphism of
graded Hopf algebras (since every bialgebra morphism between Hopf algebras
respects the antipodes). Dualizing it, we obtain an injective morphism of
graded Hopf algebras
\begin{equation}
C_{N}^{\vee}\longrightarrow(A^{\vee})^{\vee}. \label{eq:Cv-to-Avv}%
\end{equation}
Since each homogeneous component of $A$ is finite-dimensional, the canonical
evaluation map $A\rightarrow(A^{\vee})^{\vee}$ is an isomorphism of graded
Hopf algebras. We identify $(A^{\vee})^{\vee}$ with $A$ via this isomorphism.
Let $B_{N}$ be the image of the injective morphism (\ref{eq:Cv-to-Avv}). Thus,
$B_{N}$ is a finite-dimensional graded Hopf subalgebra of $A$ (since $C_{N}$
and thus $C_{N}^{\vee}$ is finite-dimensional).

We next show that
\begin{equation}
A_{d}\subseteq B_{N}\qquad\text{for each }d<(q-1)q^{N}.
\label{eq:nilpotence-low-degrees}%
\end{equation}
Indeed, each generator $\xi_{k}^{q^{b_{k}}}$ of $J_{N}$ has degree
\begin{align*}
q^{b_{k}}(q^{k}-1)  &  =q^{b_{k}+k}-q^{b_{k}}\\
&  \geq q^{N+1}-q^{N}\qquad\left(  \text{since }b_{k}+k\geq N+1\text{ and
}b_{k}\leq N\text{ for all }k>0\right) \\
&  =(q-1)q^{N}.
\end{align*}
Therefore, $J_{N}$ has trivial homogeneous components in all degrees
$d<(q-1)q^{N}$. Hence, in each such degree $d$, the quotient map $A^{\vee
}\rightarrow C_{N}$ restricts to an isomorphism $(A^{\vee})_{d}\rightarrow
(C_{N})_{d}$. Dualizing this isomorphism gives
\[
(C_{N}^{\vee})_{d}\overset{\cong}{\longrightarrow}A_{d}.
\]
This yields $\left(  B_{N}\right)  _{d}=A_{d}$ by the definition of $B_{N}$;
thus, \eqref{eq:nilpotence-low-degrees} follows (since $A_{d}=\left(
B_{N}\right)  _{d}\subseteq B_{N}$).

Finally, any finite subset $X$ of $A$ is contained in $\bigoplus_{d=0}%
^{M}A_{d}$ for some $M\in\mathbb{N}$. Choose a positive integer $N$ such that
$(q-1)q^{N}>M$. Then \eqref{eq:nilpotence-low-degrees} shows that $X\subseteq
B_{N}$. Since $B_{N}$ is a finite-dimensional graded Hopf subalgebra of $A$,
this proves the theorem.
\end{proof}

In fact, the subalgebras $B_{N}$ constructed in the proof form an ascending
chain
\[
B_{1}\subseteq B_{2}\subseteq B_{3}\subseteq\cdots
\]
whose union is $\mathcal{A}_{q}$. Indeed, $J_{N+1}\subseteq J_{N}$ for each
$N>0$ (since each generator of $J_{N+1}$ is divisible by the corresponding
generator of $J_{N}$); but we can easily see that $B_{N} = J_{N}^{\perp}$
(with respect to the tautological pairing between $A$ and $A^{\vee}$), so that
this inclusion gives the inclusion $B_{N}\subseteq B_{N+1}$. Moreover, the
above monomial basis of $C_{N}$ yields
\[
\dim B_{N}=\dim C_{N}=\prod_{i=1}^{N}q^{N+1-i}=q^{\binom{N+1}{2}}.
\]

\begin{corollary}
[Nilpotence]\label{cor:positive-nilpotent} Every element of the augmentation
ideal
\[
(\mathcal{A}_{q})_{+}=\bigoplus_{d>0}(\mathcal{A}_{q})_{d}
\]
is nilpotent.
\end{corollary}

\begin{proof}
Let $\alpha\in(\mathcal{A}_{q})_{+}$. By Theorem \ref{thm:finite-sub-Hopf},
there is a finite-dimensional graded Hopf subalgebra $B$ of $\mathcal{A}_{q}$
containing $\alpha$. Choose $D\in\mathbb{N}$ such that $B_{d}=0$ for all $d>D$
(such a $D$ exists, since $B$ is finite-dimensional). Since $B$ is a graded
subalgebra and $\alpha\in(\mathcal{A}_{q})_{+}$ and $\alpha\in B$, we have
$\alpha\in B_{+}=\bigoplus_{d>0}B_{d}$. Thus,
\[
\alpha^{D+1}\in\bigoplus_{d\geq D+1}B_{d}=0,
\]
since multiplication adds degrees. Hence, $\alpha$ is nilpotent.
\end{proof}

Note that this applies even to nonhomogeneous elements of $(\mathcal{A}%
_{q})_{+}$. Conversely, any nilpotent element of $\mathcal{A}_{q}$ must belong
to this ideal $(\mathcal{A}_{q})_{+}$, since its image under the counit (an
algebra morphism to the field $\mathbb{F}_{q}$) must be nilpotent and thus zero.

\section{Embeddings of Steenrod algebras}

\label{sec:steenrod-embeddings}

We next compare the Steenrod algebras of two finite fields of the same
characteristic, one contained in the other. The following result generalizes
the embedding given by the dual formula in the proof of \cite[Theorem
5.1]{Smith} (where the smaller field is the prime field).

\begin{theorem}
[Embedding of Steenrod algebras]\label{thm:steenrod-embedding} Let $\mu$ be a
positive integer, and set $r=q^{\mu}$. Choose an inclusion $\mathbb{F}%
_{q}\subseteq\mathbb{F}_{r}$. Then there is an injective morphism of graded
Hopf algebras
\begin{equation}
\iota:\mathcal{A}_{r}\longrightarrow\mathcal{A}_{q}\otimes_{\mathbb{F}_{q}%
}\mathbb{F}_{r}. \label{eq:steenrod-embedding}%
\end{equation}

\end{theorem}

\begin{proof}
Set $B=\mathcal{A}_{q}\otimes_{\mathbb{F}_{q}}\mathbb{F}_{r}$ and
$C=\mathcal{A}_{r}$, and use tensor products over $\mathbb{F}_{r}$ from now on
(unless indicated otherwise). Both $B$ and $C$ are graded $\mathbb{F}_{r}%
$-Hopf algebras with finite-dimensional homogeneous components. In particular,
we have a canonical identification $B^{\vee}=\mathcal{A}_{q}^{\vee}%
\otimes_{\mathbb{F}_{q}}\mathbb{F}_{r}$ of graded Hopf algebras (since taking
the dual of a finite-dimensional vector space commutes with extension of scalars).

By Theorem \ref{thm:dual-polynomial} (applied to both $q$ and $r$), the graded
duals of $B$ and $C$ are polynomial algebras
\[
B^{\vee}=\mathbb{F}_{r}[z_{1},z_{2},z_{3},\ldots] \qquad\text{and}\qquad
C^{\vee}=\mathbb{F}_{r}[w_{1},w_{2},w_{3},\ldots],
\]
where $z_{k}$ is the element $\xi_{k}$ for the field $\mathbb{F}_{q}$
(extended to $\mathbb{F}_{r}$), and $w_{k}$ is the analogous element for the
field $\mathbb{F}_{r}$. We set $z_{0}=w_{0}=1$. The degrees of these
generators are
\[
\deg z_{k}=q^{k}-1,\qquad\deg w_{k}=r^{k}-1,
\]
while (by Theorem~\ref{thm:dual-coproduct}) their coproducts are given by
\begin{align}
\Delta_{B^{\vee}}(z_{k})  &  =\sum_{i+j=k}z_{i}^{q^{j}}\otimes z_{j}%
,\label{eq:embedding-comult-q}\\
\Delta_{C^{\vee}}(w_{k})  &  =\sum_{i+j=k}w_{i}^{r^{j}}\otimes w_{j}
\label{eq:embedding-comult-r}%
\end{align}
for all $k\in\mathbb{N}$.

Let $\rho:B^{\vee}\longrightarrow C^{\vee}$ be the unique $\mathbb{F}_{r}%
$-algebra morphism satisfying
\begin{equation}
\rho(z_{k})=%
\begin{cases}
w_{k/\mu}, & \text{if }\mu\mid k;\\
0, & \text{otherwise}%
\end{cases}
\quad\text{for each }k>0. \label{eq:embedding-projection}%
\end{equation}
(This morphism is well-defined by the universal property of the polynomial
algebra $B^{\vee}=\mathbb{F}_{r}[z_{1},z_{2},z_{3},\ldots]$.) The formula
\eqref{eq:embedding-projection} holds for $k=0$ as well (since $\rho(1)=1$).
Moreover, $\rho$ is surjective, since $\rho(z_{\mu h})=w_{h}$ for each $h>0$.
Furthermore, $\rho$ is a \emph{graded} map: Indeed, on the generators,
\begin{align*}
\deg z_{\mu h}  &  =q^{\mu h}-1=\left(  q^{\mu}\right)  ^{h}-1=r^{h}%
-1\qquad\left(  \text{since }q^{\mu}=r\right) \\
&  =\deg w_{h}.
\end{align*}
The remaining generators $z_{k}$ (with $\mu\nmid k$) are sent to zero. (Here
it is important that we grade our Steenrod algebras by operation degree. If we
assigned degree $i$ to the operation $P^{i}$ instead, then we would have to
multiply the grading on the $r$-side by $(r-1)/(q-1)$ to make $\rho$ graded.)

We claim that $\rho$ is a coalgebra morphism as well. This requires checking
two compatibility conditions: compatibility with the coproducts ($\left(
\rho\otimes\rho\right)  \circ\Delta_{B^{\vee}}=\Delta_{C^{\vee}}\circ\rho$)
and compatibility with the counits ($\varepsilon_{B^{\vee}}=\varepsilon
_{C^{\vee}}\circ\rho$). Since $\rho$ as well as the coproducts and counits are
algebra morphisms, we need only check these conditions on the polynomial
generators $z_{k}$. Compatibility with the counits is clear (as these
generators, as well as their nonzero images, have positive degree). To check
the coproducts, use \eqref{eq:embedding-comult-q} to obtain
\begin{align*}
(\rho\otimes\rho)(\Delta_{B^{\vee}}(z_{k}))  &  =\sum_{i+j=k}\rho
(z_{i})^{q^{j}}\otimes\rho(z_{j})\\
&  =\sum_{\substack{i+j=k;\\\mu\mid i,\ \mu\mid j}}w_{i/\mu}^{q^{j}}\otimes
w_{j/\mu}\qquad\text{(by \eqref{eq:embedding-projection})}.
\end{align*}
If $\mu\nmid k$, this last sum is empty, so it equals $0=\Delta_{C^{\vee}%
}(\rho(z_{k}))$ (since $\rho(z_{k})=0$ when $\mu\nmid k$). Otherwise, write
$k=\mu h$ and substitute $i=\mu a$ and $j=\mu b$ in the sum. Thus it becomes
\begin{align*}
\sum_{a+b=h}w_{a}^{q^{\mu b}}\otimes w_{b}  &  =\sum_{a+b=h}w_{a}^{r^{b}%
}\otimes w_{b}\qquad\left(  \text{since }q^{\mu}=r\right) \\
&  =\Delta_{C^{\vee}}(w_{h})\qquad\left(  \text{by
\eqref{eq:embedding-comult-r}}\right) \\
&  =\Delta_{C^{\vee}}(\rho(z_{k}))\qquad\left(  \text{by
\eqref{eq:embedding-projection}, since }k=\mu h\right)  .
\end{align*}
This proves our compatibility claim. Thus, $\rho$ is a surjective morphism of
graded bialgebras, and hence of graded Hopf algebras.

As each homogeneous component of $B$ and of $C$ is finite-dimensional, the
canonical evaluation maps identify $(B^{\vee})^{\vee}$ with $B$ and $(C^{\vee
})^{\vee}$ with $C$ (as graded Hopf algebras). The gradedness of $\rho$ allows
us to dualize it degree by degree: in each degree $d$, the map $\rho
_{d}:(B^{\vee})_{d}\longrightarrow(C^{\vee})_{d}$ is surjective and therefore
its linear dual is injective. The direct sum of these dual maps is the
injective morphism of graded Hopf algebras
\[
\rho^{\vee}:(C^{\vee})^{\vee}\longrightarrow(B^{\vee})^{\vee}.
\]
Under the above identifications, this is the desired embedding \eqref{eq:steenrod-embedding}.
\end{proof}

With the notation of the proof, there is an easy description of the embedding
$\iota$ in terms of the Milnor bases. Recall that the Milnor basis of a
Steenrod algebra is the basis dual to the monomial basis of the graded dual.
For $R=(r_{1},r_{2},r_{3},\ldots)$ (a sequence of nonnegative integers with
finitely many nonzero entries), let $M_{R}$ denote the element of the Milnor
basis of $\mathcal{A}_{r}$ dual to the basis element $\prod_{h>0}w_{h}^{r_{h}%
}$ of $\mathcal{A}_{r}^{\vee}$. Then $\iota(M_{R})$ is the element of the
Milnor basis of $B$ dual to
\[
\prod_{h>0}z_{\mu h}^{r_{h}}.
\]
Indeed, by \eqref{eq:embedding-projection}, this is the only monomial in the
$z_{k}$ that $\rho$ sends to $\prod_{h>0}w_{h}^{r_{h}}$ (all the other
monomials are sent either to zero or to a different monomial). Thus, on Milnor
indices, the embedding simply inserts $\mu-1$ zeroes immediately before each
entry of $R$.

\begin{noncompile}
Note that this is not the correspondence between the two admissible bases
obtained by using the same index sequence of differences (as Smith seems to
suggest just before \cite[Theorem 5.1]{Smith}). The latter correspondence
would send the operation $P^{1}$ of $\mathcal{A}_{r}$ to the operation $P^{1}$
of $\mathcal{A}_{q}$, whereas these operations have different degrees ($r-1$
and $q-1$, respectively, if $\mu>1$). The embedding above preserves operation
degrees. (NB: I think this is too tangential to be mentioned.)

The projection $\rho$ also has a conceptual interpretation via Remark
\ref{rmk:FdB-quotient}: for any commutative $\mathbb{F}_{r}$-algebra $D$, each
series in $G_{r}(D)$ is a series in $G_{q}(D)$, and $\rho$ is restriction of
the coefficient functions along this inclusion. More explicitly, let
$g(x)=\sum_{h\geq0}b_{h}x^{r^{h}}\in G_{r}(D)$, with $b_{0}=1$, and let
$\chi_{g}:C^{\vee}\longrightarrow D$ be the algebra morphism with $\chi
_{g}(w_{h})=b_{h}$. Then
\[
(\chi_{g}\circ\rho)(z_{k})=
\begin{cases}
b_{k/\mu}, & \text{if }\mu\mid k;\\
0, & \text{otherwise}.
\end{cases}
\]
This is precisely the coefficient of $x^{q^{k}}$ in $g(x)$, since
$r^{h}=q^{\mu h}$. Thus, $\chi_{g}\circ\rho:B^{\vee}\longrightarrow D$
corresponds to the very same series $g(x)$ regarded as an element of
$G_{q}(D)$. In other words, precomposition with $\rho$ induces the inclusion
$G_{r}(D)\subseteq G_{q}(D)$.
\end{noncompile}

\begin{remark}
As discussed in Remark \ref{rmk:porq}, we could have just as well studied the
$\mathbb{F}_{p}$-subalgebra $\mathcal{A}_{q}^{\prime}$ of $\operatorname{Nat}%
(\mathcal{S},\mathcal{S})$ generated by $P^{0},\ P^{1},\ P^{2},\ \ldots$. It
is given by the same generators and relations as $\mathcal{A}_{q}$, but as an
$\mathbb{F}_{p}$-algebra, not as an $\mathbb{F}_{q}$-algebra (so
$\mathcal{A}_{q}\cong\mathbb{F}_{q}\otimes_{\mathbb{F}_{p}}\mathcal{A}%
_{q}^{\prime}$); we shall call it the \textquotedblleft$\mathbb{F}_{p}$-form
of the $q$-Steenrod algebra\textquotedblright. Indeed, the Adem--Wu relations
have coefficients in $\mathbb{F}_{p}$, so the proof of Corollary
\ref{cor:AW-spanning} shows that the admissible monomials span $\mathcal{A}%
_{q}^{\prime}$ over $\mathbb{F}_{p}$. They are linearly independent over
$\mathbb{F}_{p}$ since they are linearly independent over $\mathbb{F}_{q}$.
The proof of Corollary \ref{cor:AW-presentation} thus works over
$\mathbb{F}_{p}$ as well.

Anything we have done with the $\mathbb{F}_{q}$-algebra $\mathcal{A}_{q}$ can
equally well be done with the $\mathbb{F}_{p}$-algebra $\mathcal{A}%
_{q}^{\prime}$, and our proofs apply mutatis mutandis; indeed, all we used
about our base field was that it has characteristic $p$ and that all its
elements $c$ satisfy $c^{q}=c$. In particular, $\mathcal{A}_{q}^{\prime}$
becomes a cocommutative graded Hopf algebra over $\mathbb{F}_{p}$ whose graded
dual $\left(  \mathcal{A}_{q}^{\prime}\right)  ^{\vee}$ is isomorphic to the
polynomial algebra $\mathbb{F}_{p}\left[  \xi_{1},\xi_{2},\xi_{3}%
,\ldots\right]  $ (where the $\xi_{i}$ are now the restrictions of the
original $\xi_{i}\in\mathcal{A}_{q}^{\vee}$ to $\mathcal{A}_{q}^{\prime}$).

\begin{noncompile}
The coproduct and counit of $\mathcal{A}_{q}$ restrict to $\mathcal{A}%
_{q}^{\prime}$ (as we can see from their formulas on the generators in Theorem
\ref{thm:AW-Hopf}). Thus, $\mathcal{A}_{q}^{\prime}$ is a connected,
cocommutative graded bialgebra over $\mathbb{F}_{p}$, and hence a Hopf algebra
by Lemma \ref{lem:connected-antipode}. Its graded dual $\left(  \mathcal{A}%
_{q}^{\prime}\right)  ^{\vee}$ is a polynomial algebra $\mathbb{F}_{p}[\xi
_{1}^{\prime},\xi_{2}^{\prime},\ldots]$, where $\xi_{h}^{\prime}$ is the
coordinate functional corresponding to $P^{D_{h}}$ in the admissible basis.
Indeed, by \eqref{eq:PI-xih}, extending scalars identifies these functionals
with the generators $\xi_{h}$ of $\mathcal{A}_{q}^{\vee}$. In each degree, the
monomials in the $\xi_{h}^{\prime}$ become a basis after the extension of
scalars (by Theorem \ref{thm:dual-polynomial}), and therefore were a basis
before it. Likewise, the coproduct formula
\[
\Delta^{\vee}(\xi_{k}^{\prime})=\sum_{i+j=k}(\xi_{i}^{\prime})^{q^{j}}%
\otimes\xi_{j}^{\prime}\qquad\text{(where $\xi_{0}^{\prime}=1$)}%
\]
follows from \eqref{eq:dual-Milnor-coproduct} by extension of scalars (since
extending scalars from $\mathbb{F}_{p}$ to $\mathbb{F}_{q}$ is injective on
the underlying vector spaces).
\end{noncompile}

In particular, the proof of Theorem \ref{thm:steenrod-embedding} can now be
carried out over $\mathbb{F}_{p}$, yielding an analogue for the $\mathbb{F}%
_{p}$-forms, which is stronger and simpler than the original version, as it
requires no extension of scalars: It says that when $r$ is a power of $q$,
there is an injective morphism of graded $\mathbb{F}_{p}$-Hopf algebras
\[
\iota^{\prime}:\mathcal{A}_{r}^{\prime}\longrightarrow\mathcal{A}_{q}^{\prime
}.
\]
The morphism $\iota$ from Theorem \ref{thm:steenrod-embedding} can be obtained
from this $\iota^{\prime}$ by extension of scalars to $\mathbb{F}_{r}$ (since
the formula \eqref{eq:embedding-projection} for the dual morphism is unchanged
by this extension).
\end{remark}

\appendix

\section{\label{sec:LB}Lagrange--B\"{u}rmann inversion}

In this section, we will give a self-contained presentation of the
Lagrange--B\"{u}rmann inversion formula for univariate formal power series (in
arbitrary characteristic). The formula appears, for example, in Gessel's
survey \cite[(2.1.7)]{Gessel}, where it is derived from Jacobi's formal
residue substitution formula \cite[Theorem 4.1.1 and the subsequent
discussion]{Gessel}. An equivalent version is \cite[Section 2, formula
K6$^{\prime}$]{MerliniSprugnoliVerri}. Since most authors work over
coefficient rings containing $\mathbb{Q}$, we include a proof over arbitrary
commutative rings.\footnote{This is known to the cognoscenti -- see, e.g.,
Gessel's \href{https://mathoverflow.net/a/402318}{MathOverflow answer} -- but
seems to be absent from the literature.} We will then explain how the
polynomials $H_{a}\left(  t\right)  $ introduced in (\ref{eq:Ha}) arise from
this formula, and how the crucial formula (\ref{eq:Ha-duality}) can be derived
from it.

\subsection{Formal residues}

Let $K$ be a commutative ring with identity. A formal Laurent series over $K$
is a series $G(t)=\sum_{n\geq N}c_{n}t^{n}$, where $N\in\mathbb{Z}$ and
$c_{n}\in K$; the ring of such series (with the usual coefficientwise addition
and Cauchy-product multiplication) is denoted by $K((t))$. We write
$[t^{n}]G(t)=c_{n}$, where we set $c_{n}=0$ for all $n<N$. The \emph{formal
residue} of this series is defined by
\[
\operatorname*{res}_{t}G(t)\,dt=[t^{-1}]G(t).
\]
As the word \textquotedblleft formal\textquotedblright\ suggests, no
convergence is required; the word \textquotedblleft residue\textquotedblright%
\ is a reference to complex analysis, but the object is defined entirely
algebraically, simply as the $t^{-1}$-coefficient of the Laurent
series.\footnote{In \cite[\S 2]{Smith}, Smith uses the notation $\dfrac
{1}{2\pi\iota}\oint_{\gamma}G\left(  z\right)  \,dz$ for the formal residue of
$G\left(  t\right)  $. This is quite evocative, but arguably somewhat
distractive as well, particularly when used in a finite field where neither
$\dfrac{1}{2}$ nor $\pi$ nor $\iota$ may exist.} The main property of residues
we will need is the following rule for their behavior under substitution (cf.
\cite[\S 5.4]{StricklandFS}):

\begin{lemma}
[Formal residue substitution]\label{lem:residue} Let $K$ be a commutative ring
with identity. Let $\phi(t)\in K[[t]]$ satisfy $\phi(0)\in K^{\times}$, and
set $s(t)=t\phi(t)$. For every $G(t)\in K((t))$, we have
\begin{equation}
\operatorname*{res}_{t}G(s(t))s^{\prime}(t)\,dt=\operatorname*{res}%
_{t}G(t)\,dt. \label{eq:residue}%
\end{equation}
Here and below, the prime denotes the formal derivative.
\end{lemma}

\begin{proof}
First, the substitution $G\left(  s\left(  t\right)  \right)  $ is
well-defined: Indeed, $\phi\left(  0\right)  \in K^{\times}$ shows that
$\phi\left(  t\right)  $ is invertible in $K\left[  \left[  t\right]  \right]
$, whence $s\left(  t\right)  =t\phi\left(  t\right)  \in t\left(  K\left[
\left[  t\right]  \right]  \right)  ^{\times}$, and therefore $s\left(
t\right)  ^{n}\in t^{n}K[[t]]$ for all $n\in\mathbb{Z}$. Thus, writing the
Laurent series $G\left(  t\right)  $ as a sum $G\left(  t\right)  =\sum_{n\geq
N}c_{n}t^{n}$ and substituting $s\left(  t\right)  $ for $t$ into this sum, we
end up with $G\left(  s\left(  t\right)  \right)  =\sum_{n\geq N}%
c_{n}\underbrace{s\left(  t\right)  ^{n}}_{\in t^{n}K\left[  \left[  t\right]
\right]  }$, which is a well-defined Laurent series because only finitely many
negative powers of $t$ appear (specifically, no powers lower than $t^{N}$
appear) and each power of $t$ appears only finitely often (any power coming
from the $n$-th addend is $t^{n}$ or higher).

Moreover, the map $G(t)\mapsto G(s(t))$ is a $K$-algebra homomorphism from
$K((t))$ to itself: this follows from the usual rules for substituting an
invertible element into a Laurent polynomial, since the coefficient of any
fixed power of $t$ involves only finitely many addends. The same
coefficientwise argument shows that these substitutions respect composition:
if $h(t)\in t(K[[t]])^{\times}$, then substituting $s(t)$ into $G(h(t))$
yields $G(h(s(t)))$.

The equality (\ref{eq:residue}) is linear in $G$. Furthermore, only the
finitely many negative powers of $t$ in $G$ can contribute to either side of
this equality (since $s(t)^{n}s^{\prime}(t)$ is a power series whenever
$n\geq0$, and thus has zero residue). Hence, it suffices to prove
(\ref{eq:residue}) in the case when $G\left(  t\right)  $ is a single monomial
$t^{n}$. In other words, it suffices to show that each $n\in\mathbb{Z}$
satisfies%
\begin{equation}
\operatorname*{res}_{t}s(t)^{n}s^{\prime}(t)\,dt=%
\begin{cases}
1, & \text{if }n=-1;\\
0, & \text{if }n\neq-1.
\end{cases}
\label{eq:monomial-residue}%
\end{equation}
We shall now show this by considering the cases $n=-1$, $n\geq0$ and $n<-1$ separately:

\begin{enumerate}
\item If $n=-1$, then we must prove that $\operatorname*{res}\limits_{t}%
\dfrac{s^{\prime}(t)}{s(t)}\,dt=1$. But we have $s(t)=t\phi(t)$, so%
\[
\frac{s^{\prime}(t)}{s(t)}=\dfrac{\left(  t\phi\left(  t\right)  \right)
^{\prime}}{t\phi\left(  t\right)  }=\dfrac{\phi\left(  t\right)
+t\phi^{\prime}\left(  t\right)  }{t\phi\left(  t\right)  }=\frac{1}{t}%
+\frac{\phi^{\prime}(t)}{\phi(t)}.
\]
The second summand is a power series, thus has residue $0$ (since any power
series contains no negative powers of $t$ and thus has residue $0$); therefore
the whole sum has residue $1$.

\item If $n\geq0$, the expression on the left-hand side of
\eqref{eq:monomial-residue} is the residue of a power series, hence zero. This
is precisely what we need to show in this case, since $n\neq-1$.

\item It remains to consider the case $n<-1$. In this case, we again must show
that $\operatorname*{res}_{t}s(t)^{n}s^{\prime}(t)\,dt=0$.

The formal differentiation rules (in particular, the rule for negative integer
powers) yield
\begin{equation}
\dfrac{d}{dt}s(t)^{n+1}=\left(  n+1\right)  s(t)^{n}s^{\prime}(t).
\label{eq:monomial-residue:pf:3}%
\end{equation}
But the derivative of any Laurent series has residue zero (since the $t^{-1}%
$-coefficient of a derivative is zero). Taking residues on both sides of the
equality \eqref{eq:monomial-residue:pf:3}, we thus obtain
\begin{equation}
0=(n+1)\operatorname*{res}_{t}s(t)^{n}s^{\prime}(t)\,dt.
\label{eq:residue-times-integer}%
\end{equation}
Since $n+1$ is a nonzero integer, equation \eqref{eq:residue-times-integer}
proves the desired equality if the additive group of $K$ is torsion-free (for
example, if $K$ is a $\mathbb{Q}$-algebra).

To extend this conclusion to an arbitrary commutative ring $K$, we use the
standard \textquotedblleft polynomial identity\textquotedblright\ argument.
First, we can assume that $\phi(0)=1$: Indeed, setting $c=\phi(0)$ and
$v(t)=c^{-1}s(t)$ (this exists since $c=\phi\left(  0\right)  \in K^{\times}%
$), we have
\[
s(t)^{n}s^{\prime}(t)=c^{n+1}v(t)^{n}v^{\prime}(t).
\]
Thus, it suffices to prove that $v(t)^{n}v^{\prime}(t)$ has residue zero. But
$v(t)=c^{-1}\underbrace{s(t)}_{=t\phi(t)}=t\bigl(c^{-1}\phi(t)\bigr)$. That
is, if we replace the power series $\phi\left(  t\right)  $ by $c^{-1}%
\phi\left(  t\right)  $ (which has constant term $1$), then $s\left(
t\right)  $ becomes $v\left(  t\right)  $. Hence, from now on we assume that
$\phi(0)=1$.

Write $\phi(t)=1+b_{1}t+b_{2}t^{2}+\cdots$, with $b_{i}\in K$. Then,%
\begin{align}
s\left(  t\right)   &  =t\phi\left(  t\right)  =t\left(  1+b_{1}t+b_{2}%
t^{2}+\cdots\right) \nonumber\\
&  =t+b_{1}t^{2}+b_{2}t^{3}+\cdots. \label{eq:st=sum}%
\end{align}
Consider the polynomial ring
\[
R=\mathbb{Z}[X_{1},X_{2},X_{3},\ldots]
\]
in countably many indeterminates. (Each individual polynomial in this ring
involves only finitely many of the indeterminates.) In $R[[t]]$, we form the
series%
\[
\widetilde{\phi}\left(  t\right)  =1+X_{1}t+X_{2}t^{2}+\cdots
\]
and
\begin{align}
\widetilde{s}(t)  &  =t\widetilde{\phi}\left(  t\right)  =t\left(
1+X_{1}t+X_{2}t^{2}+\cdots\right) \nonumber\\
&  =t+X_{1}t^{2}+X_{2}t^{3}+\cdots. \label{eq:stilt=sum}%
\end{align}
The additive group of $R$ is torsion-free, since the monomials in the $X_{i}$
form a $\mathbb{Z}$-basis of $R$. Hence, the torsion-free case proved above
(applied to $R$, $\widetilde{\phi}\left(  t\right)  $ and $\widetilde{s}(t)$
instead of $K$, $\phi\left(  t\right)  $ and $s(t)$) gives
\begin{equation}
\operatorname*{res}_{t}\widetilde{s}(t)^{n}\widetilde{s}^{\prime}(t)\,dt=0.
\label{eq:universal-residue}%
\end{equation}

Now let $f:R\rightarrow K$ be the ring homomorphism that sends each $X_{i}$ to
$b_{i}$. It extends coefficientwise to a ring homomorphism $\widehat{f}%
:R((t))\rightarrow K((t))$: namely, the map $\widehat{f}$ sends each Laurent
series $\sum_{j\geq N}a_{j}t^{j}$ to $\sum_{j\geq N}f(a_{j})t^{j}$. (This is a
ring homomorphism since each coefficient of a product of two Laurent series is
a finite sum.) The map $\widehat{f}$ commutes with formal differentiation and
taking residues, in the sense that
\[
\widehat{f}(H^{\prime}(t))=\bigl(\widehat{f}(H(t))\bigr)^{\prime}%
\quad\text{and}\quad f\left(  \operatorname*{res}_{t}H(t)\,dt\right)
=\operatorname*{res}_{t}\widehat{f}(H(t))\,dt
\]
for each $H(t)\in R((t))$. It also preserves negative powers of invertible
Laurent series, as any ring homomorphism preserves inverses and negative
powers of invertible elements. Finally, by comparing the equalities
(\ref{eq:stilt=sum}) and (\ref{eq:st=sum}), we see that $\widehat{f}%
(\widetilde{s}(t))=s(t)$, because $f$ sends each coefficient $X_{i}$ of
$\widetilde{s}\left(  t\right)  $ to $b_{i}$. Thus, applying $f$ to
\eqref{eq:universal-residue} gives
\[
\operatorname*{res}_{t}s(t)^{n}s^{\prime}(t)\,dt=0.
\]
This completes the proof of \eqref{eq:monomial-residue} in the case $n<-1$.
\end{enumerate}

This proves \eqref{eq:residue} without any torsion-freeness assumption on $K$.
\end{proof}

More generally, residue invariance for automorphisms of iterated Laurent
series algebras over arbitrary commutative rings is established in
Gorchinskiy--Osipov~\cite[Corollary 5.4 and Remark 5.5]{GorchinskiyOsipov}.
Lemma~\ref{lem:residue} is the one-variable instance of that invariance.

\subsection{Lagrange--B\"{u}rmann inversion}

Lemma \ref{lem:residue} allows for an easy proof of the
\emph{Lagrange--B\"{u}rmann inversion} formula in the following form:

\begin{lemma}
[Lagrange--B\"{u}rmann inversion, division-free form]\label{lem:LB} Let $K$ be
a commutative ring with identity. Let $s(t)=t\phi(t)$ with $\phi(t)\in K[[t]]$
and $\phi(0)\in K^{\times}$. Let $\tau(t)\in tK[[t]]$ be the compositional
inverse of $s(t)$ (which exists uniquely by recursive coefficient comparison).
Let $F(t)\in K((t))$ be a Laurent series, and let $a\in\mathbb{Z}$. Then,%
\begin{equation}
\left[  t^{a}\right]  F(\tau(t))=[t^{a}]\left(  F(t)\phi(t)^{-a-1}s^{\prime
}(t)\right)  . \label{eq:LB}%
\end{equation}

\end{lemma}

\begin{proof}
Comparing the coefficients of $t$ in $\tau(s(t))=t$, we obtain $[t^{1}%
]\tau(t)=\phi(0)^{-1}\in K^{\times}$. Thus, $\tau(t)\in t(K[[t]])^{\times}$.
Hence, the composition $F(\tau(t))$ is well-defined for the same reason as
$G(s(t))$ in Lemma~\ref{lem:residue}.

Set $G(t)=t^{-a-1}F(\tau(t))\in K((t))$. The substitution rules established in
the proof of Lemma~\ref{lem:residue} and the equality $\tau(s(t))=t$ yield
\[
G(s(t))=s(t)^{-a-1}F(t).
\]
But the definition of $G(t)$ yields $F(\tau(t))=t^{a+1}G(t)$, so that%
\begin{align*}
\left[  t^{a}\right]  F(\tau(t))  &  =\left[  t^{a}\right]  \left(
t^{a+1}G\left(  t\right)  \right)  =\left[  t^{-1}\right]  G\left(  t\right)
\\
&  =\operatorname*{res}_{t}G(t)\,dt\\
&  =\operatorname*{res}_{t}G(s(t))s^{\prime}(t)\,dt\qquad\text{(by
Lemma~\ref{lem:residue})}\\
&  =\operatorname*{res}_{t}s(t)^{-a-1}F(t)s^{\prime}(t)\,dt\qquad\left(
\text{since }G(s(t))=s(t)^{-a-1}F(t)\right) \\
&  =\operatorname*{res}_{t}t^{-a-1}\phi(t)^{-a-1}F(t)s^{\prime}(t)\,dt\qquad
\left(  \text{since }s(t)=t\phi(t)\right) \\
&  =\left[  t^{-1}\right]  \left(  t^{-a-1}\phi(t)^{-a-1}F(t)s^{\prime
}(t)\right) \\
&  =[t^{a}]\left(  \phi(t)^{-a-1}F(t)s^{\prime}(t)\right)  . \qedhere
\end{align*}

\end{proof}

Unlike the familiar form of Lagrange inversion involving division by $a$,
formula \eqref{eq:LB} is directly applicable in characteristic $p$, even when
$p$ divides $a$.

\begin{remark}
[A Riordan array interpretation]Lemma \ref{lem:LB} can be reinterpreted as a
formula for inverting Riordan arrays:

Let $d(t)\in K[[t]]$ be a power series whose constant term is a unit. Let
$\phi\left(  t\right)  $ and $s\left(  t\right)  $ be as in Lemma
\ref{lem:LB}. For $a,r\in\mathbb{N}$, set
\[
M_{a,r}=[t^{a}]\left(  d(t)s(t)^{r}\right)  .
\]
The resulting infinite matrix $M$ is called the \emph{Riordan array}
associated with the pair $(d(t),s(t))$. It is lower triangular, with
invertible diagonal entries $M_{r,r}=d(0)\phi(0)^{r}$. It represents, on
coefficient sequences of formal power series, the $K$-linear map
\[
F(t)\mapsto d(t)F(s(t)).
\]
Its inverse represents the $K$-linear map
\[
F(t)\mapsto\frac{F(\tau(t))}{d(\tau(t))},
\]
since $s(t)$ and $\tau(t)$ are compositional inverses and $d(t)$ is
invertible. Consequently,
\begin{equation}
(M^{-1})_{a,r}=[t^{a}]\frac{\tau(t)^{r}}{d(\tau(t))}.
\label{eq:Riordan-inverse-initial}%
\end{equation}
Applying \eqref{eq:LB} to the power series $F(t)=t^{r}/d(t)$, we can rewrite
\eqref{eq:Riordan-inverse-initial} as
\begin{align*}
(M^{-1})_{a,r}  &  =[t^{a}]\left(  \frac{t^{r}}{d(t)}\phi(t)^{-a-1}s^{\prime
}(t)\right) \\
&  =[t^{a-r}]\left(  \frac{\phi(t)^{-a-1}s^{\prime}(t)}{d(t)}\right)  .
\end{align*}
Thus, \eqref{eq:LB} gives an inversion formula for an arbitrary Riordan array.
The special case $d(t)=1$ corresponds to the subgroup of substitution arrays
(known as the \emph{Lagrange subgroup} or \emph{associated subgroup} of the
Riordan group). See \cite{MerliniSprugnoliVerri} for further connections
between Lagrange inversion, coefficient extraction and Riordan arrays.
\end{remark}

\begin{remark}
[The connection to (\ref{eq:Ha-duality})]We can now reprove
(\ref{eq:Ha-duality}) and explain the multiplier $H_{a}\left(  t\right)  $
therein conceptually. Indeed, temporarily working with scalar power series
over $\mathbb{F}_{q}$, let $\tau(t)$ be the compositional inverse of $s=tu$ as
in Lemma~\ref{lem:LB}, where $t$ and $u$ are as in Section~3. Since $q=0$ in
$\mathbb{F}_{q}$, we have
\[
u^{\prime}=(1-t)^{q-2}\qquad\text{and}\qquad s^{\prime}=u+tu^{\prime
}=(1-t)^{q-2}.
\]
Consequently,
\begin{align}
u^{-a-1}s^{\prime}  &  =(1-t)^{-(q-1)a-1}\nonumber\\
&  =\sum_{k\geq0}\left(  -1\right)  ^{k}\binom{-(q-1)a-1}{k}t^{k}\qquad\left(
\text{by the generalized binomial theorem}\right) \nonumber\\
&  =\sum_{k\geq0}\binom{(q-1)a+k}{k}t^{k}\qquad\left(  \text{by
\eqref{eq:binom-negation}}\right)  . \label{eq:H-LB}%
\end{align}
The polynomial $H_{a}(t)$ is precisely the result of discarding all terms of
degree greater than $a$ from this last formal power series. Hence,
Lemma~\ref{lem:LB} applied with $\phi(t)=u$ shows that each polynomial
$F(t)\in\mathbb{F}_{q}[t]$ satisfies
\begin{equation}
\left[  t^{a}\right]  F(\tau(t))=[t^{a}]\left(  H_{a}(t)F(t)\right)  .
\label{eq:Ha-LB}%
\end{equation}
In particular, applying this to $F(t)=s(t)^{r}$ gives \eqref{eq:Ha-duality}
once again, because $s(\tau(t))=t$. Of course, we could have used the series
(\ref{eq:H-LB}) directly, instead of its polynomial approximation
$H_{a}\left(  t\right)  $. But the advantage of $H_{a}(t)$ is that the
right-hand side of \eqref{eq:Ha-LB} requires no substitution of power series
at all, which saves us the trouble of justifying power series in
$\mathcal{A}_{q}$.
\end{remark}

\section{The antipode of a connected graded bialgebra}

\label{sec:connected-antipode}

In this appendix, we prove Lemma \ref{lem:connected-antipode} by an elementary
convolution argument (cf. \cite[Proposition 1.4.24 and Remark 1.4.25]{GriRei}).

\begin{proof}
[Proof of Lemma \ref{lem:connected-antipode}]Let $K$ be a field, and let
$A=\bigoplus_{d\geq0}A_{d}$ be a connected nonnegatively graded bialgebra over
$K$. Write $\Delta$, $\varepsilon$, $m$ and $\eta$ for its coproduct, counit,
multiplication and unit maps, respectively. All tensor products in this proof
are over $K$. Thus $A_{0}=K\cdot1$, since $A$ is connected.

For any two $K$-linear maps $F,G:A\longrightarrow A$, their \emph{convolution
product} is the linear map
\[
F\ast G=m\circ(F\otimes G)\circ\Delta.
\]
For each positive integer $r$, let $m_{r}:A^{\otimes r}\longrightarrow A$ be
the $r$-fold multiplication map, and let $\Delta_{r}:A\longrightarrow
A^{\otimes r}$ be the iterated coproduct into $r$ tensor factors (so
$m_{1}=\Delta_{1}=\operatorname{id}$). By associativity of $m$ and
coassociativity of $\Delta$, these maps are well-defined (see \cite[Exercise
1.4.19 and Exercise 1.4.20]{GriRei} for details). Given three linear maps
$F,G,H:A\longrightarrow A$, both $(F\ast G)\ast H$ and $F\ast(G\ast H)$ equal
$m_{3}\circ(F\otimes G\otimes H)\circ\Delta_{3}$. Thus the convolution product
is associative. Its unit is easily seen to be $E=\eta\circ\varepsilon$.
Thus, by the definition of an antipode (see \eqref{eq:antipode-axioms}), a
$K$-linear map $S:A\longrightarrow A$ is an antipode if and only if it is a
two-sided inverse of $\operatorname{id}$ under convolution.

Set $N=\operatorname{id}-E$. For each $r\in\mathbb{N}$, let $N^{*r}$ be the
$r$-th convolution power of $N$, with $N^{*0}=E$. For each $r\geq1$, induction
on $r$ (see \cite[Exercise 1.4.23]{GriRei} for details) gives
\[
N^{*r}=m_{r}\circ N^{\otimes r}\circ\Delta_{r}.
\]
Since $\varepsilon(1)=1$ and $A_{0}=K\cdot1$, the map $E$ restricts to the
identity on $A_{0}$, and thus $N$ vanishes on $A_{0}$. We claim that
\begin{equation}
N^{*r}(a)=0\qquad\text{whenever }a\in A_{d}\text{ and }r>d.
\label{eq:convolution-nilpotent}%
\end{equation}
Indeed, the map $\Delta_{r}$ is graded (since $\Delta$ is graded), so the
iterated coproduct of $a\in A_{d}$ into $r$ tensor factors is a sum of tensors
of homogeneous elements whose degrees add up to $d$. When $r>d$, at least one
of these elements has degree $0$. Applying $N$ to each factor therefore
annihilates every such tensor (since $N$ vanishes on $A_{0}$). Multiplying the
resulting factors gives $N^{*r}(a)$, so \eqref{eq:convolution-nilpotent} follows.

Now we define a map $S : A \to A$ as follows: For any homogeneous element
$a\in A_{d}$, we set
\begin{equation}
S(a)=\sum_{r=0}^{d}(-1)^{r}N^{*r}(a), \label{eq:antipode-formula}%
\end{equation}
and extend $S$ linearly to all of $A$. We claim that $S$ is an antipode for
the bialgebra $A$. To verify this, fix any $d\in\mathbb{N}$ and set
$S_{d}=\sum_{r=0}^{d}(-1)^{r}N^{*r}$ as a linear map on $A$. By
\eqref{eq:convolution-nilpotent}, $S$ and $S_{d}$ agree on every component
$A_{j}$ for $j\leq d$. Now, using $\operatorname{id}=E+N$, the unit property
of $E$, and associativity of convolution, we obtain
\begin{align*}
S_{d}*\operatorname{id}  &  =\left(  \sum_{r=0}^{d}(-1)^{r}N^{*r}\right)
*(E+N)\\
&  =\sum_{r=0}^{d}(-1)^{r}N^{*r}+\sum_{r=0}^{d}(-1)^{r}N^{*(r+1)}\\
&  =E+(-1)^{d}N^{*(d+1)}\qquad\text{(by telescoping)}.
\end{align*}
The same calculation yields $\operatorname{id}*S_{d}=E+(-1)^{d}N^{*(d+1)}$.
Evaluating these equalities on any $a\in A_{d}$, we find
\[
(S*\operatorname{id})(a)=E(a)=(\operatorname{id}*S)(a),
\]
since all factors of the coproduct of $a$ have degrees at most $d$ (so $S_{d}$
can be replaced by $S$), and since $N^{*(d+1)}(a)=0$ by
\eqref{eq:convolution-nilpotent}. As $d$ was arbitrary, we conclude that
$S*\operatorname{id}=E=\operatorname{id}*S$. Thus $S$ is an antipode. It
preserves degree, since $E$ and $N$ preserve degree, and the convolution of
two degree-preserving maps also preserves degree (as $m$ and $\Delta$ are
graded maps). Thus Lemma \ref{lem:connected-antipode} is proved.
\end{proof}

\section{A direct proof of the Adem--Wu identity}

\label{sec:AW-Cartan}

We give a second proof of Theorem \ref{thm:AW}, following Walker and Wood's
argument for $q=2$ in \cite[Proposition 3.2.1]{WalkerWood1}. This proof uses
only the Cartan formula, Pascal's identity and Vandermonde convolution in
characteristic $p$. In fact, it proves \eqref{eq:AW} for arbitrary integer
indices if we extend the definition of the reduced powers by setting $P^{i}=0$
for $i<0$. (We use this convention throughout this appendix.)

Let us fix a polynomial ring $\mathbb{F}_{q}[x_{1},x_{2},\ldots,x_{n}]$. For
any $a,b\in\mathbb{Z}$ and $j\in\mathbb{N}$, set
\begin{equation}
c_{a,b,j}=(-1)^{a-qj}\binom{(q-1)(b-j)-1}{a-qj}\in\mathbb{F}_{q}.
\label{eq:direct-AW-ccoef}%
\end{equation}
As before, our convention is that a binomial coefficient with negative lower
entry is zero. In particular,
\begin{equation}
c_{a,b,j}=0\qquad\text{for }qj>a. \label{eq:c=0}%
\end{equation}
Define the operation
\begin{equation}
R_{a,b}=P^{a}P^{b}-\sum_{j\geq0}c_{a,b,j}P^{a+b-j}P^{j}.
\label{eq:direct-AW-R}%
\end{equation}
The sum is finite by \eqref{eq:c=0}. We will prove that $R_{a,b}(f)=0$ for
every polynomial $f$ and all $a,b\in\mathbb{Z}$. This will yield $R_{a,b}=0$
(since $n$ and $f$ were arbitrary), and thus $P^{a}P^{b}=\sum_{j\geq
0}c_{a,b,j}P^{a+b-j}P^{j}=\sum_{j=0}^{\left\lfloor a/q\right\rfloor }%
c_{a,b,j}P^{a+b-j}P^{j}$ (by \eqref{eq:c=0}), so that Theorem \ref{thm:AW}
will follow (and even, as we said, \eqref{eq:AW} for arbitrary $a,b\in
\mathbb{Z}$).

First, we establish two recurrences for our coefficients:
\begin{align}
c_{a,b,j+1}  &  =c_{a-q,b-1,j},\label{eq:direct-AW-cshift}\\
c_{a,b,j}+c_{a,b,j+1}  &  =c_{a-1,b,j}+c_{a,b-1,j}. \label{eq:direct-AW-crec}%
\end{align}
The first is immediate from \eqref{eq:direct-AW-ccoef}. For the second, we
will use the following identity in $\mathbb{F}_{q}$:
\begin{equation}
\binom{C}{D}=\binom{C-q}{D}+\binom{C-q}{D-q}\qquad\text{for all }%
C,D\in\mathbb{Z}. \label{eq:direct-AW-frob}%
\end{equation}
Let us recall how this identity is proved: If $D<0$, then all three binomial
coefficients in \eqref{eq:direct-AW-frob} are zero. If $D\geq0$, then
Vandermonde convolution (Lemma \ref{lem:vdmNZ}, with $A=q$ and $B=C-q$ and
$k=D$) gives
\[
\sum_{i=0}^{D}\binom{q}{i}\binom{C-q}{D-i}=\binom{q+C-q}{D}=\dbinom{C}{D},
\]
so that%
\begin{equation}
\dbinom{C}{D}=\sum_{i=0}^{D}\binom{q}{i}\binom{C-q}{D-i}=\sum_{i=0}^{q}%
\binom{q}{i}\binom{C-q}{D-i} \label{eq:direct-AW-frob.pf.1}%
\end{equation}
(here, we have changed the upper bound of the sum from $D$ to $q$; this does
not affect the value of the sum, since all addends beyond either of these
bounds vanish anyway: indeed, $\binom{q}{i}=0$ whenever $i>q$, whereas
$\binom{C-q}{D-i}=0$ whenever $i>D$). But the Frobenius endomorphism shows
that we have $(1+t)^{q}=1+t^{q}$ in $\mathbb{F}_{q}[t]$. Comparing $t^{i}%
$-coefficients in this identity, we see that the binomial coefficient
$\binom{q}{i}$ is $0$ in $\mathbb{F}_{q}$ unless $i=0$ or $i=q$, in which
cases it equals $1$. Hence, in $\mathbb{F}_{q}$, the sum on the right-hand
side of (\ref{eq:direct-AW-frob.pf.1}) loses all its addends except for the
addends for $i=0$ and $i=q$. As a result, (\ref{eq:direct-AW-frob.pf.1})
simplifies to%
\[
\dbinom{C}{D}=\underbrace{\binom{q}{0}}_{=1}\binom{C-q}{D-0}%
+\underbrace{\binom{q}{q}}_{=1}\binom{C-q}{D-q}=\binom{C-q}{D}+\binom
{C-q}{D-q},
\]
which is precisely \eqref{eq:direct-AW-frob}. So \eqref{eq:direct-AW-frob} is proved.

Now set $C=(q-1)(b-j)$ and $D=a-qj$. Using \eqref{eq:direct-AW-ccoef}, we
compute
\begin{align*}
&  c_{a,b,j}-c_{a-1,b,j}\\
&  =(-1)^{D}\binom{C-1}{D}-(-1)^{D-1}\binom{C-1}{D-1}\\
&  =(-1)^{D}\left(  \binom{C-1}{D}+\binom{C-1}{D-1}\right) \\
&  =(-1)^{D}\binom{C}{D}\qquad\left(  \text{by Pascal's identity}\right) \\
&  =(-1)^{D}\binom{C-q}{D}+(-1)^{D}\binom{C-q}{D-q}\qquad\left(  \text{by
\eqref{eq:direct-AW-frob}}\right) \\
&  =\left(  -1\right)  ^{a-qj}\dbinom{\left(  q-1\right)  \left(
b-1-j\right)  -1}{a-qj}+\underbrace{\left(  -1\right)  ^{a-qj}}%
_{\substack{=-\left(  -1\right)  ^{a-q\left(  j+1\right)  }\\\text{(since
}\left(  -1\right)  ^{q}=-1\text{ in }\mathbb{F}_{q}\text{)}}}\dbinom{\left(
q-1\right)  \left(  b-1-j\right)  -1}{a-q\left(  j+1\right)  }\\
&  =\left(  -1\right)  ^{a-qj}\dbinom{\left(  q-1\right)  \left(
b-1-j\right)  -1}{a-qj}-\left(  -1\right)  ^{a-q\left(  j+1\right)  }%
\dbinom{\left(  q-1\right)  \left(  b-1-j\right)  -1}{a-q\left(  j+1\right)
}\\
&  =c_{a,b-1,j}-c_{a,b,j+1}\qquad\left(  \text{by \eqref{eq:direct-AW-ccoef}
again}\right)  .
\end{align*}
Rearranging gives \eqref{eq:direct-AW-crec}.

Next, let $x$ be one of the indeterminates $x_{1},x_{2},\ldots,x_{n}$, and let
$g$ be any polynomial. By (\ref{eq.def.P.P}), we have $P\left(  \xi\right)
\left(  x\right)  =x+x^{q}\xi$, so that $P^{0}\left(  x\right)  =x$ and
$P^{1}\left(  x\right)  =x^{q}$ and $P^{i}\left(  x\right)  =0$ for all $i>1$.
Hence, the Cartan formula \eqref{eq:Cartan} (applied to $k=b$ and $f=x$)
simplifies to\footnote{The Cartan formula was stated for $k\in\mathbb{N}$
only, but it clearly holds for negative $k$ as well, since our convention
ensures that both sides are $0$ when $k$ is negative.}%
\begin{equation}
P^{b}(xg)=xP^{b}(g)+x^{q}P^{b-1}(g). \label{eq:direct-AW-Cartan0}%
\end{equation}
Similarly, $P^{a}(xh)=xP^{a}(h)+x^{q}P^{a-1}(h)$ and $P^{a}(x^{q}h)=x^{q}%
P^{a}(h)+x^{q^{2}}P^{a-q}(h)$ for every polynomial $h$ (since $P\left(
\xi\right)  \left(  x^{q}\right)  =\left(  P\left(  \xi\right)  \left(
x\right)  \right)  ^{q}=\left(  x+x^{q}\xi\right)  ^{q}=x^{q}+x^{q^{2}}\xi
^{q}$ shows that $P^{0}\left(  x^{q}\right)  =x^{q}$ and $P^{q}\left(
x^{q}\right)  =x^{q^{2}}$ and $P^{i}\left(  x^{q}\right)  =0$ for all
$i\notin\left\{  0,q\right\}  $). Thus, applying $P^{a}$ to
(\ref{eq:direct-AW-Cartan0}) and then simplifying using the preceding
sentence, we find%
\begin{align}
P^{a}P^{b}(xg)  &  =P^{a}\left(  xP^{b}(g)+x^{q}P^{b-1}(g)\right) \nonumber\\
&  =xP^{a}P^{b}(g)\nonumber\\
&  \quad+x^{q}(P^{a-1}P^{b}+P^{a}P^{b-1})(g)\nonumber\\
&  \quad+x^{q^{2}}P^{a-q}P^{b-1}(g). \label{eq:direct-AW-Cartan}%
\end{align}

We claim that this yields the following recurrence for the operations
$R_{a,b}$:
\begin{align}
R_{a,b}(xg)  &  =xR_{a,b}(g)+x^{q}(R_{a-1,b}+R_{a,b-1})(g)\nonumber\\
&  \quad+x^{q^{2}}R_{a-q,b-1}(g). \label{eq:direct-AW-recur}%
\end{align}
To see this, apply \eqref{eq:direct-AW-Cartan} to every product of two reduced
powers on the right-hand side of \eqref{eq:direct-AW-R}. The terms with
prefactor $x$ combine to give $xR_{a,b}(g)$. For the terms with prefactor
$x^{q}$, the sum of operations being subtracted (before evaluating on $g$ and
multiplying by $x^{q}$) is
\begin{align*}
\sum_{j\geq0}c_{a,b,j}(P^{a+b-j-1}P^{j}+P^{a+b-j}P^{j-1})  &  =\sum_{j\geq
0}(c_{a,b,j}+c_{a,b,j+1})P^{a+b-j-1}P^{j}\\
&  =\sum_{j\geq0}(c_{a-1,b,j}+c_{a,b-1,j})P^{a+b-j-1}P^{j}.
\end{align*}
(The first equality uses $P^{-1}=0$ and a shift of the summation index in the
second part of the sum, and the second uses \eqref{eq:direct-AW-crec}.) Thus
the terms with prefactor $x^{q}$ combine to give $x^{q}(R_{a-1,b}%
+R_{a,b-1})(g)$. Likewise, for the terms with prefactor $x^{q^{2}}$, the
corresponding sum of operations is
\begin{align*}
\sum_{j\geq0}c_{a,b,j}P^{a+b-j-q}P^{j-1}  &  =\sum_{j\geq0}c_{a,b,j+1}%
P^{a+b-j-q-1}P^{j}\\
&  =\sum_{j\geq0}c_{a-q,b-1,j}P^{a+b-j-q-1}P^{j},
\end{align*}
by shifting the summation index and using \eqref{eq:direct-AW-cshift}. This
gives the last term of \eqref{eq:direct-AW-recur}, and the recurrence is proved.

We can now prove that $R_{a,b}(f)=0$ for all $a,b\in\mathbb{Z}$ and all
polynomials $f$. By linearity, it suffices to do so for monomials, and we
argue by induction on the degree of the monomial $f$, \emph{simultaneously}
for all integers $a,b$.

The base case is $f=1$. By the instability condition, $P^{i}(1)=0$ unless
$i=0$, in which case $P^{i}(1)=1$. Hence both $P^{a}P^{b}(1)$ and the sum in
\eqref{eq:direct-AW-R} evaluated on $1$ vanish unless $a+b=0$. If $a+b=0$,
then the only possibly nonzero term of the sum is its $j=0$ term, which equals
$c_{a,-a,0}$. For $a<0$, this coefficient vanishes; for $a\geq0$, it equals
\[
(-1)^{a}\binom{-(q-1)a-1}{a} =\binom{qa}{a}
\]
by \eqref{eq:binom-negation}. The latter is $1$ for $a=0$ and $0$ in
$\mathbb{F}_{q}$ for $a>0$, since $\binom{qa}{a}=q\binom{qa-1}{a-1}$ for
$a>0$. Thus the sum evaluated on $1$ agrees with $P^{a}P^{b}(1)$ in all cases,
so $R_{a,b}(1)=0$.

For the induction step, let $f$ be a monomial of positive degree. Write $f=xg$
for some indeterminate $x$ and some monomial $g$ of degree one less than that
of $f$. All four operations $R_{a,b}$, $R_{a-1,b}$, $R_{a,b-1}$ and
$R_{a-q,b-1}$ vanish on $g$ by the induction hypothesis. By
\eqref{eq:direct-AW-recur}, we conclude that $R_{a,b}(f)=0$. This completes
the induction.

Thus $R_{a,b}$ is the zero operation on every polynomial ring over
$\mathbb{F}_{q}$. This proves \eqref{eq:AW} (and its extension to integer
indices) by Remark \ref{rmk:polring} and the definition of $\mathcal{A}_{q}$.

\end{document}